\documentclass[11pt,a4paper]{article}
\usepackage[margin=25mm,top=24mm,bottom=25mm,headheight=15pt,headsep=12pt]{geometry}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools,mathrsfs,xcolor,fancyhdr,booktabs,enumitem,needspace}
\definecolor{navy}{HTML}{133246}
\definecolor{sea}{HTML}{006960}
\usepackage[hypertexnames=false,pdfencoding=auto,colorlinks=true,linkcolor=sea,citecolor=sea,urlcolor=sea,bookmarksnumbered=true]{hyperref}
\newcommand*{\AuthorOne}{Toru Fuda}
\newcommand*{\AffiliationOne}{School of Science and Engineering, Kokushikan University, Setagaya, Tokyo 154-8515, Japan}
\newcommand*{\EmailOne}{fudat@kokushikan.ac.jp}
\newcommand*{\ORCIDOne}{0009-0007-1562-4130}
\newcommand*{\AuthorTwo}{Itaru Sasaki}
\newcommand*{\AffiliationTwo}{Department of Mathematics, Shinshu University, Matsumoto, Nagano 390-8621, Japan}
\newcommand*{\EmailTwo}{isasaki@shinshu-u.ac.jp}
\newcommand*{\ORCIDTwo}{0000-0003-3211-9981}
\newcommand*{\versiondate}{18 December 2026}
\newcommand*{\versiontext}{Version 1}
\newcommand*{\authorline}{\AuthorOne\ifx\AuthorTwo\empty\else
  \ifx\AuthorOne\empty\else\space and \fi\AuthorTwo\fi}
\newcommand*{\showauthor}[4]{%
  \begin{minipage}[t]{.485\linewidth}
    \raggedright
    {\sffamily\bfseries #1\par}%
    \ifx#2\empty\else{\small #2\par}\fi
    \footnotesize
    \ifx#3\empty\else
      \href{mailto:#3}{\expandafter\nolinkurl\expandafter{#3}}\par
    \fi
    \ifx#4\empty\else
      \href{https://orcid.org/#4}{ORCID\enspace #4}\par
    \fi
  \end{minipage}}
\newcommand*{\showauthors}{%
  \ifx\AuthorOne\empty
    \ifx\AuthorTwo\empty\else
      \smallskip\noindent
      \showauthor{\AuthorTwo}{\AffiliationTwo}{\EmailTwo}{\ORCIDTwo}\par
    \fi
  \else
    \smallskip\noindent
    \showauthor{\AuthorOne}{\AffiliationOne}{\EmailOne}{\ORCIDOne}%
    \ifx\AuthorTwo\empty\else
      \hfill\showauthor{\AuthorTwo}{\AffiliationTwo}{\EmailTwo}{\ORCIDTwo}%
    \fi
    \par
  \fi}
\tikzset{flow/.style={font=\small,>=Stealth},
 box/.style={draw=sea!70!black,rounded corners=1.3pt,fill=sea!4,align=center,inner sep=4pt},
 edge/.style={->,navy,semithick}}
\newcommand{\Fb}{\mathscr F_{\rm b}}
\newcommand{\PhiS}{\Phi_{\rm S}}
\newcommand{\Nb}{N_{\rm b}}
\newcommand{\Kch}{K_{\rm ch}}
\newcommand{\Hch}{H_{\rm ch}}
\newcommand{\Pas}{P_{\rm as}}
\newcommand{\angK}{\mathscr K_{S^2}}
\newcommand{\Wey}{\mathcal W}
\newcommand{\sourcevec}{\mathscr J}

\newcommand{\running}{Rayleigh scattering below ionization}
\setlist{topsep=3pt,itemsep=2pt,parsep=1pt,leftmargin=1.8em}
\allowdisplaybreaks[2]
\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{0pt}{-2.1ex plus -.7ex minus -.2ex}{1.1ex plus .3ex}{\normalfont\sffamily\Large\bfseries\color{navy}}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{0pt}{-1.9ex plus -.6ex minus -.2ex}{.8ex plus .2ex}{\normalfont\sffamily\large\bfseries\color{sea}}}
\makeatother

\newtheorem{thm}{Theorem}
\newtheorem{lem}{Lemma}[section]
\newtheorem{prop}[lem]{Proposition}

\theoremstyle{definition}\newtheorem{rem}[lem]{Remark}
\newtheorem{df}[lem]{Definition}
\newtheorem{ass}{Assumption}
\newcommand{\HH}{\mathcal H}
\newcommand{\FF}{{\Fb}}
\newcommand{\hh}{\mathscr K}
\newcommand{\kk}{\mathscr K^{\rm aux}}
\newcommand{\GG}{\mathcal G}
\newcommand{\QQ}{\mathcal Q}
\newcommand{\CC}{\mathscr C}
\newcommand{\DD}{\mathscr D}

\newcommand{\EE}{\mathcal E}
\newcommand{\LL}{\mathcal L}
\newcommand{\RR}{\mathcal R}

\newcommand{\WW}{W}
\newcommand{\AAc}{\mathcal A}
\newcommand{\ZZ}{\mathcal Z}

\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\N}{\mathbb N}
\newcommand{\one}{\mathbf 1}
\newcommand{\Om}{\Omega}

\newcommand{\la}{\langle}
\newcommand{\ra}{\rangle}
\newcommand{\hf}{H_{\rm f}}
\newcommand{\hp}{H_{\rm p}}
\newcommand{\dg}{\mathrm d\Gamma_{\rm b}}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\bd}{\mathrm{bd}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\Ran}{\operatorname{Ran}}

\newcommand{\dist}{\operatorname{dist}}
\newcommand{\im}{\operatorname{Im}}
\newcommand{\re}{\operatorname{Re}}

\newcommand{\bs}{\boldsymbol\sigma}
\newcommand{\FM}{{\mathcal F_{\rm rad}}}

\newcommand{\Sden}{\mathcal S}
\newcommand{\Lev}{\mathcal D}
\newcommand{\gen}{\mathscr B}
\newcommand{\Aset}{\mathcal U}
\newcommand{\wt}{\widetilde}
\newcommand{\spc}{\sigma_{\rm p}}

\newtheorem*{result}{Corollary}
\newcommand{\partletter}{A}

\newcommand{\arxivref}[1]{\href{https://arxiv.org/abs/#1}{arXiv:\nolinkurl{#1}}}
\newcommand{\doiref}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newcommand{\paperpart}[1]{\par\noindent{\sffamily\bfseries\large\color{sea}#1}\par\medskip}
\hypersetup{pdftitle={Rayleigh scattering below ionization for the Pauli--Fierz Hamiltonian},
pdfauthor={\authorline},bookmarksopen=true,bookmarksopenlevel=1}
\begin{document}
\thispagestyle{plain}
\pdfbookmark[0]{Introduction}{introduction}
\noindent{\color{sea}\sffamily\small\bfseries \MakeUppercase{\versiontext}\hfill\MakeUppercase{\versiondate}}\par
\vspace{5pt}\noindent{\color{sea}\rule{\linewidth}{.9pt}}\par\vspace{7pt}
\noindent{\sffamily\bfseries\color{navy}\fontsize{20}{23}\selectfont Rayleigh scattering below ionization\\for the Pauli--Fierz Hamiltonian\par}
\showauthors
\medskip\noindent\textbf{Abstract.}
We prove asymptotic completeness below the ionization threshold for
the Pauli--Fierz Hamiltonian with massless photons, Coulomb
interactions and fixed nuclei, without the dipole approximation.
We allow any fixed coupling constant for which the binding condition
holds. Only finitely many bound levels, counted with multiplicity,
lie at or below any given energy strictly below the ionization
threshold. Every state with energy below the ionization threshold
admits an asymptotic description in terms of these bound levels and
free photons, in both time directions.

The cutoff function in the electron--photon interaction determines
which photon modes can interact with the electrons. If the
electron--photon coupling constant is nonzero and the cutoff function
is nonzero for modes of arbitrarily low positive energy, then the
ground-state energy is the only eigenvalue below the ionization
threshold, so that every such state is asymptotically a ground state
accompanied by free photons.


\section*{Introduction}

\subsection*{Light scattered by an atom}
Consider light scattered by an atom or a molecule when the total
energy lies below the ionization threshold. In this regime the
electrons cannot escape and remain localized near the nuclei. Photons,
on the other hand, are emitted and absorbed by the electrons, and some
of them travel away from the nuclei. Two questions arise.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.4em]
\item Does every state with such an energy look, in the distant past
and in the distant future, like a bound state of the atom accompanied
by freely propagating photons?
\item Which bound states occur in this description?
\end{enumerate}
We study these questions in the Pauli--Fierz model of
non-relativistic quantum electrodynamics. We first describe the model
and recall what scattering theory asks. We then explain why the two
questions are difficult when photons are massless, summarize earlier
work, and state our results.

\subsection*{The model}
We consider $n$ electrons of mass $m$ and spin $1/2$ and finitely many
nuclei at fixed positions. The electrons interact with one another and
with the nuclei through the Coulomb potential $U$, and with the
quantized electromagnetic field through minimal coupling.

A photon is described by its momentum $k\in\R^3$ and its polarization
$\ell\in\{1,2\}$, and has energy $|k|$. Photons are thus massless, and
photons of arbitrarily small energy exist. The states of the field
form the bosonic Fock space $\FF$ over $\hh=L^2(\R^3\times\{1,2\})$,
which contains states with any number of photons. The states of the
whole system form
\[
 \HH=\HH_{\rm el}\otimes\FF,
\]
where $\HH_{\rm el}$ consists of the electronic wave functions that are
antisymmetric under simultaneous permutations of positions and spins.
The Hamiltonian is
\[
 H=\sum_{a=1}^n\frac{1}{2m}\bigl(\bs_a\cdot(p_a-\kappa A(x_a))\bigr)^2
   +U+\hf .
\]
Here $x_a$, $p_a$ and $\bs_a$ are the position, the momentum and the
Pauli matrices of the $a$th electron, $\hf$ is the energy of the free
field, and $A(x)$ is the quantized vector potential at the point $x$.
The real number $\kappa$ is the coupling constant; it plays the role of
the electronic charge. The vector potential contains a cutoff function
$\xi$, which determines which photon modes interact with the electrons
and suppresses those of large energy; a typical example is
$\xi(k)=e^{-|k|^2/\Lambda^2}$. In the dipole approximation one replaces
$A(x_a)$ by $A(0)$. We do not make this approximation: the field acting
on each electron is evaluated at the position of that electron.
Precise definitions are given in Section~\ref{sec:model}.

Let $E=\inf\sigma(H)$ be the ground-state energy. The ionization
threshold $\Sigma$ is the lowest energy that the system can have when
at least one electron is far from the nuclei. We assume the binding
condition $E<\Sigma$. The questions above concern the states with
energy in $[E,\Sigma)$.

\subsection*{What scattering theory asks}
It may help to recall first the situation for a single quantum particle
in a short-range potential, $h=-\Delta+V$. Every state decomposes into
a bound part, spanned by the eigenvectors of $h$, and a scattering part.
A state $\psi$ in the scattering part moves away from the potential, and
for large $|t|$ its evolution is close to a free one:
\[
 \lim_{t\to\pm\infty}\bigl\|e^{-ith}\psi-e^{it\Delta}\psi_\pm\bigr\|=0
\]
for suitable $\psi_\pm$. This decomposition into a bound part and a part
with asymptotically free motion is called \emph{asymptotic completeness}.

In our system the electrons cannot escape below the ionization
threshold, so the only particles that can move away are photons.
A bound state of the atom is an eigenvector $\phi$ of $H$,
$H\phi=\mu\phi$ with $\mu<\Sigma$. Any photons in this state stay with
the electrons. The state evolves by the phase $e^{-it\mu}$. A photon
that moves away from the atom evolves asymptotically like a free
photon, with phase $e^{-it|k|}$. The reference dynamics is therefore
that of a bound state with free photons added to it. For each
eigenvalue $\mu<\Sigma$ of $H$ we call
\[
 \ker(H-\mu)\otimes\FF
\]
the \emph{channel} of $\mu$. The second factor describes the photons
that move away, and the energy on the channel is $\mu+\hf$ with $\hf$
acting on these photons.

The \emph{wave operators} $\WW_\pm$ assign to a vector $\phi\otimes w$
of a channel the state of the whole system that, as $t\to\pm\infty$,
evolves like the bound state $\phi$ together with the free photons $w$.
The maps extend by linearity and continuity to the direct sum of all
channels. Question~(i) asks whether every state with energy below
the ionization threshold belongs to the range of each map. This is asymptotic
completeness. Question~(ii)
asks which eigenvalues $\mu$, and hence which channels, actually
occur. As long as excited eigenvalues have not been excluded, the
channels of all bound levels have to be included.

Asymptotic completeness can also be formulated with asymptotic field
operators and the states annihilated by them, the asymptotic vacua.
Below the ionization threshold the two formulations are equivalent
(Lemma~\ref{lem:formulations}).

\subsection*{Two difficulties}
For massless photons both questions are difficult.

The first difficulty concerns soft photons. A bound on the energy of a
state gives no bound on the number of its photons, since photons
can have arbitrarily small energy. For a cutoff with
$\xi(0)\neq0$, the coupling of the electrons to photons of small energy
is moreover singular as the photon energy tends to zero. One has to
show that soft photons do not prevent the state from approaching a
bound state with free photons.

The second difficulty concerns excited states. Since photons of
arbitrarily small energy exist, the spectrum of $H$ fills $[E,\infty)$.
An excited eigenvalue, if it exists, is therefore embedded in the
essential spectrum. Physically one expects that an excited atom emits
photons and decays, so that excited eigenvalues disappear once the
electrons are coupled to the field. Embedded eigenvalues are, however,
hard to control.

\subsection*{Earlier work}
The results of this paper rest on earlier work on these questions.

\paragraph{Asymptotic fields and completeness.}
Fr\"ohlich, Griesemer and Schlein \cite{fields} constructed asymptotic
electromagnetic fields in non-relativistic QED, and Griesemer and Zenk
\cite[Theorem~1.1]{GZ} treated products of these fields.
For a linear interaction, Fr\"ohlich, Griesemer and Schlein
\cite[Theorems~19 and~20]{FGSch} proved completeness below ionization
with all bound channels, both for massive bosons and for massless
bosons with a positive infrared cutoff in the interaction.
Derezi\'nski and G\'erard proved completeness at all energies in a
massive model with confined particles \cite{DG}. For a massless linear
model under an infrared integrability condition, they conjectured that
the asymptotic vacua span precisely the pure point subspace
\cite[Conjecture~2.4(2)]{DG04}. G\'erard \cite{Ger} studied propagation
conditions in massless Nelson models.

\paragraph{Soft photons.}
In non-relativistic QED, Faupin and Sigal \cite{FS} state a
completeness theorem at small coupling, assuming a Fermi golden rule
condition and a bound, uniform in time, on the photon number or on its
infrared-weighted analogue for suitable initial states.
For the massless spin--boson model, De Roeck, Griesemer and Kupiainen
\cite[Theorem~2.6]{DRGK} proved completeness at small nonzero coupling
under infrared regularity and a Fermi golden rule condition, using a
previously established photon estimate \cite[Lemma~3.2]{DRGK}.
Griesemer and Ku\ss maul \cite[Theorem~1.1]{GK} characterized the
outgoing scattering states in a massless Nelson model by a tail
condition on the boson number, assuming that the infrared exponent of
the coupling exceeds $1/2$, that the coupling is small and positive
and that there are no excited eigenvalues in the interval considered.
The fourth remark
after their theorem identifies the exponent $1/2$ as the borderline
case corresponding to the gauge-transformed Pauli--Fierz interaction.

\paragraph{Dipole approximation and pair interactions.}
In the dipole approximation, Arai studied photon scattering by a free
electron \cite{Arai83} and radiation from a harmonic oscillator
\cite{AraiRad}, Spohn \cite{Spohn} considered Rayleigh scattering by a
bound electron, and Hiroshima and Suzuki \cite[Theorem~4.3]{HS} proved
completeness at fixed electron momentum in the Gupta--Bleuler
formalism. Up to a unitary transformation and an additive constant,
the dipole model with harmonic confinement belongs to the class of
pair interaction Hamiltonians
$H_{\rm pair}=\dg(T)+\tfrac12\sum_j\lambda_j\PhiS(g_j)^2$, which
Matsuzawa, Sasaki and Usami diagonalized,
$\Theta_{\rm p}H_{\rm pair}\Theta_{\rm p}^*=\dg(S)+E_{\rm pair}$
\cite[Theorem~5.3 and Section~7.3]{MSU}. Using this diagonalization,
Imura \cite{Imura} described the scattering of pair interaction
models through the one-particle wave operators $W_\pm(S,T)$. Under the
hypotheses of
\cite[Theorem~6.1]{MSU}, $S-T$ is trace class, and the Kato--Rosenblum
theorem gives $\Ran W_\pm(S,T)=\HH_{\rm ac}(S)$. Weak completeness, the
equality of the incoming and outgoing spaces, follows from these
results.

\paragraph{Excited eigenvalues.}
For a spinless electron coupled to massive photons, Okamoto and Yajima
\cite{OY} used complex scaling to study resonances near embedded levels
away from thresholds at small coupling. For a class of exactly soluble
quadratic models, Arai \cite[Theorem~3.1(iii) and Remark~(1) following
it]{Arai90} proved unitary equivalence to a free field plus a constant;
a purely absolutely continuous one-particle spectrum then excludes
excited eigenvalues. At small coupling, Bach, Fr\"ohlich, Sigal and
Soffer \cite[Theorem~3.1]{BFSS} used positive commutators under a
golden rule condition, and Fr\"ohlich, Griesemer and Sigal
\cite[Theorems~1--3]{FGS} studied the spectrum near the ground energy.
For spinless hydrogen, Fr\"ohlich and Pizzo \cite{FP} used one- and
two-photon transitions, fixing a margin below the unperturbed
ionization threshold before taking the fine-structure constant small.

\subsection*{Results of this paper}
We prove the following for the model above, with or without spin. The
precise statements are Theorems~\ref{main} and~\ref{excited} and their
corollary in Section~\ref{sec:results}.

\begin{enumerate}[label=\textup{(\Alph*)},leftmargin=2.4em]
\item \emph{Completeness with all bound levels.} Fix a coupling
constant $\kappa$ for which $E<\Sigma$, and fix an energy $\Sigma'$ with
$E<\Sigma'<\Sigma$. The channels of all eigenvalues of $H$ in
$[E,\Sigma']$ describe every state with energy in $[E,\Sigma']$, both as
$t\to+\infty$ and as $t\to-\infty$. The eigenvalues of $H$ in
$[E,\Sigma']$ have finite total multiplicity, and $E$ is an eigenvalue,
that is, a ground state exists.
\item \emph{Absence of excited eigenvalues.} If, in addition,
$\kappa\neq0$ and the cutoff function is nonzero for photon modes of
arbitrarily small positive energy, then $H$ has no eigenvalue in
$(E,\Sigma)$.
\end{enumerate}
No smallness of $\kappa$ is assumed, and the cutoff function may be
nonzero at $k=0$.

Under the hypotheses of (B) only the channel of the ground eigenspace
remains. Every state with energy below the ionization threshold is
then asymptotically a ground state accompanied by free photons. The
ground eigenspace may be degenerate.

The condition on the cutoff function in (B) cannot be omitted.
For example, consider a hydrogen-like atom with a smooth, nonzero
cutoff supported in an annulus whose inner radius exceeds the gap
between the first two Coulomb levels. An excited level then persists
at small nonzero coupling (Proposition~\ref{prop:annulus}). For this
reason we state completeness and the absence of excited eigenvalues
as separate theorems.

In physical terms, if the total energy is below the ionization
threshold and the atom or molecule couples to photons of arbitrarily
low energy, then in the distant past and in the distant future the
state is a superposition of ground states of the atom or molecule,
each accompanied by free photons.

\subsection*{Ideas of the proofs}
\paragraph{Completeness.}
Fix either time direction. Suppose that a nonzero state with energy in
$[E,\Sigma']$ is orthogonal to the range of the corresponding wave
operator. Removing an asymptotic photon preserves this orthogonality
and lowers the energy by the energy of the photon. Near
the bottom of the spectrum on the orthogonal complement, only soft
asymptotic photons can therefore be removed. We follow one sequence of
states approaching this lower edge and separate their soft photons in
two ways. The first separation uses the direction of time and makes
the bound-state component small. The second keeps the energy of the
separated photons and, by a compactness argument, makes the
complementary component small. A projection onto the vacuum of the
physical soft modes allows us to compare the two estimates on the same
states, which leads to a contradiction (Figure~\ref{fig:flowA}).

The estimates on soft photons rest on a Pauli--Fierz (Weyl)
transformation.
It replaces the coefficient $\xi(k)|k|^{-1/2}e^{-ik\cdot x_a}$ of the
vector potential at the electron by
$\xi(k)|k|^{-1/2}(e^{-ik\cdot x_a}-1)$, which gains a factor $|k|$ at
the cost of a position weight. Below the ionization threshold the
position weight is controlled by the localization of the electrons
(Section~\ref{sec:weyl}).
A one-sided Fourier estimate of a related kind appears in
\cite[Section~3, Lemma~3.4]{GK}, in a model with auxiliary
negative-energy bosons; here we use dyadic bands of positive energies.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[flow]
\node[box,text width=94mm] (a) at (0,0)
{A sequence of states near the lower spectral edge\\
 of the orthogonal complement};
\node[box,text width=62mm] (b) at (-3.6,-1.6)
{First splitting, by the direction of time\\
 Small bound-state component\\ Sections~\ref{sec:split}--\ref{sec:compare}};
\node[box,text width=62mm] (c) at (3.6,-1.6)
{Second splitting, by photon energy\\
 Compactness and localization\\ Section~\ref{sec:finish}};
\node[box,text width=111mm] (d) at (0,-3.3)
{Comparison after projecting the soft modes onto the vacuum\\
 Both components tend to zero (Section~\ref{sec:finish})};
\draw[edge] (a.south) -- (b.north);\draw[edge] (a.south) -- (c.north);
\draw[edge] (b.south) -- ([xshift=-13mm]d.north);
\draw[edge] (c.south) -- ([xshift=13mm]d.north);
\end{tikzpicture}
\caption{The two estimates in the proof of Theorem~\ref{main} apply to
the same sequence of states. Together they contradict the fact that the
first splitting preserves norms.}
\label{fig:flowA}
\end{figure}

\Needspace{11\baselineskip}
\paragraph{Absence of excited eigenvalues.}
Apply two photon annihilators to a hypothetical excited eigenvector.
We continue the energies of the two photons to complex values, keeping
their sum fixed. For spin-$1/2$ electrons the leading magnetic terms
cancel the contact term in a limit of large photon energies, and at
the next order the difference of two such identities with the same
momentum transfer no longer contains the electron velocities. The
resulting identity restricts the spectral support of transverse spin
densities applied to the eigenvector. For spinless fermions the contact
term directly gives the scalar density. We extend this restriction to
a dense set of vectors in the sector without uncoupled photons. Since
the spectrum there extends down to the ground-state energy, we obtain
a contradiction (Figure~\ref{fig:flowB}).

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[flow]
\node[box,text width=56mm] (a) at (-3.4,0) {Local two-photon identity\\Sections~\ref{sec:eval}--\ref{sec:dir}};
\node[box,text width=64mm] (b) at (3.4,0) {Exclude lower energies for one density\\Section~\ref{sec:sparse} uses only $N=0$ and $N=1$};
\node[box,text width=64mm] (c) at (3.4,-1.6) {Extend to products with resolvents\\Section~\ref{sec:cuts} uses all $N$};
\node[box,text width=56mm] (d) at (-3.4,-1.6) {Density in the active sector\\Section~\ref{sec:irr}};
\draw[edge] (a)--(b);\draw[edge] (b)--(c);\draw[edge] (c)--(d);
\draw[edge] (a.south east)--(c.north west);
\end{tikzpicture}
\caption{Steps in the proof of Theorem~\ref{excited}. Here $N$ is the length of the word to which we apply a density
(Section~\ref{sec:spec}). The argument
for a single density in Section~\ref{sec:sparse} works even with gaps
in the set of active photon energies. It supplies the initial step for
the induction over products of arbitrary length in
Section~\ref{sec:cuts}, which uses the local identity again.}
\label{fig:flowB}
\end{figure}

\subsection*{Organization of the paper}
Part~A proves Theorem~\ref{main}. Section~\ref{sec:model} defines the
model and states the main results, and the remaining sections of
Part~A construct the wave operators and prove their surjectivity.
Part~B proves Theorem~\ref{excited} and the example with a persistent
excited level. It uses from Part~A only the domain and localization
estimates of Section~\ref{sec:graph} and the commutation relations
\eqref{marks}. A guide to the sections and a list of common notation
follow.

\medskip
\noindent{\small\textbf{Use of AI and status of the proof.}
We used AI systems extensively to develop and check the arguments,
generate most of the text and revise it. We used SymPy to check
selected algebraic identities. The proofs have not been formally
verified. We do not claim that the authors have checked every step.\par}
\clearpage

\section*{Guide to the paper}
\pdfbookmark[0]{Guide to the paper}{guide}
\noindent
\begin{tabular*}{\linewidth}{@{}l@{\extracolsep{\fill}}lr@{}}
\toprule
& & Page\\[-2pt]
\midrule
\ref{sec:model} & Model and definitions & \pageref{sec:model}\\
\ref{sec:results} & Theorems A and B and the ground-state corollary & \pageref{sec:results}\\
\ref{sec:graph} & Operator domains and localization & \pageref{sec:graph}\\
\ref{sec:hard} & Wave operators and the lower spectral edge & \pageref{sec:hard}\\
\ref{sec:split}--\ref{sec:compare} & First splitting and comparison in time & \pageref{sec:split}\\
\ref{sec:prop}--\ref{sec:finish} & The sequence, second splitting and surjectivity & \pageref{sec:prop}\\
\ref{sec:cons} & Bound levels and spectral type & \pageref{sec:cons}\\
\ref{sec:formulations} & Three formulations of completeness & \pageref{sec:formulations}\\
\midrule
\ref{sec:spec} & Local output identity & \pageref{sec:spec}\\
\ref{sec:eval}--\ref{sec:dir} & Proof of the local identity & \pageref{sec:eval}\\
\ref{sec:sparse}--\ref{sec:cuts} & Gaps between active radii and spectral support of words & \pageref{sec:sparse}\\
\ref{sec:irr} & Density in the active sector & \pageref{sec:irr}\\
\ref{sec:ex} & Example with an excited level & \pageref{sec:ex}\\
\bottomrule
\end{tabular*}

\medskip
For Theorem~\ref{main} start with the outline of the proof on
page~\pageref{outlineA}. For Theorem~\ref{excited} one can pass
directly from Section~\ref{sec:graph} and \eqref{marks} to
Part~B. The two results enter together in the ground-state corollary.

\subsection*{Notation used in both parts}
\begingroup
\renewcommand{\arraystretch}{1.25}%
\small\noindent\begin{tabular*}{\linewidth}{@{}l@{\extracolsep{\fill}}ll@{}}
\toprule
Symbol & Meaning & Reference\\
\midrule
$\hh,\FF,\Om$ & One-photon space, bosonic Fock space, vacuum & \ref{sec:photons}\\
$\PhiS,\hf,\Nb$ & Segal field, free field energy, photon number & \ref{sec:photons}\\
$S_\xi$ & Active photon energies & Def.~\ref{def:active}\\
$\wt\HH,\HH$ & Labelled and antisymmetric spaces & \ref{sec:hamiltonian}\\
$G_a,R_a$ & Radial field coefficients & \eqref{ham}\\
$K,\tau$ & Energy above the ground level, ionization gap & \eqref{energyshift}\\
$\EE_\lambda,\HH_B$ & Eigenspace and physical energy window & after \eqref{energyshift}\\
$I,\Kch,\LL_B$ & Identification, energy and window & \eqref{ident}, \eqref{chenergy}, \eqref{chwindow}\\
$\GG,\QQ$ & Operator and form domains & \ref{sec:domains}\\
$a_{\epsilon,q}$ & Asymptotic annihilation kernel in Part~A & \eqref{asym}\\
\bottomrule
\end{tabular*}\par
\endgroup

\medskip
In Part~A the label $q=(s,\theta,\ell)$ specifies a photon.
In Part~B the single symbol $q$ denotes a momentum transfer.
The two marked photons there have labels $q_t$ and $q_s$.
In Part~A the letter $t$ denotes time; in Part~B the letters $t$ and
$s$ denote the energies of these two photons. The position weight is
$X=\la x\ra$, whereas $X_q$ in Part~B is a density. Similarly,
$R_a(q)$ is a field coefficient and $R_z=(K-z)^{-1}$ a resolvent.
The letter $J$ denotes an isometry in Part~A and an interval of
output energies in Part~B, where $P$ alone stands for $P(J)$.
The operator $\mathsf L=K+s$ in Section~\ref{sec:hard}, the
contraction $L=T_r^*T_r$ in Section~\ref{sec:split} and the
operators $L$ in Part~B are unrelated.
\clearpage

\renewcommand{\running}{\nouppercase{\leftmark}}
\pdfbookmark[0]{A. Completeness with all bound channels}{channels}
\paperpart{A\quad Completeness with all bound channels}
\section{The model and the main results}\label{sec:model}
We use units in which $\hbar=c=1$. Inner products are linear in the
second argument. We extend dot and cross products bilinearly to
complex vectors. Write $\la x\ra=(1+|x|^2)^{1/2}$.

\subsection{Photons and the field}\label{sec:photons}
\begin{df}[One-photon space and Fock space]\label{def:photons}
For a momentum $k\in\R^3$ and a polarization index $\ell=1,2$ set
\[
 \hh=L^2(\R^3\times\{1,2\})\simeq L^2(\R^3;\C^2),
 \qquad \FF=\Fb(\hh)=\bigoplus_{p=0}^\infty\otimes_{\rm s}^p\hh .
\]
Write $\Om=(1,0,\ldots)$ for the vacuum. For $h\in\hh$ the
annihilator $a(h)$ is antilinear in $h$ and $a^*(h)=a(h)^*$.
The Segal field, free field energy and photon number are
\[
 \PhiS(h)=\tfrac1{\sqrt2}\overline{a(h)+a^*(h)},\qquad
 \hf=\dg(\omega),\qquad \Nb=\dg(1),\qquad \omega(k)=|k|.
\]
Here the closure is taken from finite-particle vectors.
\end{df}
For $\|h\|=1$, $\PhiS(h)$ is the position operator of the harmonic
oscillator associated with the mode $h$. For background on these conventions see Arai \cite{AraiBook}.
On finite-particle vectors the canonical commutation relations give
\[
 [a(h),a^*(f)]=\la h,f\ra,\qquad
 [\PhiS(h),\PhiS(f)]=i\im\la h,f\ra .
\]
We write $a(k,\ell)$ for the annihilation kernel, so that on
finite-particle vectors
$a(h)=\sum_\ell\int\overline{h(k,\ell)}\,a(k,\ell)\dd k$.
For $\psi\in D(\Nb^{1/2})$ the function $k\mapsto a(k,\ell)\psi$ is
square integrable, and
\[
 \sum_{\ell=1}^2\int\|a(k,\ell)\psi\|^2\dd k=\|\Nb^{1/2}\psi\|^2 .
\]
For $\psi\in D(\hf^{1/2})$ it is square integrable with the weight
$|k|$, and
\[
 \sum_{\ell=1}^2\int|k|\,\|a(k,\ell)\psi\|^2\dd k=\|\hf^{1/2}\psi\|^2 .
\]
A bound on the energy of a state bounds $\|\hf^{1/2}\psi\|$ but not
the number of photons. Where only such a bound is available, as for
the asymptotic annihilation kernels in Section~\ref{sec:hard}, we use
the second identity.

\paragraph{Radial representation.}
With $\angK=L^2(S^2\times\{1,2\})$, define
\[
 \Theta_{\rm rad}\colon \hh\longrightarrow L^2((0,\infty),\mathrm ds;\angK),
 \qquad (\Theta_{\rm rad}h)(s,\theta,\ell)=s\,h(s\theta,\ell).
\]
This map is unitary since $\mathrm d^3k=s^2\dd s\dd\theta$.
It takes $\omega$ to multiplication by $s$, so the photon energy
is the radial variable. We identify the two representations using
$\Theta_{\rm rad}$ and its second quantization. In the radial
representation $q=(s,\theta,\ell)$, $\dd q$ includes the sum over
$\ell$, and $a(h)=\int\overline{h(q)}a_q\dd q$.
For each $\theta$ fix a real measurable orthonormal frame
$e(\theta,1),e(\theta,2)$ of $\theta^\perp$. These are the polarization vectors; they do not
depend on $s$.
Write $e(k,\ell)=e(k/|k|,\ell)$ for $k\ne0$.

\begin{ass}[Ultraviolet cutoff]\label{ass:uv}
The real cutoff $\xi\colon\R^3\to\R$ has partial derivatives through
order three. For some constant $C$,
\begin{equation}\label{uv}
 |\partial^\alpha\xi(k)|\le C\la k\ra^{-3}
 \qquad (k\in\R^3,\quad 0\le|\alpha|\le3).
\end{equation}
\end{ass}
We do not assume that $\xi$ is even or rotation invariant.

\begin{df}[Active radii]\label{def:active}
We call a radius \emph{active} if the cutoff is nonzero in at least
one direction at that radius. Write
\[
 S_\xi=\{s>0:\ \xi(s\theta)\ne0\ \text{for some }\theta\in S^2\}.
\]
\end{df}
The set is open by continuity. The additional cutoff condition in
Theorem~\ref{excited} is $0\in\overline{S_\xi}$. This allows
$\xi(0)=0$ and also gaps in $S_\xi$ arbitrarily close to zero
(Figure~\ref{fig:radii}).

\paragraph{Examples.}
For $\Lambda>0$ each of the following profiles satisfies \eqref{uv}.
The last column indicates whether the cutoff condition of
Theorem~\ref{excited} holds.
\begin{center}\small
\renewcommand{\arraystretch}{1.23}
\begin{tabular}{@{}lll@{}}
\toprule
Profile & Active radii & $0\in\overline{S_\xi}$\\
\midrule
$e^{-|k|^2/\Lambda^2}$ & all $s>0$ & yes\\
$\chi(|k|/\Lambda)$, $\chi=1$ near zero & include $(0,c)$ for some $c>0$ & yes\\
$\widehat\rho(k)$, $\int\rho\ne0$ & include $(0,c)$ for some $c>0$ & yes\\
$|k|^2e^{-|k|^2/\Lambda^2}$ & all $s>0$ & yes\\
Smooth profile supported on $d\le |k|\le d'$ & contained in $[d,d']$, $d>0$ & no\\
\bottomrule
\end{tabular}
\end{center}
Here $\chi\in C_c^\infty([0,\infty))$ is real, and $\rho\in C_c^\infty(\R^3)$
is a real even charge distribution. The sharp cutoff
$\one_{\{|k|\le\Lambda\}}$ is discontinuous. The profile
$(1+|k|^2/\Lambda^2)^{-1}$ decays only as $|k|^{-2}$.
Neither satisfies \eqref{uv}.

\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=1cm,y=.7cm,font=\small,>=Stealth]
\foreach \y/\lab in {2/{Active near zero},1/{Gaps near zero},0/{Infrared cutoff}}{
 \node[anchor=east] at (-.25,\y) {\lab};
 \draw[->,navy!65] (0,\y)--(9.5,\y) node[right]{$s$};
 \draw (0,\y-.08)--(0,\y+.08) node[above=0pt]{$0$};}
\foreach \x/\z/\y in {0/6/2,7/8.6/2,4/8/1,1.5/3/1,.56/1.12/1,.21/.42/1,.08/.155/1,3/8/0}{
 \draw[line width=2pt,sea] (\x,\y)--(\z,\y);
 \foreach \t in {\x,\z} {\draw[sea,fill=white] (\t,\y) circle[radius=1.25pt];}}
\node[below] at (3,0){$d$};
\end{tikzpicture}
\caption{Examples of the open set $S_\xi$ (thick segments).
The intervals in the middle row continue towards zero.
The first two rows meet the cutoff condition of Theorem~\ref{excited}.
All three are allowed in Theorem~\ref{main}.}
\label{fig:radii}
\end{figure}

\subsection{The Hamiltonian}\label{sec:hamiltonian}
We consider $n\ge1$ identical electrons of mass $m>0$ and spin $1/2$
and $N_{\rm nuc}$ fixed nuclei at $y_A\in\R^3$ with charges $Z_A>0$.
Throughout, $a,c=1,\ldots,n$ label electrons, $A=1,\ldots,N_{\rm nuc}$
labels nuclei, and $i,j=1,2,3$ label Cartesian components when used
as spatial indices. The electron configuration is $x=(x_1,\ldots,x_n)$.
The Coulomb potential is
\[
 U(x)=-\sum_{a=1}^n\sum_{A=1}^{N_{\rm nuc}}\frac{Z_A}{|x_a-y_A|}
       +\sum_{1\le a<c\le n}\frac{1}{|x_a-x_c|}.
\]
Let $\Pas$ project onto spinors antisymmetric under simultaneous
permutations of positions and spins. Our spaces are
\[
 \widetilde\HH_{\rm el}=L^2(\R^{3n};(\C^2)^{\otimes n}),\quad
 \HH_{\rm el}=\Pas\widetilde\HH_{\rm el},\qquad
 \widetilde\HH=\widetilde\HH_{\rm el}\otimes\FF,\quad
 \HH=\HH_{\rm el}\otimes\FF .
\]
The velocity $\Pi_a/m$ of an individual electron, defined below,
need not preserve antisymmetry. We therefore define it on
$\widetilde\HH$. Our spectral assertions concern $\HH$.

\begin{df}[Electromagnetic field and minimal coupling]\label{def:ham}
At a point $z\in\R^3$ the vector potential and magnetic field are,
component by component,
\[
 \begin{aligned}
 f_z(k,\ell)&=\frac{\xi(k)}{\sqrt{|k|}}\,e(k,\ell)e^{-ik\cdot z},
 &g_z(k,\ell)&=-ik\times f_z(k,\ell),\\
 A_i(z)&=\PhiS(f_z^i), & B_i(z)&=\PhiS(g_z^i).
 \end{aligned}
\]
Thus $g_z$ is the curl of $f_z$ in $z$. To evaluate these fields at
the electrons, we use the radial coefficients
\begin{equation}\label{ham}
\begin{aligned}
 v(q)&=\sqrt s\,\xi(s\theta)e(\theta,\ell),\\
 G_a(q)&=(\Theta_{\rm rad} f_{x_a})(q)=v(q)e^{-is\theta\cdot x_a},\\
 R_a(q)&=(\Theta_{\rm rad} g_{x_a})(q)=-is\theta\times G_a(q).
\end{aligned}
\end{equation}
For each fixed $x$, $A_i(x_a)$ is an operator on $\FF$; as $x$
varies, these operators define an operator on $\widetilde\HH$.
With $p_a=-i\nabla_{x_a}$, let $\Pi_a=p_a\otimes1-\kappa A(x_a)$.
The vector $\bs_a$ of Pauli matrices acts on spin $a$. Set
\begin{equation}\tag{A.2a}\label{hamH}
\begin{aligned}
 H&=\sum_{a=1}^n\frac{(\bs_a\cdot\Pi_a)^2}{2m}
        +U\otimes1+1\otimes\hf\\
  &=\sum_{a=1}^n\frac{\Pi_a^2}{2m}+U+\hf+V_{\rm sp},\qquad
 V_{\rm sp}=-\frac{\kappa}{2m}\sum_{a=1}^n\bs_a\cdot B(x_a).
\end{aligned}
\end{equation}
In the second line and below we suppress identity factors when
the spaces are clear.
\end{df}
The vector potential contains the coefficient $\xi(k)/\sqrt{|k|}$. If
$\xi(0)\ne0$, then $f_z/\omega$ is not square integrable near $k=0$,
since $\int_{|k|<1}|k|^{-3}\dd k=\infty$. This is the infrared
singularity of the physical coupling.

The coupling $\kappa\in\R$ plays the role of the electronic charge.
In the usual charge normalization $\kappa^2$ is proportional to the
fine-structure constant, with the factor depending on units and on
the normalization of $\xi$. We vary $\kappa$ independently of $U$.
The physical value is included whenever the stated hypotheses hold.
We use $g=|\kappa|$ in estimates.

\paragraph{Spin and domains.}
At a fixed position, $\im\la G_{a,i},G_{a,j}\ra=0$, so the components
of the vector potential commute. This need not hold at different
positions. On the core of Section~\ref{sec:graph}, differentiation gives
\[
 [\Pi_{a,i},\Pi_{a,j}]=i\kappa\sum_{k=1}^3\epsilon_{ijk}\PhiS(R_{a,k}),
 \qquad (\bs_a\cdot\Pi_a)^2=\Pi_a^2-\kappa\bs_a\cdot B(x_a).
\]
This identity shows that the two lines of \eqref{hamH} agree.
The coefficient of $V_{\rm sp}$ corresponds to an electron $g$-factor of $2$.
The closure of $H$ is self-adjoint on the free operator domain
(Section~\ref{sec:graph}). For the spinless model we use
$\HH_{\rm el}=\bigwedge^n L^2(\R^3)$ and omit $V_{\rm sp}$.
The fermionic statistics are unchanged.

\subsection{Ionization threshold and binding}\label{sec:threshold}
\begin{df}[Exterior threshold]\label{def:threshold}
On the fermionic space put $E=\inf\sigma(H)$.
With $|x|=(\sum_{a=1}^n|x_a|^2)^{1/2}$ and $X=\la x\ra$, let
\[
 \Sigma=\lim_{R\to\infty}\inf\big\{\la\psi,H\psi\ra:\ \psi\in D(H),\
 \|\psi\|=1,\ \psi(x)=0\ \text{a.e. on }|x|<R\big\}.
\]
\end{df}
The infimum increases with $R$. Since
$\max_a|x_a|\le |x|\le\sqrt n\max_a|x_a|$, replacing $|x|$ by
$\max_a|x_a|$ gives the same limit. Thus $\Sigma$ is the limiting energy
when at least one electron escapes to infinity. The difference
$\Sigma-E$ is the energy needed to ionize the system from its ground
state.
\begin{ass}[Binding]\label{ass:bind}
For the coupling and the fermionic sector under consideration, $E<\Sigma$.
\end{ass}
Under a cluster binding condition, Griesemer, Lieb and Loss
\cite[Theorem~2.1]{GLL} proved the existence of a ground state for a
sharp ultraviolet cutoff. Theorem~\ref{main}(4) gives a ground state
under Assumptions~\ref{ass:uv} and~\ref{ass:bind}; its proof in
Section~\ref{sec:cons} does not use \cite{GLL}.
We write $\sigma_{\rm p}(H)$ for the set of eigenvalues of $H$.

\subsection{Bound states and external photons}\label{sec:channeldefinition}
We distinguish photons already present in a bound eigenvector from
the free photons added to it. The two sets of photon variables
belong to the first and second Fock factors, respectively.

\begin{df}[Identification]\label{def:I}
Use the canonical Fock unitary
$\Theta_{\rm F}\colon\Fb(\hh)\otimes\Fb(\hh)\to\Fb(\hh\oplus\hh)$,
determined by $\Theta_{\rm F}(\Om\otimes\Om)=\Om$ and
\[
 \Theta_{\rm F}(a^*(h)\otimes1)\Theta_{\rm F}^*=a^*(h\oplus0),\qquad
 \Theta_{\rm F}(1\otimes a^*(h))\Theta_{\rm F}^*=a^*(0\oplus h).
\]
Set
\begin{equation}\tag{A.2b}\label{ident}
 \iota(f,h)=f+h,\qquad
 I=(1_{\rm el}\otimes\Gamma(\iota))(1_{\rm el}\otimes\Theta_{\rm F})
 \colon D(I)\subset\HH\otimes\FF\longrightarrow\HH .
\end{equation}
Here $\Gamma(\iota)$ is the closed direct sum of the symmetric tensor
powers of $\iota$, on the domain where the outputs are square summable.
\end{df}
The identification merges the photons. Since $\|\iota\|=\sqrt2$,
its $p$-th tensor power has norm $2^{p/2}$, so $I$ is unbounded.
For the vectors $\phi\otimes a^*(h_1)\cdots a^*(h_p)\Om$ used in
Theorem~\ref{main}(1),
\[
 I(\phi\otimes a^*(h_1)\cdots a^*(h_p)\Om)
      =a^*(h_1)\cdots a^*(h_p)\phi,\qquad I(\phi\otimes\Om)=\phi .
\]
Section~\ref{sec:isometry} shows that these vectors lie in the domain
of $I$.

\begin{df}[Channel energy]\label{def:channel}
The full channel space and its energy operator are given by
\begin{equation}\tag{A.2c}\label{chenergyH}
 \LL=\bigoplus_{\mu\in\sigma_{\rm p}(H),\ \mu<\Sigma}\ker(H-\mu)\otimes\FF,
 \qquad \Hch|_{\ker(H-\mu)\otimes\FF}
  =\mu\, 1\otimes1+1\otimes\hf .
\end{equation}
The second term acts on the external photons. In short,
$\Hch=\bigoplus_{\mu}(\mu+\hf)$.
For $E<\Sigma'<\Sigma$ put
\begin{equation}\tag{A.2d}\label{chwindowH}
 \LL_{[E,\Sigma']}=\one_{[E,\Sigma']}(\Hch)\LL
 =\bigoplus_{\mu\in\sigma_{\rm p}(H)\cap[E,\Sigma']}
      \ker(H-\mu)\otimes\one_{[0,\Sigma'-\mu]}(\hf)\FF .
\end{equation}
\end{df}
The photons bound to the electrons are already accounted for in
$\mu$. The external photons share the remaining energy $\Sigma'-\mu$.
When $\mu=\Sigma'$, only the external vacuum is allowed. Figure~\ref{fig:channels}
illustrates the distinction between a bound level and a channel.

\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=1cm,y=.9cm,font=\small,>=Stealth]
\fill[sea!6] (0,0) rectangle (8,3.4);
\draw[densely dashed,sea!80] (8,0)--(8,3.4);
\draw[navy] (10.5,0)--(10.5,3.4);
\draw[->,navy] (-.25,0)--(12.4,0) node[right]{energy};
\foreach \x/\labelx in {0/E,2.1/\mu_1,4.1/\mu_2,8/\Sigma',10.5/\Sigma}{
\draw (\x,.08)--(\x,-.08) node[below]{$\labelx$};}
\foreach \x/\y/\llabel in {0/.7/E,2.1/1.7/\mu_1,4.1/2.7/\mu_2}{
\draw[navy!50,dotted] (\x,0)--(\x,\y);
\fill[navy] (\x,0) circle(1.7pt);
\draw[sea,very thick] (\x,\y)--(8,\y);
\draw[sea,dashed] (8,\y)--(10.5,\y);
\fill[sea] (\x,\y) circle(2pt);
\node[above right] at (\x,\y) {$\ker(H-\llabel)\otimes\FF$};}
\node[anchor=west,sea!75!black] at (0,3.05) {Window $[E,\Sigma']$};
\node[align=center,font=\footnotesize,navy] at (11.75,1.75) {Ionization\\allowed};
\end{tikzpicture}
\caption{Channel energies when there are three bound levels in the window.
Solid segments indicate the restriction in \eqref{chwindowH}.
Under the hypotheses of Theorem~\ref{excited} only the bottom row remains.}
\label{fig:channels}
\end{figure}

\clearpage
\subsection{Main results}\label{sec:results}
A \emph{hard band} is a compact interval in $(0,\infty)$.
We denote by $\hh_{\rm hard}$ the packets supported in some hard band
in the radial variable.
The sign $\epsilon=+1$ denotes outgoing states and $\epsilon=-1$
incoming states.

\pdfbookmark[3]{Theorem A. Completeness with all bound levels}{theorema}
\begin{thm}[Completeness with all bound levels]\label{main}
Fix $\kappa\in\R$. Suppose that Assumptions~\ref{ass:uv}
and~\ref{ass:bind} hold. For either sign $\epsilon$, the following
statements hold in the Pauli model \eqref{hamH} and in its spinless
fermionic version.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item For $\mu\in\sigma_{\rm p}(H)$ with $\mu<\Sigma$, $\phi\in\ker(H-\mu)$ and
$w=a^*(h_1)\cdots a^*(h_p)\Om$ with $p\ge0$ and $h_j\in\hh_{\rm hard}$,
the following limit exists in norm.
\begin{equation}\label{waveH}
 \WW_\epsilon(\phi\otimes w)
   =\lim_{t\to\infty}e^{i\epsilon tH}I\bigl(e^{-i\epsilon t\mu}\phi
             \otimes e^{-i\epsilon t\hf}w\bigr).
\end{equation}
\item The map extends to an isometry $\WW_\epsilon\colon\LL\to\HH$,
and $e^{-ivH}\WW_\epsilon=\WW_\epsilon e^{-iv\Hch}$ for all $v\in\R$.
\item For every $E<\Sigma'<\Sigma$ the restriction
\begin{equation}\label{goalH}
 \WW_\epsilon|_{\LL_{[E,\Sigma']}}\colon
       \LL_{[E,\Sigma']}\longrightarrow\one_{[E,\Sigma']}(H)\HH
\end{equation}
is unitary.
\item For every $E<\Sigma'<\Sigma$,
$\sum_{\mu\in\sigma_{\rm p}(H)\cap[E,\Sigma']}\dim\ker(H-\mu)<\infty$.
Moreover, $E\in\sigma_{\rm p}(H)$.
\end{enumerate}
\end{thm}

\begin{rem}[Consistency of the windows]\label{rem:windows}
The limit formula \eqref{waveH} is asserted on the algebraic span
of the vectors in part (1). On all of $\LL$ we use the continuous
extension in part (2). Thus the restrictions in \eqref{goalH} for
different $\Sigma'$ come from one map. Taking closures of the
increasing unions in \eqref{goalH} gives a unitary map
\[
 \WW_\epsilon\colon\one_{[E,\Sigma)}(\Hch)\LL
          \longrightarrow \one_{[E,\Sigma)}(H)\HH .
\]
By part (4), eigenvalues of $H$ below $\Sigma$ can accumulate only at $\Sigma$.
\end{rem}

\begin{ass}[Coupling to low frequencies]\label{ass:ir}
In addition to the cutoff and binding conditions, require
\[
 \kappa\ne0,\qquad 0\in\overline{S_\xi}.
\]
\end{ass}
The second condition means that $\xi$ does not vanish identically
in any ball about the origin (see the examples after
Definition~\ref{def:active} and Figure~\ref{fig:radii}).

\pdfbookmark[3]{Theorem B. Absence of excited eigenvalues}{theoremb}
\begin{thm}[Absence of excited eigenvalues]\label{excited}
Suppose that Assumptions~\ref{ass:uv}, \ref{ass:bind} and~\ref{ass:ir} hold.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item For the Pauli model with the magnetic coefficient in
\eqref{hamH},
\[
 \sigma_{\rm p}(H)\cap(E,\Sigma)=\varnothing .
\]
\item The same conclusion holds for spinless fermions with $E$ and
$\Sigma$ evaluated in that sector.
\end{enumerate}
\end{thm}
\begin{rem}[On the condition $0\in\overline{S_\xi}$]\label{rem:annulus}
The condition $0\in\overline{S_\xi}$ in Theorem~\ref{excited} cannot be
omitted. Consider one spin-$1/2$ electron and one nucleus of charge
$Z>0$. Let $\xi$ be real, smooth, nonzero and supported in an annulus
$d\le|k|\le d'$, where $d$ exceeds the gap $3mZ^2/8$ between the first two
Coulomb levels. Then for
all sufficiently small $|\kappa|>0$ the operator $H$ has an eigenvalue
$\mu_\kappa$ with $E<\mu_\kappa<\Sigma$
(Proposition~\ref{prop:annulus}). The energy of every photon that
couples to the electron exceeds the unperturbed gap.
Theorem~\ref{main} still applies, with the channel of
$\mu_\kappa$ included.
\end{rem}
\pdfbookmark[3]{Corollary. Ground-state channels}{corollary}
\begin{result}[Ground-state channels]
Under Assumptions~\ref{ass:uv}, \ref{ass:bind} and \ref{ass:ir},
the ground eigenspace $\ker(H-E)$ has positive finite dimension. For each
$E<\Sigma'<\Sigma$ and $\epsilon=\pm1$ the restriction of $\WW_\epsilon$,
\[
 \ker(H-E)\otimes\one_{[0,\Sigma'-E]}(\hf)\FF
       \longrightarrow \one_{[E,\Sigma']}(H)\HH
\]
is unitary.
\end{result}
\begin{proof}
Theorem~\ref{excited} leaves only the term $\mu=E$ in
\eqref{chwindowH}. Apply parts (3) and (4) of Theorem~\ref{main}.
\end{proof}
Each channel contains the whole eigenspace, which may be degenerate.
In the one-nucleus
model of Loss, Miyao and Spohn \cite[Theorem~5.1]{LMS}, for example,
every eigenvalue has multiplicity at least two for an odd number of electrons.

\paragraph{Energies measured from the ground state.}\label{par:K}
From now on we measure energies from the ground-state energy and
work with
\begin{equation}\tag{A.2e}\label{energyshift}
 K=H-E\ge0,\qquad \tau=\Sigma-E .
\end{equation}
An eigenvalue $\mu$ of $H$ corresponds to the eigenvalue $\lambda=\mu-E$
of $K$. We use the notation
\[
 P(\Delta)=\one_\Delta(K),\quad P_c=P([0,c]),\quad \HH_c=P_c\HH,\qquad
 \EE_\lambda=\ker(K-\lambda),\qquad \spc(K)=\{\lambda:\EE_\lambda\ne0\},
\]
where $\Delta$ is a Borel set and $c\ge0$, and we put
$\Lambda_{\rm bd}=\spc(K)\cap[0,\tau)$.
In this notation the channel space and its energy operator read
\begin{equation}\tag{A.2f}\label{chenergy}
 \LL=\bigoplus_{\lambda\in\Lambda_{\rm bd}}\EE_\lambda\otimes\FF,
 \qquad \Kch=\Hch-E=\bigoplus_{\lambda\in\Lambda_{\rm bd}}(\lambda+\hf).
\end{equation}
The intervals $[E,\Sigma']$ and $(E,\Sigma)$ become $[0,B]$ and
$(0,\tau)$, respectively, with $B=\Sigma'-E$.
For $0<B<\tau$ we write $\LL_B=\LL_{[E,E+B]}$ and
$\WW_{\epsilon,B}=\WW_\epsilon|_{\LL_B}$. Thus the subscript $B$ is
the width of the window, not its upper end. Then
\begin{equation}\tag{A.2g}\label{chwindow}
 \LL_B=\one_{[0,B]}(\Kch)\LL
 =\bigoplus_{\lambda\in\spc(K)\cap[0,B]}
      \EE_\lambda\otimes\one_{[0,B-\lambda]}(\hf)\FF .
\end{equation}
Since $e^{i\epsilon tH}e^{-i\epsilon t\mu}=e^{i\epsilon tK}e^{-i\epsilon t\lambda}$,
for $\lambda\in\Lambda_{\rm bd}$ and $w$ as in Theorem~\ref{main}(1),
\eqref{waveH} takes the form
\begin{equation}\label{wave}
 \WW_\epsilon(\phi\otimes w)
   =\lim_{t\to\infty}e^{i\epsilon tK}I\bigl(e^{-i\epsilon t\lambda}\phi
             \otimes e^{-i\epsilon t\hf}w\bigr),
 \qquad \phi\in\EE_\lambda.
\end{equation}
Part (3) of the theorem states that
\begin{equation}\label{goal}
 \WW_{\epsilon,B}\colon
       \LL_B\longrightarrow\one_{[0,B]}(K)\HH
 \quad\text{is unitary.}
\end{equation}
Theorem~\ref{excited} states $\spc(K)\cap(0,\tau)=\varnothing$.

\paragraph{Conventions for the proofs.}
Fix $0<B<b<\tau$. The larger window allows us to approximate
vectors in $\HH_B$ without losing uniform localization.
Constants may depend on $B,b,\kappa,\xi,n,m$ and the nuclear charges
and positions. We need no uniformity as $b\uparrow\tau$.
Part~B uses Section~\ref{sec:graph} and \eqref{marks}, independently
of surjectivity or the existence of a ground state.

\Needspace{12\baselineskip}
\paragraph{Outline of the proof of Theorem~\ref{main}.}\label{outlineA}
Fix a sign $\epsilon$ and let $P_{\bd}$ project onto the closed span
of all eigenvectors in $\HH_B$. If the channels fail to span $\HH_B$,
choose unit vectors in their orthogonal complement in this space,
with spectral support approaching the lower edge of the spectrum on
that complement. Approximation and time evolution as in
Section~\ref{sec:prop} give unit vectors $w_j$ and frequencies
$r_j\downarrow0$.

We separate soft photons in two ways. The isometry $J=J_{r_j}$ uses
the Fourier variable conjugate to the photon energy and keeps the
half-line selected by the time direction $\epsilon$
(Section~\ref{sec:split}).
The isometry $Z_{r_j}$ transfers all photons with $s\le r_j$ to a
separate Fock space. We prove
\[
 \|(P_{\bd}\otimes1)J w_j\|\longrightarrow0,
 \qquad
 \|((1-P_{\bd})\otimes1)Z_{r_j} w_j\|\longrightarrow0 .
\]
For the first limit we show that $J$ nearly preserves orthogonality
to the bound channels (Section~\ref{sec:compare}) and apply this
estimate to the sequence of Section~\ref{sec:prop}. For the second,
we retain the energy of the removed photons. At any prescribed
accuracy, a single finite-dimensional subspace approximates the
physical factor along the sequence. This gives a spectral estimate
that is uniform in the position of the energy interval, even if the
lower edge is an eigenvalue of $K$ on $\HH$
(Section~\ref{sec:finish}).

The two splittings use different auxiliary spaces. Projecting the
physical low-frequency modes onto the vacuum changes the first image
by a vanishing error. The projected vector is obtained from the second
image by a contraction on the auxiliary factor
(Section~\ref{sec:finish}). Hence
\[
 \|((1-P_{\bd})\otimes1)Jw_j\|
 \le \|((1-P_{\bd})\otimes1)Z_{r_j}w_j\|+o(1).
\]
Both orthogonal components of $Jw_j$ would tend to zero, contrary
to $\|Jw_j\|=1$. The detailed estimates are in
Sections~\ref{sec:split}--\ref{sec:finish}. Section~\ref{sec:cons}
then proves finite total multiplicity and existence of a ground state.

\noindent The next section establishes the domain and localization
estimates used by both proofs. In Part~A we fix the sign $\epsilon$ once and
for all.
\section{Fermionic symmetry, domains and localization}\label{sec:graph}
\subsection{Individual components and permutation symmetry}
We use the kinetic momenta $\Pi_a$, which are $m$ times the electron
velocities. Their individual components act on the labelled space
$\widetilde\HH$ and need not preserve antisymmetry.
For example, when $n=2$, let $S$ interchange both the position and
spin labels. Then $\Pas=(1-S)/2$. For $u$ in the fermionic form
domain $\QQ$ defined below, $\Pi_{1,i}u$ belongs to $\widetilde\HH$ and
\[
 S\Pi_{1,i}u=\Pi_{2,i}Su=-\Pi_{2,i}u,\qquad
 \Pas\Pi_{1,i}u=\tfrac12(\Pi_{1,i}+\Pi_{2,i})u .
\]
Inserting $\Pas$ between two momentum factors would therefore
remove the relative velocity. The permutation-invariant sums
$G_{1,i}\Pi_{1,i}+G_{2,i}\Pi_{2,i}$ and $\sum_a\bs_a\cdot R_a$
preserve antisymmetry, as does multiplication by $x_1+x_2$ on its
natural domain.

For general $n$ we likewise evaluate products of position, velocity
and spin components on $\widetilde\HH$ before restricting invariant
sums to $\HH$. We write $D_x=\sum_a x_a$. In integrations by parts
with $G_a(q)\cdot\Pi_a$, transversality gives
\[
 \sum_i\partial_{a,i}G_{a,i}(q)=-is\theta\cdot G_a(q)=0.
\]

\subsection{Construction at arbitrary fixed coupling}\label{sec:domains}
Under his cutoff assumptions, Hiroshima
\cite[Theorem~1.3 and Corollary~1.4]{H02} proved self-adjointness on
the free domain and a graph norm estimate at arbitrary coupling.
Hasler and Herbst \cite[Corollary~8]{HH} also allow noncommuting
field components. Under \eqref{uv} we show that the interaction leaves
both the operator and the form domains unchanged. The estimates are
uniform for $|\kappa|\le M$. The powers of the photon energy matter
because $R_a$ contains one more factor of $s$ than $G_a$.

\paragraph{Free domains and a core.}
Let $T=\sum_a p_a^2/(2m)$ and $D_0=T+1+\hf$. We use the spaces
\[
 \GG=D(D_0),\qquad \|u\|_{\GG}=\|D_0u\|,\qquad
 \QQ=D(D_0^{1/2}),\qquad \|u\|_{\QQ}=\|D_0^{1/2}u\|.
\]
The notation applies on both $\widetilde\HH$ and $\HH$.
Let $\CC$ be the linear span of tensors of smooth compactly supported
spinors and finite products of creation operators applied to the
vacuum. Each packet has the form $f(s)\eta(\theta,\ell)$ with
$f\in C_c^\infty(0,\infty)$ and $\eta\in\angK$.

\begin{prop}[Operator and form domains]\label{prop:domains}
Under Assumption~\ref{ass:uv}, for each $\kappa\in\R$ the operator
$H$ on $\CC$ is essentially self-adjoint and bounded below. Its
closure has domain $\GG$ and form domain $\QQ$ on both spaces, and
$\Pas$ reduces the labelled Hamiltonian. For $|\kappa|\le M$ one
can choose $c_M$ so that, uniformly in this range,
\[
 \|(H+c_M)\psi\|\asymp_M\|\psi\|_{\GG}\quad(\psi\in\GG),\qquad
 \|(H+c_M)^{1/2}\psi\|\asymp_M\|\psi\|_{\QQ}\quad(\psi\in\QQ).
\]
\end{prop}

\noindent\emph{Proof.}
To prove that $\CC$ is a core for $D_0$, first truncate the commuting
energies $T$ and $\hf$. On the tensor product of the truncated spectral
subspaces, $D_0$ is bounded, so finite sums of simple tensors are dense
in its graph norm. Approximate each electronic factor in the graph
norm of $T$ by smooth compactly supported spinors. In each field
factor, truncate the photon number and restrict every radial variable
to a compact band. These cutoffs converge to the identity in the
graph norm of $\hf$. The energy is bounded on each resulting box,
so it suffices to approximate in $L^2$ by symmetrized products of the
packets above. Since $\Pas$ commutes with $D_0$, applying
$\Pas$ gives a core in $\HH$, also denoted by $\CC$.

Hardy's inequality in $x_a$ gives
$\||x_a-z|^{-1}u\|\le2\|\nabla_a u\|$ for $z=y_A$ or $z=x_c$,
$c\ne a$. In the latter case we hold $x_c$ fixed and then integrate
over it. Summing over the finitely many pairs gives
$\|Uu\|\le C\|p u\|$, where $p$ denotes the array of momenta.
By interpolation and Cauchy--Schwarz, $U$ has relative bound zero
with respect to $T$, both as an operator and as a form. In particular,
replacing $T$ in $D_0$ by $\hp-\inf\sigma(\hp)$, with $\hp=T+U$ in
the fermionic sector, gives equivalent graph and form norms there.

\paragraph{Bounds for the field operators.}
Put $Y=1+\hf$, so that $D_0=T+Y$. For $c(h)=\|h/\sqrt s\|+\|h\|+\|\sqrt s h\|$ we use
\begin{equation}\label{fg}
 \|a^\#(h)u\|\le c(h)\|Y^{1/2}u\|,\qquad
 \|Y^{1/2}a^\#(h)u\|\le Cc(h)\|Yu\|.
\end{equation}
Here $a^\#(h)$ denotes either $a(h)$ or $a^*(h)$.
The two estimates hold on $D(Y^{1/2})$ and $D(Y)$, respectively.
For the first, Cauchy--Schwarz gives
\[
 \|a(h)u\|^2\le\|h/\sqrt s\|^2\int s\|a_qu\|^2\dd q
   =\|h/\sqrt s\|^2\|\hf^{1/2}u\|^2 .
\]
For creation we use
$\|a^*(h)u\|^2=\|a(h)u\|^2+\|h\|^2\|u\|^2$.
The first estimate thus needs only the first two terms of $c(h)$.

For the second estimate, apply the same energy identity to
$a^\#(h)u$. Commuting $a_q$ through $a^\#(h)$ gives an extra term
$h(q)u$ only in the creation case. Its squared norm in $L^2(s\dd q)$
is $\|\sqrt s h\|^2\|u\|^2$. To bound the term common to both cases,
use the first estimate and
\[
 \int s\|Y^{1/2}a_qu\|^2\dd q\le\la u,\hf Y u\ra .
\]
Indeed, on each photon sector the multiplier on the left is
$\sum_i s_i(1+\sum_{j\ne i}s_j)$. Including the omitted energy in
each summand gives the form on the right,
$\|\hf^{1/2}Y^{1/2}u\|^2$. We first prove \eqref{fg} with cutoffs on
photon number and energy, then remove the cutoffs by closedness.

We apply these estimates at each electron configuration $x$, with
bounds independent of $x$. For $G_a$, squaring the three norms in
$c(G_a)$ separately and adding gives a radial integrand bounded by
$C(1+s+s^2)\la s\ra^{-6}$. For $R_a$ the corresponding bound is
$C(s^2+s^3+s^4)\la s\ra^{-6}$. Both are integrable.
For $sG_a$ we need only the first field estimate, with constant
$\|\sqrt{s}G_a\|+\|sG_a\|$.

The joint spectral calculus for $T,Y$ and $2\sqrt{ty}\le t+y$ give
$\|Y^{1/2}p u\|+\|Yu\|\le C\|D_0u\|$.
On $\CC$ we may differentiate $\PhiS(G_a)$ since $sG_a$ is square
integrable. The derivatives cancel in the sum over components by
transversality. Thus $H=T+U+\hf+V$ with
\[
 V=-\frac{\kappa}{m}\sum_a\PhiS(G_a)\cdot p_a+
 \frac{\kappa^2}{2m}\sum_{a,i}\PhiS(G_{a,i})^2+V_{\rm sp}.
\]
For $l=(a,i)$, the first estimate in \eqref{fg} bounds
$\|\PhiS(G_l)p_lu\|$ by $C\|Y^{1/2}p_lu\|$. Applying both estimates
in succession bounds $\|\PhiS(G_l)^2u\|$ by $C\|Yu\|$. By graph
density, $H$ therefore extends to a symmetric operator on $\GG$.
Since $V$ is polynomial in $\kappa$, this extension depends
Lipschitz continuously on $\kappa$ in the operator norm from $\GG$
to the ambient Hilbert space for $|\kappa|\le M$.

\paragraph{Comparison of the quadratic forms.}
On $\CC$ the upper bound for the form follows from \eqref{fg} and the
potential estimate. For the lower bound, \eqref{fg} gives
$\|pu\|^2\le 2\|\Pi u\|^2+C_M\|Y^{1/2}u\|^2$.
Choose $\eta>0$ so that $2\eta\le(2m)^{-1}$ and $\eta C_M\le1/4$.
It follows that
\[
 (2m)^{-1}\|\Pi u\|^2+\|Y^{1/2}u\|^2
 \ge\eta\|pu\|^2+\tfrac34\|Y^{1/2}u\|^2 .
\]
The negative part of the potential is bounded in form by
$\eta\|pu\|^2/2+C_{\eta}\|u\|^2$. For the spin term we use
\[
 |\la u,V_{\rm sp}u\ra|\le C_M\|u\|\|Y^{1/2}u\|
 \le \tfrac14\|Y^{1/2}u\|^2+C'_M\|u\|^2 .
\]
These bounds leave positive coefficients for both the kinetic
and the field energy. Choosing $c_M$ sufficiently large, we obtain
$H+c_M\ge1$ and $\la u,(H+c_M)u\ra\asymp_M\|u\|_{\QQ}^2$.

\paragraph{Comparison of the graph norms.}
To bound the free graph norm by the interacting one, we first
estimate the field energy. For $u\in\CC$ we have $Yu\in\CC$ and
$\Pi_lu\in D(Y)$ since $sG_l$ is square integrable. We may therefore
move one factor $\Pi_l$ to the first argument of the inner product and
write $\Pi_lYu=Y\Pi_lu+[\Pi_l,Y]u$. Taking real parts gives
\begin{equation}\label{reverse}
\begin{aligned}
 \re\la Yu,(H+c_M)u\ra={}&
 \frac{\|Y^{1/2}\Pi u\|^2}{2m}+\|Yu\|^2+(c_M-1)\|Y^{1/2}u\|^2\\
 &+\la Y^{1/2}u,UY^{1/2}u\ra+\re\la Yu,V_{\rm sp}u\ra\\
 &+\frac1{2m}\sum_l\re\la[\Pi_l,Y]u,\Pi_lu\ra .
\end{aligned}
\end{equation}
The commutator is
$[\Pi_l,Y]=\tfrac{\kappa}{\sqrt2}(a^*(sG_l)-a(sG_l))$, so its norm on $u$ is at most
$C_M\|Y^{1/2}u\|$. For any $\delta>0$, the absolute values of the
spin and commutator terms in \eqref{reverse} are bounded in sum by
\[
 \delta\big(\|Yu\|^2+\|Y^{1/2}\Pi u\|^2\big)
 +C_{\delta,M}\|Y^{1/2}u\|^2 .
\]
The negative part of the potential contributes at most
$\delta\|pY^{1/2}u\|^2+C_\delta\|Y^{1/2}u\|^2$. Here \eqref{fg} gives
$\|pY^{1/2}u\|\le\|Y^{1/2}\Pi u\|+C_M\|Yu\|$. Choose $\delta$ small
enough to absorb the terms in $\|Yu\|^2$ and $\|Y^{1/2}\Pi u\|^2$.
Then increase $c_M$ to absorb the terms in $\|Y^{1/2}u\|^2$.
Cauchy--Schwarz on the left of \eqref{reverse} gives
\[
 \|Yu\|^2+\|Y^{1/2}\Pi u\|^2
 \le C_M\|Yu\|\|(H+c_M)u\|.
\]
Dropping the second term on the left bounds $\|Yu\|$. Substitution
and the preceding estimate for $pY^{1/2}u$ then yield
\[
 \|Yu\|+\|Y^{1/2}p u\|\le C_M\|(H+c_M)u\|.
\]
The estimates for $U$ and $V$ bound $\|Uu\|+\|Vu\|$ by the same
right-hand side. Subtracting $U+V+c_M-1$ from $H+c_M$ gives the
reverse graph bound. Thus $\|D_0u\|\asymp_M\|(H+c_M)u\|$ on $\CC$
and, by density, on $\GG$.

\paragraph{Continuation in the coupling.}
Write $A_\gamma=H_\gamma+c_M$, where $\gamma$ denotes the coupling.
The Kato--Rellich theorem \cite[Theorem~X.12]{RS2} applies at
$\gamma=0$ since $U$ has relative bound zero with respect to $T+\hf$.
Thus $A_0$ is self-adjoint on $\GG$ and invertible since $A_0\ge1$.
Whenever $A_\gamma$ is onto, the graph estimate gives
$\|A_\gamma^{-1}\|_{\HH\to\GG}\le C_M$, with the analogous bound
on the labelled space. In the factorization
\[
 A_{\gamma'}=\big[1+(A_{\gamma'}-A_\gamma)A_\gamma^{-1}\big]A_\gamma
\]
the Lipschitz estimate bounds the norm of the perturbation of the
identity by $C'_M|\gamma'-\gamma|$. The constant $C'_M$ is independent of
the starting point $\gamma$. By the Neumann series, each step of length less
than $1/(2C'_M)$ preserves invertibility. Finitely many steps from
zero cover $[-M,M]$. The bounded symmetric inverse is self-adjoint,
so $A_\gamma$ is self-adjoint on $\GG$. Permutation invariance
extends from the core to $\GG$, so $\Pas$ reduces $A_\gamma$.
By the form comparison, completing the operator core in the form
norm gives $\QQ$. On $\HH$ the norm of $\QQ$ is equivalent to
$\|(K+1)^{1/2}u\|$.

The direct pairing of the spin term with $Yu$ in \eqref{reverse}
is important at the ultraviolet endpoint.
Commuting $Y$ through $V_{\rm sp}$ would involve $sR_a$. For instance,
when $\xi=\la k\ra^{-3}$, the sum $\sum_i\|sR_{a,i}\|^2$ contains
a positive multiple of the divergent integral
$\int_1^\infty s^5(1+s^2)^{-3}\dd s$.

\hfill$\square$
\subsection{Exponential and weighted graph estimates}\label{sec:localization}
We now work in the fermionic sector. For exponential localization in
the Hilbert space norm, see Griesemer \cite[Theorems~1 and~2]{G}.
\begin{prop}[Localization below ionization]\label{prop:localization}
Suppose that Assumptions~\ref{ass:uv} and~\ref{ass:bind} hold and fix $0<b<\tau$.
Then $e^{\alpha X}P_b\colon\HH\to\QQ$ is bounded for some $\alpha>0$,
and \eqref{loc} holds for every integer $j\ge0$ on $\HH_b$.
Both estimates are uniform along the time evolution of a unit vector
in $\HH_b$.
\end{prop}
\noindent\emph{Proof.} Since $\HH_b$ is invariant under $e^{-itK}$,
it suffices to establish the bounds on $\HH_b$.

Choose $c>0$ with $b+5c<\tau$ and write $K[\psi]$ for the quadratic
form of $K$.
By the definition of $\Sigma$, we have
$K[\psi]\ge(b+5c)\|\psi\|^2$ for $\psi\in D(H)$ supported outside a
sufficiently large ball. The same bound holds for vectors in the
form domain supported outside a slightly larger ball. To see this,
multiply core approximations of such a $\psi$ by a smooth symmetric
cutoff that vanishes on the first ball and equals one outside the
second. The products satisfy the bound and still converge in the form norm,
since the cutoff acts boundedly on $\QQ$ and leaves $\psi$ unchanged.

Take a smooth real radial partition $\chi_1^2+\chi_2^2=1$ with
$\chi_1$ supported in $X\le R$ and $\chi_2$ supported in the exterior
region just obtained. By enlarging the transition region we can make
$(2m)^{-1}\sum_i|\nabla\chi_i|^2\le c$. The product rule for $\Pi_a$
and $\sum_i\chi_i\nabla\chi_i=0$ give the IMS localization formula
and the resulting lower bound
\[
 K[\psi]=\sum_{i=1}^2 K[\chi_i \psi]
       -(2m)^{-1}\sum_{i=1}^2\|\psi\nabla\chi_i\|^2
 \ge (b+3c)\|\psi\|^2-C\|\one_{X\le R}\psi\|^2 .
\]
Here we used $K\ge0$ on the interior part and the exterior form
bound on the other part.

Set $w=\exp(\alpha\min(X,L))$ with $\alpha>0$ and $\alpha^2/(2m)\le c$.
For each finite $L$, multiplication by $w$ preserves $\QQ$ because
$w$ is bounded and Lipschitz. For $\psi\in\HH_b\subset D(K)$ we test
the form against $w^2\psi\in\QQ$. This requires no second derivatives
of $w$ and gives
\[
 K[w\psi]=\re\la w\psi,wK\psi\ra+(2m)^{-1}\|\psi\nabla w\|^2.
\]
For $\|\psi\|=1$ we have $\|wK\psi\|\le b\|wP_b\|$ since $K\psi\in\HH_b$.
The gradient term is at most $c\|w\psi\|^2$. Applying the preceding
lower bound to the weighted vector gives
\[
 (b+2c)\|w\psi\|^2\le b\|wP_b\|^2+C e^{2\alpha R}.
\]
Taking the supremum over all such unit vectors $\psi$ gives
$2c\|wP_b\|^2\le C e^{2\alpha R}$. The form identity now bounds
$\|w\psi\|_{\QQ}$ uniformly in $L$. Monotone convergence gives
$e^{\alpha X}\psi\in\HH$, so $w\psi$ converges to this vector in norm.
A subsequence converges weakly in $\QQ$ to the same limit by the
continuous embedding of $\QQ$ in $\HH$. Weak lower semicontinuity
then gives a bounded map $e^{\alpha X}P_b:\HH\to\QQ$.

To pass to the graph norm we use smooth truncations of polynomial
weights. For any integer $j\ge0$ set $w_R=X^j\chi(x/R)$, where
$\chi$ is smooth, radial, compactly supported and equal to one near
the origin. The product rule on $\CC$ extends by graph density to
$\psi\in\GG$ and gives
\[
 K w_R\psi=w_RK\psi-i\nabla w_R\cdot\Pi \psi/m-(\Delta w_R)\psi/(2m).
\]
For $\psi\in\HH_b$ the exponential form bound applies to both $\psi$ and
$K\psi$. It also controls $e^{\alpha X}\Pi \psi$ by the local product rule
and $|\nabla X|\le1$. The first two derivatives of $w_R$ are bounded
by $C_j X^j$ for $R\ge1$, so each term on the right converges in norm
by dominated convergence. Closedness of $K$ gives $X^j\psi\in\GG$ with
a uniform graph bound. In particular,
\begin{equation}\label{loc}
 q_j(\psi)+\|X^jY\psi\|
 +\|X^jY^{1/2}p \psi\|+\|X^jY^{1/2}\Pi \psi\|\le C_{j,b}\|\psi\|,
 \quad q_j(\psi)=\|D_0 X^j \psi\|.
\end{equation}
For any $\psi$ with $u=X^j\psi\in\GG$, the product rule on the
labelled space gives
$X^j\Pi_l\psi=p_lu+ij(\partial_l X/X)u-\kappa\PhiS(G_l)u$.
After applying $Y^{1/2}$, the mixed estimate, $|\nabla X|\le1$ and
\eqref{fg} bound these terms by $C_j q_j(\psi)$. Omitting the field
term gives the bound for $p_l$. Since $X^j$ commutes with $Y$, we have
$X^jY\psi=Yu$, so the bound for $X^jY\psi$ follows from
$\|Yu\|\le\|D_0u\|$.

\Needspace{7\baselineskip}
\hfill$\square$
\section{Wave operators and the lower spectral edge}\label{sec:hard}
Fix the sign $\epsilon$. We construct the channel isometry and study
the vectors in $\HH_B$ orthogonal to its range. Asymptotic
annihilation preserves this orthogonality and lowers the energy
by that of the removed photon. This will restrict the energies of
asymptotic photons near the lower spectral edge of the complement.
Given finitely many levels below $\tau$, choose $0<B'<b'<\tau$
with all these levels in $[0,B']$. For this finite set we can use
$B',b'$ in place of $B,b$ in the next two subsections. The isometry
is independent of this choice.

\subsection{Moments on one fixed band}
Let $I_0=[l,l_+]$, $0<l<l_+<\infty$, $M_0=1+N_{I_0}=1+\dg(\one_{I_0})$.
Let $K\phi=\lambda\phi$ with $\|\phi\|=1$ and $\lambda\in[0,B]$.
For integers $p',j\ge0$ we claim
\begin{equation}\label{mom}
 \|M_0^{p'}\phi\|_{\QQ}+\|X^j M_0^{p'}\phi\|
 +\|X^j M_0^{p'}\Pi\phi\|\le C_{I_0,p',j,B}.
\end{equation}
These estimates will justify arbitrarily long products of creation
operators with packets in the band. We require no uniformity as
$l\downarrow0$.

\paragraph{Decomposition by photon number in the band.}
Write $N_0=N_{I_0}$ and $P[k]=\one_{\{k\}}(N_0)$, with $P[k]=0$ for
$k<0$. Since $P[k]$ commutes with $D_0$, these projections are
mutually orthogonal in $\QQ$ and in its dual $\QQ^*$ with pivot $\HH$.
We also use them on the labelled space.

Only the part of a field coefficient supported in $I_0$ can change
the number of photons in the band, and then by at most one. This
holds first on vectors of finite total photon number and extends to
$\QQ$ by \eqref{fg}, since total number cutoffs commute with $D_0$
and converge strongly to the identity on $\QQ$. Thus
$\Pi_\nu:\QQ\to\widetilde\HH$, $\nu=(a,i)$, shifts the band number by
$0,\pm1$.

In the kinetic form $\sum_\nu\la\Pi_\nu z,\Pi_\nu \psi\ra$ the two
shifts can differ by at most two. The spin term changes the band
number by at most one, and $U+\hf-E$ preserves it. Thus, as an
identity of operators from $\QQ$ to $\QQ^*$, we have
\[
 K=\sum_{|d|\le2}K_d,\qquad K_d=\sum_{k\ge0}P[k+d]KP[k] .
\]
For fixed $d$ the output projections are orthogonal. In particular
\[
 \sum_{k\ge0}\|P[k+d]KP[k]\psi\|_{\QQ^*}^2
 \le \|K\|_{\QQ\to\QQ^*}^2\sum_{k\ge0}\|P[k]\psi\|_{\QQ}^2
 =\|K\|_{\QQ\to\QQ^*}^2\|\psi\|_{\QQ}^2 .
\]
The sums thus converge strongly from $\QQ$ to $\QQ^*$. The form
argument allows for the fact that sharp band projections need not
preserve the smooth core.

\paragraph{Induction on the moment.}
We estimate $M_0^j\phi$ using a bounded multiplier to avoid assuming
in advance that the moment exists. Put
$f(k)=(1+k)/(1+\delta k)$ and $F_j=f(N_0)^j$ for $0<\delta<1$.
When $k+d\ge0$ and $|d|\le2$, the ratio $f(k+d)/f(k)$ is at most
three and $|f(k+d)-f(k)|\le2$. Set $z=F_j\phi$ for $j\ge1$.
Commuting $F_j$ through $K$ in $(K-\lambda)\phi=0$ gives
\[
 (K-\lambda)z=\sum_{|d|\le2}K_d
 \frac{f(N_{I_0})^j-f(N_{I_0}+d)^j}{f(N_{I_0})^{j-1}} F_{j-1}\phi
\]
in $\QQ^*$. We set the fraction to zero on blocks with $k+d<0$.
On each remaining input block $k$, the two orders of composition
give the multipliers $f(k)^j$ and $f(k+d)^j$. Factoring the difference
of powers bounds the fraction by $2j3^{j-1}$ independently of
$\delta$. Since the multiplier commutes with $D_0$, the same bound
holds in $\QQ$.

For $j=0$ the form comparison gives $\|\phi\|_{\QQ}\le C_B$.
Suppose $\|F_{j-1}\phi\|_{\QQ}$ is bounded independently of $\delta$.
The right-hand side of the commutator identity is then uniformly
bounded in $\QQ^*$. Pairing with $z$ gives the first inequality below.
To control the norm on its right-hand side, split at $N_0=L$ and
use $f(k)\le1+k$ for $k\le L$ and $lN_0\le\hf$ on the remaining
sectors. We obtain
\[
 \|(K+1)^{1/2}z\|^2\le(1+B)\|z\|^2+C_j\|z\|_{\QQ},\qquad
 \|z\|^2\le(1+L)^{2j}+(lL)^{-1}\|z\|_{\QQ}^2 .
\]
Since $K+1\ge c_0D_0$ as forms, taking $L>2(1+B)/(c_0 l)$ yields
\[
 \tfrac12c_0\|z\|_{\QQ}^2
 \le (1+B)(1+L)^{2j}+C_j\|z\|_{\QQ}.
\]
This bounds the form norm uniformly and completes the induction.
Letting $\delta\downarrow0$ in
$\sum_k f(k)^{2j}\|P[k]\phi\|_{\QQ}^2$ gives the bound for
$\|M_0^j\phi\|_{\QQ}$ by monotone convergence.

The shifts $\Pi_{\nu,d}=\sum_kP[k+d]\Pi_\nu P[k]$ are bounded from
$\QQ$ to $\widetilde\HH$ by the same orthogonality argument.
On finite sums of band number sectors we have
$M_0^j\Pi_{\nu,d}=\Pi_{\nu,d}(M_0+d)^j$.
Apply this identity to the band number truncations of $\phi$.
The right-hand side converges by the form norm estimate just proved.
Closedness of $M_0^j$ on the labelled space then gives all band
moments of $\Pi_\nu\phi$. Finally, $X$ and $M_0$ strongly commute,
so Cauchy--Schwarz gives, for $\psi=\phi$ or $\psi=\Pi_\nu\phi$,
\[
 \|X^jM_0^{p'}\psi\|^2\le\|X^{2j}\psi\|\,\|M_0^{2p'}\psi\|.
\]
Together with \eqref{loc} this proves \eqref{mom}. No moment of the
total photon number has been assumed.

\subsection{The channel isometry}\label{sec:isometry}
\begin{rem}[Sector formula for the identification]\label{rem:I}
The identification $I$ merges the physical and external photons.
For $z\in\HH\otimes\FF$, write $z_{j,k-j}$ for its component
with $j$ physical and $k-j$ external photons. Expanding the symmetric
tensor power of $\iota$ in \eqref{ident} gives
\[
 (Iz)_k=\sum_{j=0}^k\binom{k}{j}^{1/2}
       \operatorname{Sym}_k z_{j,k-j},
\]
where $\operatorname{Sym}_k$ symmetrizes all $k$ photon variables.
By Cauchy--Schwarz the map to each fixed sector has norm at most
$2^{k/2}$. Thus $z_n\to z$ and $Iz_n\to \psi$ imply $\psi_k=(Iz)_k$ for
every $k$, proving that $I$ is closed on its natural domain
$\sum_k\|(Iz)_k\|^2<\infty$.\end{rem}
\paragraph{Product bounds.}
For $w=\prod_{i=1}^p a^*(h_i)\Om$ with packets in $I_0$ and
$\psi\in D(M_0^{p/2})$,
\[
 I(\psi\otimes w)=\prod_i a^*(h_i)\psi,\qquad
 \|I(\psi\otimes w)\|\le C_p\|M_0^{p/2}\psi\|\prod_i\|h_i\|.
\]
The bound holds for any ordered product of $p$ creation and
annihilation operators in the band. If the initial band number is $k$,
each successive factor has norm at most
$\sqrt{k+p}\,\|h_i\|$ on the sector it acts on. Distinct initial
sectors give orthogonal outputs because the net change is fixed.
The same bounds for partial products and closedness of each factor
allow us to remove the band number cutoff. The identity for $I$
holds first on finite total photon sectors and then by closedness
of $I$.

\paragraph{Commutation with the Hamiltonian.}
The following identities hold on $\CC$ after smearing the photon
variables with band packets. We use $a_q$ only as a kernel.
We call a photon variable \emph{marked} when we single it out by the
kernel $\psi\mapsto a_q\psi$.
In the Segal normalization $[a_q,\PhiS(h)]=h(q)/\sqrt2$. Thus
each marked field contributes one factor $1/\sqrt2$.
\begin{equation}\label{marks}
\begin{aligned}
 [a_q,K]&=s a_q+C_q,&
 C_q&=-\frac{\kappa}{\sqrt2\,m}\sum_a G_a(q)\cdot\Pi_a
      -\frac{\kappa}{2\sqrt2\,m}\sum_a\bs_a\cdot R_a(q),\\
 [a_{q'},C_q]&=D_{q'q},&
 D_{q'q}&=\frac{\kappa^2}{2m}\sum_a G_a(q')\cdot G_a(q).
\end{aligned}
\end{equation}
In the first identity, transversality makes the two contributions
from the kinetic energy equal after summation over components.
Only the field part of $\Pi_a$ contributes to the second identity.
Since $D_{q'q}$ acts by multiplication in the electron variables,
all further commutators with annihilators vanish.

For $h_1,\ldots,h_p$ supported in $I_0$, let
$A_L^*=\prod_{i\notin L}a^*(h_i)$. Put $C(h)=\int\overline{h(q)}C_q\dd q$ and
$D(h,h')=\int\overline{h(q)h'(q')}D_{q'q}\dd q\dd q'$.
We claim that $A_\varnothing^*\phi\in D(K)$ and
\begin{equation}\label{prod}
\begin{aligned}
 (K-\lambda)A_\varnothing^*\phi
 ={}&\sum_i A_{\{i\}}^*\big(a^*(s h_i)+C(h_i)^*\big)\phi\\
    &+\sum_{i<j} A_{\{i,j\}}^*D(h_i,h_j)^*\phi .
\end{aligned}
\end{equation}
To prove the domain assertion together with the formula, start with
$K$ acting on a test vector $z\in\CC$. In
$\la Kz,A_\varnothing^*\phi\ra$ move the creation operators onto
$Kz$ as annihilators. Commute these through $K$ by \eqref{marks},
placing each source to the left of the remaining annihilators.
Each annihilator contracts a test packet to a scalar and thus
preserves $\CC$. When $K$ reaches the far left, we can therefore
move it onto $\phi$ and use $K\phi=\lambda\phi$. Each time an annihilator
meets a source, the second commutator contributes one term. Each
unordered pair occurs exactly once.

To justify these operations, note that $Kz$ has compact electron
support and finite photon number. For a vector with at most $k$
photons, the $L^2$ norm of the kernel with $j$ marked photons is
at most $k^{j/2}$ times the norm of the vector. Cauchy--Schwarz
therefore justifies smearing and interchanging the integrals.
When we move the sources to the second argument of the inner product,
the derivatives of the coefficients multiplying $\Pi_a$ sum to zero
by transversality. Taking adjoints conjugates the coefficients and
leaves the Hermitian Pauli matrices unchanged. The vectors
$C(h_i)^*\phi$ and $D(h_i,h_j)^*\phi$ have all band moments by
\eqref{mom}, since the bounded coefficients multiplying $\Pi\phi$
and $\phi$ commute with $N_0$. Thus the right side $F$ of
\eqref{prod} belongs to $\HH$ and
$\la (K-\lambda)z,A_\varnothing^*\phi\ra=\la z,F\ra$ for $z\in\CC$.
Since $((K-\lambda)|_{\CC})^*=K-\lambda$, this proves both
the domain assertion and \eqref{prod}.

\paragraph{Existence of the limits.}
For real times of either sign, write $u_t=e^{-itK}u$ and
$h_t=e^{-its}h$. First take packets of the type defining $\CC$, with
radial support in the interior of the band. Denote by $A_L^*(t)$
the product with $h_i$ replaced by $h_{i,t}$. By \eqref{mom}, the
product bounds and Cauchy--Schwarz on the band, each term on the
right of \eqref{prod} has norm at most $C_{I_0,p,B}\prod_i\|h_i\|$
for $\|\phi\|=1$. Multilinearity gives continuity of
$A_\varnothing^*(t)\phi$ in the graph norm of $K$. The product
bound also gives differentiability in $\HH$ since
$\partial_t h_{i,t}=-is h_{i,t}$ in $\hh$. We may therefore
differentiate the comparison vector in \eqref{wave} to obtain
\[
\begin{aligned}
 \frac{\mathrm d}{\mathrm d t}
 \big(e^{it(K-\lambda)}A_\varnothing^*(t)\phi\big)
 &=i e^{it(K-\lambda)}
 \bigg(\sum_i A_{\{i\}}^*(t)C(h_{i,t})^*\phi\\
 &\qquad+\sum_{i<j}A_{\{i,j\}}^*(t)D(h_{i,t},h_{j,t})^*\phi\bigg).
\end{aligned}
\]
Indeed, the packet derivatives cancel the terms containing $a^*(sh_{i,t})$.

In each source we integrate twice by parts in one radial variable.
For a pair we integrate the other variable absolutely. Each derivative
of a plane wave costs at most a factor $X$. After factoring out
the angular parts of the packets, the remaining coefficients, including
those in $R_a$, have bounded radial derivatives through order two on
the band by \eqref{uv}. The angular factors are integrable by
Cauchy--Schwarz. For $|t|\ge1$ the resulting
coefficients are bounded by $C_w X^2 |t|^{-2}$, and for $|t|<1$
we estimate the integral absolutely. By \eqref{mom} and the product
bounds, the derivative has norm at most $C_{w,B}(1+|t|)^{-2}$.
Integration gives both time limits. Since $\|h_t\|=\|h\|$, the
product bounds make the error in approximating arbitrary packets
by finite sums of test packets uniform in $t$. This proves
\eqref{wave} for all packets in the band.

\paragraph{Preservation of inner products.}
Take two comparison vectors with bound factors $\phi$ and $\phi'$
at the same time $t$ and cancel their
common evolution in the inner product. Truncate both bound states
in the number of photons in a band containing all packets. For the
product of $p$ creation operators acting on $\phi$, the cutoff
$N_0\le m'$ introduces an error of at most
$C\|M_0^{p/2}\one_{\{N_0>m'\}}\phi\|$ by the product bound.
This estimate is uniform in $t$ since the packet norms are constant.

With the cutoffs in place, move all creators to the left by the
canonical commutation relations. Each annihilator either contracts
with a remaining creator or passes through all of them, so each
partial matching of the two packet lists occurs once. Applying
the product bound on each side to the factors left in each term,
we may remove both cutoffs by \eqref{mom}.

In any incomplete contraction, a group of $j>0$ unmatched packets
acts by annihilation on one of the bound vectors. The resulting
antilinear map from the $j$-fold tensor product of the band space
to $\HH$ is Hilbert--Schmidt. Indeed, the squared kernel norm for
the vector $\phi$ is
\[
 \int_{I_0^j}\!\|a_{q_1}\cdots a_{q_j}\phi\|^2\dd q_1\cdots\dd q_j
 =\la\phi,N_0(N_0-1)\cdots(N_0-j+1)\phi\ra ,
\]
where only the radii are restricted. The tensor of packets with
phase $e^{-it\sum_i s_i}$ tends weakly to zero as $|t|\to\infty$.
Indeed, pairing with an $L^2$ test vector gives an $L^1$ integrand,
so the Riemann--Lebesgue lemma applies. The compact antilinear map
therefore sends this tensor to zero in norm. The other vector in
the pairing stays bounded, so each incomplete contraction vanishes
in the limit.

The complete contractions sum to the free photon inner product times
$\la\phi,\phi'\ra$ and the relative eigenphase. The phase equals one
for equal eigenvalues, and $\la\phi,\phi'\ra=0$ for distinct eigenvalues.
The estimates can depend on the largest bound level appearing in the
tests. The resulting norm identity has constant one on the algebraic
sum over all $\lambda<\tau$, which is dense in $\LL$.
We thus obtain an isometry on $\LL$. Translating time in \eqref{wave}
gives $e^{-ivK}\WW_\epsilon=\WW_\epsilon e^{-iv\Kch}$ for every real $v$.

\subsection{Marking one photon and changing the energy}
\paragraph{An evolution equation on a fixed band.}
On $L^2(I_0;\angK\otimes\HH)$ let $\mathsf L=K+s$.
The tensors $h\otimes z$ with smooth radial factors supported in the
interior of the band, $L^2$ angular factors and $z\in\CC$ span a core
for $\mathsf L$. Indeed, $s$ is bounded on the band, and simple
functions with values in $\CC$ are dense in the graph norm of the
fiberwise operator $K$. Both maps $u\mapsto a_\cdot u$ and
$u\mapsto C_\cdot u$ are bounded from $\QQ$ to this band space.
For the first map this follows from $lN_0\le\hf$. For the second,
square integrability of $G_a$ and $R_a$ gives the stronger bound
$\|C_\cdot u\|_{L^2(\mathrm dq;\HH)}\le Cg\|u\|_{\QQ}$ over all radii.

If $u$ is supported in a bounded spectral interval of $K$, then
$Ku\in\QQ$. In the identity
$\la K a^*(h)z,u\ra=\la a^*(h)z,Ku\ra$, expand the left side using
\eqref{marks}. It follows that
\[
 \la\mathsf L(h\otimes z),a_\cdot u\ra
 =\la h\otimes z,a_\cdot Ku-C_\cdot u\ra .
\]
The core property now gives $a_\cdot u\in D(\mathsf L)$ and
$\mathsf L a_\cdot u=a_\cdot Ku-C_\cdot u$. For such $u$, the orbit
$u_t$ is differentiable in $\QQ$, and the identity just proved gives
continuity of $a_\cdot u_t$ in the graph norm of $\mathsf L$.
Hence $e^{it\mathsf L}a_\cdot u_t$ has derivative
$-i e^{it\mathsf L}C_\cdot u_t$. Integrating and then removing
the spectral cutoff in $\QQ$ gives, for every $u\in\QQ$,
\begin{equation}\label{duh}
 a_\cdot u_t=e^{-it\mathsf L}a_\cdot u
 -i\int_0^t e^{-i(t-v)\mathsf L}C_\cdot u_v\dd v .
\end{equation}
The bound for $C_\cdot$ is independent of the band, and the
evolution is uniformly bounded on $\QQ$. Taking norms and letting
the bands exhaust the positive radii therefore gives
\[
 \|\Nb^{1/2}u_t\|\le\|\Nb^{1/2}u\|+C_\kappa |t|\|u\|_{\QQ}
 \qquad (u\in\QQ\cap D(\Nb^{1/2})).
\]

We can now approximate any unit vector in $\HH_B$ by unit vectors
in $\HH_b\cap D(\Nb^{1/2})$. Choose a smooth function $\rho$ with
compact support below $b$ and $\rho=1$ on $[0,B]$.
For $z\in\CC$, the Fourier representation of $\rho(K)z$ integrates
$z_t$ against a rapidly decreasing function. Apply bounded truncations
of $\Nb^{1/2}$ under the integral. Since the Fourier transform has
finite first absolute moment, the preceding estimate bounds these
integrals uniformly in the truncation. Thus $\rho(K)z\in D(\Nb^{1/2})$.
Applying $\rho(K)$ to core approximations of the given vector and
normalizing gives the desired sequence.

\begin{prop}[Asymptotic annihilation]\label{prop:ann}
Under Assumptions~\ref{ass:uv} and~\ref{ass:bind}, fix $0<b<\tau$,
$\psi\in\HH_b$ and $\epsilon=\pm1$.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item For each $h\in\hh_{\rm hard}$ the norm limit
\[
 a_\epsilon(h)\psi=\lim_{t\to\infty}
 e^{i\epsilon tK}a(e^{-i\epsilon t\omega}h)e^{-i\epsilon tK}\psi
\]
exists. Its radial kernel $a_{\epsilon,q}\psi$ belongs to $L^2$ on
each hard band and satisfies
$\int s\|a_{\epsilon,q}\psi\|^2\dd q\le C_b\|\psi\|^2$.
\item For each Borel set $\Delta$,
$a_{\epsilon,q}\one_\Delta(K)\psi
=\one_{\Delta-s}(K)a_{\epsilon,q}\psi$ for almost every $q$.
\end{enumerate}
\end{prop}
\noindent\emph{Proof.}
For $u\in\HH_b$, smearing $e^{it\mathsf L}a_\cdot u_t$ against a
packet $h$ gives $e^{itK}a(h_t)u_t$. Its derivative is
$-i e^{itK}C(h_t)u_t$. For test packets with radial support in
the interior of the band, the two integrations by parts used above
and \eqref{loc} bound its norm by
$C_{h,b}(1+|t|)^{-2}\|u\|$. Hence the smeared limit exists in norm.
The bound $\|a_\cdot u_t\|_{L^2(I_0;\angK\otimes\HH)}
\le C_b l^{-1/2}\|u\|$ extends the result to all packets on the band.
Testing against finite sums of simple tensors and using the same bound
gives the weak kernel limit in
\begin{equation}\label{asym}
 \ZZ_{\epsilon,I_0}u=\mathop{\rm w\!-\!lim}_{t\to\infty}
 e^{i\epsilon t\mathsf L}a_\cdot u_{\epsilon t},\qquad
 \ZZ_{\epsilon,I_0}e^{-ivK}=e^{-iv\mathsf L}\ZZ_{\epsilon,I_0}.
\end{equation}
We assert strong convergence for the smeared vectors and only weak
convergence for the kernel. Write $a_{\epsilon,q}u$ for the limiting
kernel and $a_\epsilon(h)u$ for its smearing. By uniqueness of weak
limits, the restrictions to overlapping bands agree as $L^2$ classes.
We can therefore use the bands $[1/j,j]$ for each input separately,
without choosing a common pointwise representative.

The second identity of \eqref{asym} follows by time translation.
By the spectral theorem the same intertwining holds for Borel
spectral projections. In particular, for each Borel set $\Delta$ and
each $u\in\HH_b$, the identity
\[
 a_{\epsilon,q}\one_\Delta(K)u
   =\one_{\Delta-s}(K)a_{\epsilon,q}u
\]
holds almost everywhere on the band for this choice of $\Delta$
and $u$. Thus removing a photon lowers the energy by $s$.

On each band, the squared norm of the approximating kernel with
weight $s$ is bounded by $\|\hf^{1/2}u_{\epsilon t}\|^2$, which is
at most $C_b\|u\|^2$. Weak lower semicontinuity on each band followed
by exhaustion gives
\[
 \int s\|a_{\epsilon,q}u\|^2\dd q\le C_b\|u\|^2 .
\]
The integral is invariant along the orbit because $e^{-iv\mathsf L}$
commutes with multiplication by $s$.\hfill$\square$

\paragraph{The lower edge of the orthogonal complement.}
Let $\RR=\HH_B\cap(\Ran\WW_\epsilon)^\perp$.
Since $P_B\WW_\epsilon=\WW_\epsilon\one_{[0,B]}(\Kch)$,
we have $\RR=\HH_B\ominus\WW_\epsilon\LL_B$.
Both the spectral
subspace and the range of the isometry reduce $K$, so $\RR$ does
as well. For $\phi\in\EE_\lambda$ with $\lambda<\tau$,
$h$ supported in a hard band and $w$ any finite
product of creation operators with hard packets applied to the
vacuum, we have
\begin{equation}\label{pair}
 \la\WW_\epsilon(\phi\otimes w),a_\epsilon(h)u\ra
 =\la\WW_\epsilon(\phi\otimes a^*(h)w),u\ra,\qquad u\in\HH_B .
\end{equation}
The vector $\phi\otimes a^*(h)w$ need not lie in $\LL_B$. This is why
$\WW_\epsilon$ is defined on all of $\LL$ before it is restricted to a
window.
If $\lambda>B$, both sides vanish by intertwining, since
$a_\epsilon(h)u\in\HH_B$ by Proposition~\ref{prop:ann}(2). For $\lambda\le B$,
take both approximating vectors at the same signed time $t$ and
cancel their common evolution. This leaves
$e^{-it\lambda}I(\phi\otimes e^{-it\hf}w)$ paired with $a(h_t)u_t$.
Choose a band containing all the packets. The first vector belongs
to the form domain of the band number operator by \eqref{mom} and
the product bounds. So does the second vector before annihilation,
since $u_t\in\QQ$. Moving the annihilator to the first vector
inserts $a^*(h_t)$ there. This gives a valid comparison vector
because \eqref{wave} imposes no bound on the total packet energy.
Taking both strong limits proves \eqref{pair}.

Since $a_\epsilon(h)$ preserves $\HH_B$, \eqref{pair} gives
$a_\epsilon(h)\RR\subset\RR$.
For fixed $u\in\RR$ and a hard band $I_0$, it follows that
$\ZZ_{\epsilon,I_0}u$ is orthogonal to every simple tensor in
$L^2(I_0;\angK\otimes\RR^\perp)$. By density its projection
onto this space vanishes. The kernel is therefore $\RR$-valued
almost everywhere on the band.

Suppose $\RR\ne0$ and put $e=\inf\sigma(K|_{\RR})$. Then $e<B$.
Otherwise $\sigma(K|_{\RR})=\{B\}$ and $\RR\subset\ker(K-B)$.
The entire kernel is in the vacuum channel, which contradicts the
definition of $\RR$.

Given $\delta>0$, choose a unit vector $u\in\RR$ with spectral
support in $[e,e+\delta]$, as permitted by the definition of $e$.
On any band with lower endpoint $l>\delta$, the operator $K+s$ on
$\RR$-valued functions is bounded below by $e+l>e+\delta$.
By \eqref{asym}, however, the marked vector has spectral support
in $[e,e+\delta]$ for $K+s$, so it vanishes on this band.
Exhausting $(\delta,\infty)$ by countably many such bands gives
$a_{\epsilon,q}u=0$ almost everywhere for $s>\delta$.
The same conclusion holds for every fixed time translate $u_t$.
For $v\in\HH_b$ and $a>\delta$, apply the weighted estimate to
$v_t-u_t$ and use $s/a\ge1$ on $s>a$. We obtain
\begin{equation}\label{edge}
 \int_{s>a}\|a_{\epsilon,q}v_t\|^2\dd q\le C_b a^{-1}\|v-u\|^2 .
\end{equation}
The error is uniform in time. We will use this with approximants
$v\in\HH_b\cap D(\Nb^{1/2})$ in Section~\ref{sec:prop}.

\section{A one-sided splitting and its graph bounds}\label{sec:split}
Fix $\epsilon\in\{-1,1\}$. The first splitting is an isometry $J$
that separates soft radiation in the time direction $\epsilon$.
In Sections~\ref{sec:split}--\ref{sec:compare} we show that, for
$u\in\RR$, the bound-state component of $Ju$ in the physical
factor is small. We need energy estimates only on this factor.

Griesemer and Ku\ss maul \cite[Section~3, Lemma~3.4]{GK} use a
one-sided Fourier estimate in a model with auxiliary negative-energy
bosons. Here we use dyadic bands of positive energies.
We extend $h\in\hh$ by zero to $s<0$ and take its radial Fourier transform in the $L^2$ sense,
\[
  \FM h(y)=(2\pi)^{-1/2}\int_0^\infty e^{iys}h(s)\dd s .
\]
Multiplication by $e^{i\epsilon ts}$ translates the Fourier
argument to $y+\epsilon t$. For $\epsilon y\ge0$ and $t\ge0$,
the translated argument has modulus at least $t$. This converts
Fourier tail bounds into time decay in Section~\ref{sec:compare}.

Choose a real $\chi\in C_c^\infty((1/2,2))$ such that
$\sum_{d\in 2^{\mathbb Z}}\chi_d^2=1$ on $(0,\infty)$, where
$\chi_d(s)=\chi(s/d)$. Write $J_d=[d/2,2d]$ and
$\FM_d h=\FM(\chi_d h)$. All sums over $d$ are dyadic.
For $0<r<1/2$ put $p_r=\one_{s\le r}$ and define
\begin{equation}\label{split}
\begin{aligned}
 \kk_r&=\bigoplus_{d\le r/2}L^2(\{\epsilon y\ge0\};\angK),
 & (T_rh)_d&=\one_{\epsilon y\ge0}\FM_d h,\\
 L&=T_r^*T_r,\qquad R=(2-T_rT_r^*)^{1/2},&
 j&=(1-L,RT_r)=(j_0,j_\infty).
\end{aligned}
\end{equation}
Every band used in $T_r$ lies in $(0,r]$, so $T_rp_r=T_r$.
Plancherel's identity and the partition of unity give
\[
 \|T_r h\|^2\le\sum_{d\le r/2}\|\chi_d h\|^2
 =\sum_{d\le r/2}\|\chi_d p_r h\|^2\le\|p_r h\|^2 .
\]
Hence $0\le L\le p_r$. We chose $R$ so that
\[
 j_\infty^*j_\infty=T_r^*(2-T_rT_r^*)T_r=2L-L^2,
 \qquad j^*j=(1-L)^2+2L-L^2=1 .
\]
In particular, $j$ is an isometry even though $L$ need not be a projection.
By the canonical Fock factorization, second quantization of this map
and extension by the identity on the electrons give an isometry
$J=\Gamma(j):\HH\to\HH\otimes\Fb(\kk_r)$.
Subscripts $o$ and $e$ refer to the physical factor and the enlarged
field over $\hh\oplus\kk_r$, respectively.
Put $\Delta h=(h,0)-jh$. Since
$j^*(h,0)=(1-L)h$, we obtain
\begin{equation}\label{geo}
 j^*\Delta=-L,\qquad \|\Delta h\|^2=2\|T_rh\|^2,\qquad
 \im\la jh,\Delta h\ra=0 .
\end{equation}

\paragraph{Physical energy after the splitting.}
For $k=(k_d)\in\kk_r$ extend each $k_d$ by zero to the other half-line.
Then $T_r^*k=\sum_{d\le r/2}\chi_d\FM^*k_d$. Apply Cauchy--Schwarz
pointwise using $\sum_d\chi_d(s)^2=1$. Since $s/d\in[1/2,2]$
wherever $\chi_d\ne0$, Plancherel's identity gives, for $a=-1,1,2$,
\[
 \|s^{a/2}T_r^*k\|^2\le2^{|a|}\sum d^a\|k_d\|^2,\qquad
 \sum d^a\|(T_rh)_d\|^2\le2^{|a|}\|s^{a/2}h\|^2 .
\]
The weights are closed, so these estimates extend from finite sums.
Together they bound $\|s^{a/2}Lh\|$ by $2^{|a|}\|s^{a/2}h\|$.
For $s_o=s\oplus0$ it follows that $s_o^c j s^{-c}$ extends
boundedly for $c=1/2,1$, since only $j_0=1-L$ contributes.

To sum over sectors we need a bound on the $k$-photon sector
independent of $k$. Write $E_o=\sum_i s_{o,i}$ on the labelled
tensor product. For $\psi=j^{\otimes k}z$ we have
\[
 \|E_o \psi\|^2
 =\sum_i\|s_{o,i}\psi\|^2+
   2\sum_{i<l}\|s_{o,i}^{1/2}s_{o,l}^{1/2}\psi\|^2
 \le C\|(\textstyle\sum_i s_i)z\|^2 .
\]
Indeed, use $c=1$ on slot $i$ in each diagonal term and $c=1/2$
on both slots in each cross term. On every other slot $j$ preserves
the norm. Applying a single half power on one slot gives the form
bound. Both calculations hold first on finite sums of elementary
tensors supported in compact radial boxes in $(0,\infty)^k$. These
sums form an energy core by radial truncation and tensor density on
each box, where the input energy is bounded. The estimates extend by
closedness. Restricting to symmetric tensors and summing over $k$ gives
\[
 \|H_{\mathrm f,o}^c Jz\|\le C\|\hf^c z\|,\qquad c=1/2,1,
\]
uniformly in $r$. Since $J$ commutes with the electronic operators,
$q_{l,o}(Jz)\le Cq_l(z)$, where $q_{l,o}$ involves only the physical
graph norm.

\subsection{Field operators on the range of the splitting}
We write $\Phi_{\rm S,o}$ for the Segal field in the physical factor
and $\Phi_{\rm S,e}$ for the field on the direct sum. Both use the
same normalization as in Definition~\ref{def:photons}.
To avoid an auxiliary energy estimate, we work directly on $\Ran J$. Put $\beta(h)=\|\Delta h\|+\|s^{-1/2}Lh\|$ for
$h\in\hh$. We claim
\begin{align}
 \Phi_{\rm S,o}(h)J-J\PhiS(h)&=\Phi_{\rm S,e}(\Delta h)J
   =\tfrac1{\sqrt2}\big(a_e^*(\Delta h)J-Ja(Lh)\big),\label{minus}\\
 \|\Phi_{\rm S,e}(\Delta h)^kJz\|&\le C_k\beta(h)^k\|Y^{k/2}z\|,\quad k=1,2.
 \label{sq}
\end{align}
In \eqref{minus} we assume $z\in D(Y^{1/2})$ and $h/\sqrt s\in\hh$,
and in \eqref{sq} we assume $z\in D(Y^{k/2})$ and $\beta(h)<\infty$.
On vectors of finite photon number the definition of $J$ gives
\[
 a_e(k')J=Ja(j^*k'),\qquad a_e^*(jh)J=Ja^*(h).
\]
Equation \eqref{minus} follows from $j^*\Delta=-L$. To prove
\eqref{sq}, let $A=a_e(\Delta h)$ and $c=\|\Delta h\|^2$.
Then $AJz=-Ja(Lh)z$ and $A^2Jz=Ja(Lh)^2 z$. Cauchy--Schwarz in the
one- and two-photon integrals gives
\[
 \|AJz\|\le\|Lh/\sqrt s\|\,\|\hf^{1/2}z\|,
 \qquad
 \|A^2Jz\|\le\|Lh/\sqrt s\|^2\|\hf z\|.
\]
For the second estimate use $\sum_{i\ne j}s_i s_j\le(\sum_i s_i)^2$.
The identity $AA^*=A^*A+c$ implies $\|A^*\psi\|^2=\|A\psi\|^2+c\|\psi\|^2$
and
\[
 \|A^*A\psi\|^2=\|A^2\psi\|^2+c\|A\psi\|^2,\qquad
 \|(A^*)^2\psi\|^2=\|A^2\psi\|^2+4c\|A\psi\|^2+2c^2\|\psi\|^2
\]
on vectors of finite photon number. Apply these identities to $\psi=Jz$
and expand $(A+A^*)^2/2$, keeping the scalar term from $AA^*$. This
proves \eqref{sq} on such vectors.

\paragraph{Extension of the field identities.}
For a vector $\psi$ with at most $m'$ photons, iteration gives
\[\|\PhiS(k')^l \psi\|\le(2\|k'\|)^l\sqrt{(m'+l)!/m'!}\,\|\psi\|.\]
Thus every finite-particle vector is analytic for the field, which is
therefore essentially self-adjoint on these vectors by Nelson's
analytic vector theorem \cite[Theorem~X.39]{RS2}. We use its
self-adjoint closure and, for $k=2$, the spectral square of this closure.

The photon number truncations of $z$ converge in $D(Y^{k/2})$ since
$Y$ commutes with $\Nb$. Their images under $J$ are the corresponding
truncations of $Jz$ in the total photon number of the two factors.
By \eqref{sq}, applying the field or its square to these images gives
a Cauchy sequence. Closedness now yields \eqref{sq} on the stated
domain. To pass to the limit in \eqref{minus}, use the physical form
bound for $J$ on the left and the one-photon estimates on the right.

For a measurable coefficient $k'(x)$ the field and its square act
pointwise in $x$. Each has as its domain all square-integrable
sections in the corresponding fiber domains almost everywhere
whose images are square integrable. To see measurability, first
apply the power series for $e^{it\PhiS(k'(x))}$ to finite-particle
vectors. Unitarity and approximation by simple sections give
measurability for every strongly measurable input. Along $t=1/j\to0$,
the $l$th powers of $(e^{it\PhiS}-1)/(it)$ converge to $\PhiS^l$
on $D(\PhiS^l)$ for $l=1,2$
in each fiber by the spectral theorem, using the bound $|\lambda|^l$.
Thus the images under the field and its square are measurable.
Closedness follows by taking a common subsequence along which both
inputs and outputs converge almost everywhere. For the square,
$\lambda^2\le1+\lambda^4$ ensures that the intermediate vector is
also square integrable. The argument allows spectator factors.

\section{The Weyl transformation and the two generators}\label{sec:weyl}
In general the orbital coefficient $G_l$ is only $O(\sqrt s)$ at
zero. A Weyl displacement replaces it by $G_l-v_i$, gaining a factor
of $s$ at the cost of a position weight. To approximate a vector
simultaneously in all the weighted graph norms, fix a spectator
Hilbert space $\mathcal M$ (possibly $\C$) and put
\[
 \DD_{\mathcal M}=\{z:X^j z\in D(D_0\otimes1)\text{ for all }j\in\N_0\}.
\]
We equip this space with the seminorms $q_j$ from \eqref{loc} on the
physical variables. It is complete since $D_0\otimes1\ge1$ and both
$X^j$ and $D_0\otimes1$ are closed.

Expansion in an orthonormal basis of $\mathcal M$ gives density
in the $q_0$ norm of $\CC\otimes_{\rm alg}\mathcal M$ in
$D(D_0\otimes1)$. Since the first two derivatives of the nonpositive
powers below are bounded, the product rule gives
$\max_{0\le l\le j}q_0(X^{l-j}\psi)\le C_j q_0(\psi)$.
Approximate $X^j z$ in $q_0$ by core tensors $v_j$ to within $2^{-j}/C_j$.
Then $X^{-j}v_j$ is still a core tensor, and the error in each of
the first $j+1$ seminorms is at most $2^{-j}$. Thus one sequence
converges in every seminorm.

\paragraph{Signs in the Weyl transformation.}
We use $\Wey$ for Weyl operators to distinguish them from the
wave operators $\WW_\epsilon$. The displacement is normalized in
terms of $a^*$ and $a$, so its coefficient contains $1/\sqrt2$.
Recall that $D_x=\sum_a x_a$ and that $a(h)$ is antilinear in $h$.
Set $\zeta_x=i\kappa\,v\cdot D_x/\sqrt2$, $\Wey{}=\Wey(\zeta_x)$ with
$\Wey(F)=\exp(a^*(F)-a(F))$. Write $\Wey_\delta=\Wey(\delta \zeta_x)$ for
$\delta=\pm1$ and $b_l=-\sqrt2\,\kappa\re\la G_l,\zeta_x\ra$.
For $l=(a,i)$ the identities on the weighted domain are
\begin{equation}\label{weyl}
\begin{aligned}
 \Wey_\delta^*p_l \Wey_\delta&=p_l+\delta\kappa\PhiS(v_i),\\
 \Wey_\delta^*\Pi_l \Wey_\delta&=p_l+\kappa\PhiS(\delta v_i-G_l)+\delta b_l,\\
 \Wey_\delta^*\hf \Wey_\delta&=\hf+\sqrt2\,\delta\PhiS(s\zeta_x)+\|\sqrt s \zeta_x\|^2,\\
 \Wey_\delta^*V_{\rm sp} \Wey_\delta&=V_{\rm sp}
 -\frac{\delta\kappa}{\sqrt2\,m}\sum_a\bs_a\cdot\re\la R_a,\zeta_x\ra .
\end{aligned}
\end{equation}
For the exponential vector
$\mathrm e(z)=\bigoplus_{k\ge0} z^{\otimes k}/\sqrt{k!}$ we have
$\Wey(F)\mathrm e(z)=\exp(-\|F\|^2/2-\la F,z\ra)\mathrm e(z+F)$.
Since $a(h)\mathrm e(z)=\la h,z\ra\mathrm e(z)$, this gives
\[
 \Wey(F)^*a(h)\Wey(F)=a(h)+\la h,F\ra,\qquad
 \Wey(F)^*\PhiS(h)\Wey(F)=\PhiS(h)+\sqrt2\,\re\la h,F\ra .
\]
For the energy, use
$\la\mathrm e(z),\hf\mathrm e(w)\ra=\la z,sw\ra e^{\la z,w\ra}$
with $z,w,F\in D(s)$. The scalar Weyl factors cancel the change in
the exponential. Replacing $z,w$ by $z+F,w+F$ in the first factor
gives the cross terms $\sqrt2\,\PhiS(sF)$ and the scalar $\|\sqrt s F\|^2$.
Differentiating only the Weyl multiplier with respect to $x_l$ gives
\[
 \Wey(F)^*\big(\partial_l \Wey(F)\big)
 =a^*(\partial_lF)-a(\partial_lF)+i\im\la F,\partial_lF\ra .
\]
Here $F=\delta \zeta_x$ and $\partial_lF=i\delta\kappa v_i/\sqrt2$. Both
arguments of the last inner product are purely imaginary, so its
imaginary part vanishes. Multiplication by $-i$ gives the first
line of \eqref{weyl}. In the second line the spatial phase of $G_l$
requires us to retain $-\sqrt2\,\kappa\delta\re\la G_l,\zeta_x\ra=\delta b_l$.
In transforming the particle Laplacian we replace $p_l$ with
$p_l+\delta\kappa\PhiS(v_i)$ in each square.

To justify the differentiations in the graph norm, first note that
$\zeta_x\in D(s)$ by \eqref{uv}. Let the argument of an exponential vector
depend affinely on real parameters with values in $D(s)$. On compact
parameter sets its $k$-photon component and each fixed derivative
have $\hf$ graph norm at most $C(1+k)^j A^k/\sqrt{k!}$, as one sees
by summing the $k$ individual energies. Fixed powers of $\Nb$ only
increase $j$. Apply these bounds to
$\mathrm e(\sum_\nu t_\nu h_\nu+\delta \zeta_x)$ multiplied by the scalar
Weyl factor. Differentiating once in each $t_\nu$ at zero recovers
the displaced product of creators on the vacuum. On compact electronic
supports these derivatives commute with two spatial derivatives
since $v_i\in D(s)$. In particular, on core tensors,
\[
 p_l^2 \Wey_\delta z=\Wey_\delta(p_l+\delta\kappa\PhiS(v_i))^2 z .
\]
Thus the displaced test vectors belong to the graph domain. The
potential $U$ is locally square integrable. Applying \eqref{fg} to the
kinetic cross terms and squares, and only its first bound to $s\zeta_x$,
gives
\begin{equation}\label{qW}
 q_j(\Wey_\delta z)\le C_\kappa(q_j(z)+q_{j+1}(z)+q_{j+2}(z)).
\end{equation}
Indeed, since $\Wey_\delta$ commutes with $X^j$, it suffices to prove
the estimate for $j=0$ and apply it to $X^j z$. The change in kinetic
energy is bounded by $C_\kappa(\|Y^{1/2}p z\|+\|Yz\|)$. The change in $\hf$ is bounded
by $C_\kappa(\|XY^{1/2}z\|+\|X^2z\|)$, since
$\|s\zeta_x\|+\|\sqrt s \zeta_x\|\le CgX$. Approximation in all the $q_j$
now gives continuity for both signs. The component bounds following
\eqref{loc} then extend \eqref{weyl} to the weighted domain.

For labelled vectors $\psi\in D(Y^{1/2})\cap D(X)$ we also need the
form estimate
\begin{equation}\label{wf}
 \|Y^{1/2}\Wey_\delta \psi\|\le\|Y^{1/2}\psi\|+Cg\|X\psi\|.
\end{equation}
On core tensors the squared left side equals
$\|\psi\|^2+\int s\|a_q \psi+\delta \zeta_x(q)\psi\|^2\dd q$.
The triangle inequality gives \eqref{wf} on these tensors. Truncating
position, photon number and radii and using density of smooth tensors
gives approximation in both norms on the right. The result follows
by closedness of $Y^{1/2}$.

\subsection{The difference of the two generators}
For real $t$ set
\[
\begin{aligned}
 \Theta_t&=e^{it\hf}\Wey{}^* e^{-itK},&
 \AAc_t&=e^{it\hf}\Wey{}^*K\Wey{} e^{-it\hf}-\hf,\\
 g_l&=\kappa e^{its}(v_i-G_l),& M_l&=p_l+\PhiS(g_l)+b_l,\\
 F&=\sqrt2\,e^{its}s\zeta_x,& B_l&=\Phi_{\rm S,e}(\Delta g_l),\qquad R_l(t)=e^{its}R_l .
\end{aligned}
\]
Here $R_l$ on the right is a component of \eqref{ham}. We suppress
the time argument of $g_l,M_l,F,B_l$. Conjugation by $e^{it\hf}$
multiplies each field coefficient by $e^{its}$, so $M_l$ is the
transformed kinetic momentum. On $\DD_{\mathcal M}$, \eqref{qW}
ensures that both terms defining $\AAc_t$ are well defined. The free field energies
cancel by \eqref{weyl}.

We now compare the generators before and after the splitting.
On this domain, with spectator factors suppressed, we claim
\begin{equation}\label{quad}
\begin{aligned}
 (\AAc_{t,o}J-J\AAc_t)z
  ={}&\Phi_{\rm S,e}(\Delta F)Jz+\frac1{2m}\sum_l
             (2B_l JM_l z+B_l^2Jz)\\
 &-\frac{\kappa}{2m}\sum_{l=(a,i)}
       \sigma_{a,i}\Phi_{\rm S,e}(\Delta R_l(t))Jz .
\end{aligned}
\end{equation}
We first work on core tensors. Applying \eqref{weyl} to each argument
of the kinetic energy form gives $\sum_l\la M_l \psi,M_l z\ra/(2m)$
and the corresponding form on the enlarged space. A kinetic momentum component acting
on a core tensor or its image under $J$ gives a vector in $H^1$ in
the electron variables with only finitely many photon sectors.
One integration by parts therefore gives the operator squares below
without requiring $M_l z\in D(D_0)$.

The spin multiplier in \eqref{weyl} and the purely electronic terms
common to both operators commute with $J$. To isolate the change in
the kinetic momentum, write its enlarged counterpart as $M_{j,l}+B_l$, where
$M_{j,l}=p_l+\Phi_{\rm S,e}(jg_l)+b_l$. On compactly supported $H^1$ sections
in the electron variables with a finite photon cutoff, $J$ commutes
with weak derivatives and $\Phi_{\rm S,e}(jg_l)J=J\PhiS(g_l)$ holds pointwise
in $x$. We can apply $M_{j,l}J=JM_l$ both to $z$ and to $M_lz$
because $g_l$ and $b_l$ have locally bounded first derivatives. Hence
$M_{j,l}^2Jz=JM_l^2z$. Expanding the square leaves
\[
  2B_l JM_l+B_l^2J+[M_{j,l},B_l]J .
\]
For each fixed $a$ the commutators sum to zero, since
\[
 \sum_i [M_{j,l},B_l]
 =-i\Phi_{\rm S,e}\Big(\Delta\sum_i\partial_{a,i}g_l\Big)
   +i\sum_i\im\la jg_l,\Delta g_l\ra=0 .
\]
Transversality cancels the derivative term, and \eqref{geo} cancels
the scalar term. This calculation uses neither commutators between
velocities of different electrons nor spatial derivatives of $R_l$.

\paragraph{Passage to the weighted domain.}
With the commutators cancelled, we can extend \eqref{quad} by
continuity. By \eqref{qW}, the graph bound for $J$ and graph
equivalence, the left side has norm at most
$C_\kappa\sum_{i=0}^2 q_i(z)$. For the right side, \eqref{geo} and
the weighted estimate for $L$ give
$\beta(h)\le2\|h\|+2\|h/\sqrt s\|$. In particular,
\[
 \beta(F)\le CgX,\qquad
\beta(g_l)\le Cg,\qquad \beta(R_l(t))\le C,\qquad |b_l|\le Cg^2 X .
\]
Equations \eqref{sq} and \eqref{fg} now give the following bounds
in the labelled norms.
\[
\begin{aligned}
 \|\Phi_{\rm S,e}(\Delta F)Jz\|&\le C g\|XY^{1/2}z\|\le Cg q_1(z),\\
 \|B_l JM_l z\|&\le C g\|Y^{1/2}M_l z\|
                     \le C_\kappa g(q_0(z)+q_1(z)),\\
 \|B_l^2Jz\|&\le C g^2\|Yz\|\le Cg^2 q_0(z),\\
\|\Phi_{\rm S,e}(\Delta R_l(t))Jz\|&\le C\|Y^{1/2}z\|\le C q_0(z).
\end{aligned}
\]
Apply the bounds to differences of the common approximants $z_n$
constructed above. In particular, \eqref{fg} gives
$\|Y^{1/2}M_l \psi\|\le C_\kappa(q_0(\psi)+q_1(\psi))$, so
$JM_l z_n\to JM_l z$ in the labelled Hilbert space. Since
$B_l JM_l z_n$ and $B_l^2Jz_n$ are Cauchy, closedness of the field
and its spectral square identifies their limits as $B_l JM_l z$ and
$B_l^2Jz$. For this step we need only that $M_l z$ belongs to the
field form domain. The same argument applies to the terms with
$\Delta F$ and $\Delta R_l(t)$. This proves \eqref{quad} on the
weighted domain, with restriction to the fermionic sector after
summation.

\section{Uniform comparison and orthogonality}\label{sec:compare}
Fix $r$ and the sign $\epsilon$ in \eqref{split}. Set
$V_t=(\Theta_{\epsilon t}^*\otimes1)J \Theta_{\epsilon t}$ for $t\ge0$.
On $\HH_b$ we prove operator norm convergence to an isometry
$V_\infty$ within $C_b g\sqrt r$ of $J$. For $u\in\RR\subset\HH_B$,
projecting the physical factor of $V_\infty u$ onto the bound
states in $[0,B]$ gives zero.

\paragraph{Derivative of the comparison.}
For $u\in\HH_b$ and either sign of $t$, \eqref{weyl} gives
$M_l(t)\Theta_tu=e^{it\hf}\Wey{}^*\Pi_l u_t$. Together with \eqref{loc},
\eqref{qW} and \eqref{wf} this yields
\begin{equation}\label{heavy}
 \|X^4Y \Theta_tu\|+\sum_l\|X^2 Y^{1/2}M_l(t)\Theta_tu\|\le C_b\|u\|.
\end{equation}
For the first term apply \eqref{qW} at $j=4$ and then \eqref{loc}
with $j=4,5,6$. For the second apply \eqref{wf} to the labelled
vector $X^2\Pi_l u_t$, and use \eqref{loc} to bound both its field
form norm and $\|X^3\Pi_l u_t\|$.

The free field group preserves $q_k$. The graph bound for $J$,
\eqref{qW} and \eqref{loc} give, for $k\ge0$,
\[
 q_{k,o}(J\Theta_tu)\le C q_k(\Wey{}^*u_t)
 \le C_\kappa\sum\nolimits_{i=0}^2q_{k+i}(u_t)\le C_{k,b}\|u\|.
\]
Thus $\Theta_tu$ and $J\Theta_tu$ have the weights needed in
\eqref{quad}, all on the physical factor.

To differentiate the adjoint, fix $z$ in the enlarged weighted
domain. Then $z\in D(\hf\otimes1)$ and
$(\Wey{} e^{-it\hf}\otimes1)z\in D(K\otimes1)$ by \eqref{qW}.
In $((\Theta_{t+h}^*-\Theta_t^*)\otimes1)z$ add and subtract
$(e^{i(t+h)K}\Wey{} e^{-it\hf}\otimes1)z$ to vary one unitary group at
a time. Both difference quotients converge in norm, giving
$\partial_t (\Theta_t^*\otimes1)z=i(\Theta_t^*\otimes1)\AAc_{t,o}z$.
For $u\in\HH_b$ we have $u\in D(K)$ and, by \eqref{loc} and
\eqref{qW}, $\Wey{}^*u_t\in D(\hf)$. The same argument gives
$i\partial_t \Theta_tu=\AAc_t \Theta_tu$.

Write $D_t=\Theta_{\epsilon t}^*\otimes1$ and $\psi_t=J\Theta_{\epsilon t}u$. In
\[
 V_{t+h}u-V_tu=(D_{t+h}-D_t)\psi_t+D_{t+h}(\psi_{t+h}-\psi_t)
\]
the first term has fixed input, so the adjoint derivative applies.
In the second we use strong continuity of $D_t$ and $\|D_t\|=1$. Hence
\[
 \partial_t V_tu=i\epsilon(\Theta_{\epsilon t}^*\otimes1)
 (\AAc_{\epsilon t,o}J-J\AAc_{\epsilon t})\Theta_{\epsilon t}u .
\]
\paragraph{An integrable bound.}
To bound the derivative, we first estimate the radial derivatives
of the coefficients in \eqref{quad} before applying $\Delta$.
For $h(t)=g_l(t),F(t),\kappa R_l(t)$ and $d\le1$ we have
\begin{equation}\label{gain}
 \|\partial_s^k(\chi_d h(0))\|_{\hh}\le Cg X^2 d^{2-k},
 \quad 0\le k\le2 .
\end{equation}
For $g_l$, use $|1-e^{-is\theta\cdot x_a}|\le s|x_a|$.
After one or two radial derivatives of this difference, multiply
by $d$ or $d^2$, respectively, to obtain the bound $CdX^2$ on
$J_d$. For $F$ and $\kappa R_l$ the extra power of $s$ is already
present. The factor $\sqrt{s}$ in $v$ and the square root of the
band length together contribute another factor $d$.

On $\epsilon y\ge0$ we have $|y+\epsilon t|\ge t$. Thus for $t>0$,
\[
 \|(T_r h(\epsilon t))_d\|
 \le\min\{\|\chi_d h(0)\|,\ t^{-2}\|\partial_s^2(\chi_d h(0))\|\}
 \le Cg X^2 d^2(1+dt)^{-2}.
\]
Here Plancherel's identity gives the first inequality and
\eqref{gain} gives the second. The final bound also holds at $t=0$.
For $Lh=T_r^*T_rh$ the weighted adjoint estimate in
Section~\ref{sec:split} gives
$\|s^{-1/2}Lh\|^2\le 2\sum_{d\le r/2}d^{-1}\|(T_rh)_d\|^2$.
Together with \eqref{geo} this yields
\[
 \beta(h(\epsilon t))\le C X^2 m_r(t),\qquad
 m_r(t)=g\sum_{d\le r/2}d^{3/2}(1+dt)^{-2}.
\]
In \eqref{quad} each single field contributes a factor
$CX^2m_r(t)$ by \eqref{sq}, and the square contributes
$CX^4m_r(t)^2$. The remaining factors are bounded by \eqref{heavy}.
Consequently $\|\partial_t V_tu\|\le C_b(m_r(t)+m_r(t)^2)\|u\|$.
We have $\sup_t m_r(t)\le Cg r^{3/2}$ and
\[
 \int_t^\infty m_r(v)\dd v
   =g\sum_{d\le r/2}\frac{d^{1/2}}{1+dt},
\]
so the majorant is continuous and integrable. To obtain an operator
norm estimate from the vector derivatives, apply the mean value
inequality to scalar matrix elements on each subinterval of $[t,T]$.
Passing to the integral by Riemann sums and taking the supremum over
unit vectors gives
\[
 \|(V_T-V_t)P_b\|\le C_b\int_t^T\big(m_r(v)+m_r(v)^2\big)\dd v .
\]
Thus we have operator norm convergence on $\HH_b$ without assuming
differentiability in operator norm. The limit $V_\infty$ is an
isometry there. We claim that
\begin{equation}\label{normlim}
 \|(V_\infty-V_t)P_b\|\le C_b g\sum_{d\le r/2}
      \frac{d^{1/2}}{1+dt},\qquad
 \|(V_\infty-J)P_b\|\le C_b g\sqrt r .
\end{equation}
Since $m_r(v)^2\le Cg r^{3/2}m_r(v)$, letting the upper endpoint
tend to infinity gives the first bound. For the second we compare
$V_0$ with $J$. Since $\Theta_0=\Wey{}^*$ and $J\Wey{}^*=\Wey_e(-j\zeta_x)J$ by the
exponential vector formula,
\[
 V_0=\Wey_e((\zeta_x,0))\Wey_e(-j\zeta_x)J
     =\Wey_e(\Delta \zeta_x)J
     =\exp\big(i\sqrt2\,\Phi_{\rm S,e}(-i\Delta \zeta_x)\big)J .
\]
The Weyl phase vanishes since
$\im\la (\zeta_x,0),j\zeta_x\ra=0$ by \eqref{geo}. With
$\|(T_r \zeta_x)_d\|\le CgXd$ we get $\beta(\zeta_x)\le CgX\sqrt r$.
Apply $|e^{i\lambda}-1|\le|\lambda|$ in each fiber, integrate over
the electron positions and use \eqref{sq}. This gives
\[
 \|(V_0-J)u\|\le\sqrt2\,\|\Phi_{\rm S,e}(-i\Delta \zeta_x)Ju\|
 \le Cg\sqrt r\,\|XY^{1/2}u\|\le C_b g\sqrt r\,\|u\| .
\]
Combine this with the first inequality at $t=0$ and
$\sum_{d\le r/2}\sqrt d\le C\sqrt r$. In \eqref{normlim}, \eqref{orth}
and \eqref{contra}, $C_b$ may depend on $\kappa$ and the other fixed
parameters but is independent of $0<r<1/2$ and $t\ge0$. We display
$g=|\kappa|$ to make the vanishing at zero coupling explicit.

\paragraph{Orthogonality to each bound channel.}
Write $P_{\bd}$ for the projection onto the closed span of all the
$\EE_\lambda$ in $[0,B]$. We claim
\begin{equation}\label{orth}
 (P_{\bd}\otimes1)V_\infty\RR=0,\qquad
 \|(P_{\bd}\otimes1)Ju\|\le C_b g\sqrt r\,\|u\|,\quad u\in\RR .
\end{equation}
We first test against the auxiliary vacuum, taking
$\phi\otimes\Om_{\rm aux}$ with $\phi\in\EE_\lambda$,
$\lambda\in[0,B]$. For any $h\in\hh$, we have
$T_r e^{i\epsilon ts}h\to0$ since each Fourier tail tends to zero
and $\sum_d\|\chi_d h\|^2$ dominates the sum of their squared norms.
Hence $e^{-i\epsilon ts}j_0 e^{i\epsilon ts}\to1$ strongly, since $j_0=1-T_r^*T_r$.
The same holds for the second quantization by approximation on
finitely many sectors and contractivity. Pairing $J$ with the auxiliary
vacuum leaves $\Gamma(j_0)$ on the physical factor. Since $j_0^*=j_0$,
we obtain
\[
 V_t^*(\phi\otimes\Om_{\rm aux})=
 e^{i\epsilon t(K-\lambda)}\Wey{}\Gamma(e^{-i\epsilon ts}j_0 e^{i\epsilon ts})
 \Wey{}^*\phi\ \longrightarrow\ \phi .
\]
Indeed, replacing the second quantization by $1$ gives exactly $\phi$,
and the outer unitary preserves the error norm. Since $u\in\RR$
is orthogonal to the vacuum channel, pairing gives
$\la\phi\otimes\Om_{\rm aux},V_\infty u\ra=0$.

To reduce the other sectors to the vacuum case, we need an identity
for auxiliary annihilators. Since $1\le R\le\sqrt2$,
vectors $k=R^{-1}k_0$ with $k_0$ supported in finitely many dyadic
components are dense in $\kk_r$. For each such $k$,
$h=j_\infty^*k=T_r^*k_0$ is supported in a compact hard band.
At finite time we have
\begin{equation}\label{aux}
 (1\otimes a(k))V_tu
 =V_t e^{i\epsilon tK}\big(a(h_{\epsilon t})-
                 \la h_{\epsilon t},\zeta_x\ra\big)u_{\epsilon t}.
\end{equation}
Indeed, $(1\otimes a(k))J=Ja(h)$ on finite sectors. Apply this
identity to number truncations of $\Theta_{\epsilon t}u$. The right side
converges because $\Theta_{\epsilon t}u$ has finite field energy and $h$
is supported away from zero. Closedness of the auxiliary annihilator
then identifies the limit on the left. In conjugating $a(h)$ by
$\Theta_{\epsilon t}$, the free evolution first gives $a(h_{\epsilon t})$.
The Weyl shift gives
$\Wey{}a(h_{\epsilon t})\Wey{}^*=a(h_{\epsilon t})-\la h_{\epsilon t},\zeta_x\ra$,
with the domain extension justified by \eqref{wf}.

In the shift, the scalar coefficients of the three components of $D_x$
tend to zero by the Riemann--Lebesgue lemma since $\overline{h}v_i$
is integrable. By \eqref{loc}, the whole shift applied to
$u_{\epsilon t}$ therefore tends to zero in norm.

For $u\in\RR$, denote the input to $V_t$ on the right of
\eqref{aux} by $z_t$. The strong limit for smeared annihilators in
Section~\ref{sec:hard} now gives $z_t\to z=a_\epsilon(h)u\in\RR$.
Since $V_t$ is isometric on all of $\HH$,
\[
 \|V_t z_t-V_\infty z\|
 \le \|z_t-z\|+\|(V_t-V_\infty)P_b\|\,\|z\|\longrightarrow0 .
\]
Thus only the limit $z$ needs to lie in the window in \eqref{normlim}.
By closedness of the auxiliary annihilator,
$(1\otimes a(k))V_\infty u=V_\infty a_\epsilon(h)u$.

For each test vector $\phi\otimes a^*(k_1)\cdots a^*(k_m)\Om_{\rm aux}$
with packets as above, move the first creator across the inner
product. The new input to $V_\infty$ is
$a_\epsilon(j_\infty^*k_1)u\in\RR$, so induction on $m$ reduces the
pairing to the vacuum case. These tests span a dense subspace of
$P_{\bd}\HH\otimes\Fb(\kk_r)$, proving the first assertion of
\eqref{orth}. The second follows from \eqref{normlim}. Throughout
this argument we took the time limit at fixed $r$.

\section{Photon estimates along a single sequence}\label{sec:prop}
The two splittings require estimates on the same sequence of states.
After applying $J$, we must show that the expected number of soft
photons left in the physical field tends to zero. Equation~\eqref{nu}
will give this bound. Above the cutoff, \eqref{common} will give a
single finite-dimensional approximation of the photon variable at
any prescribed accuracy. To obtain both estimates, we solve the
evolution equation on each band using initial data on one Fourier
half-line and asymptotic data on the other.

\subsection{Two Fourier half-lines}
In the original representation put $d_q=a_q-\zeta_x(q)$.
On the core $[D_x,K]=i\sum_a\Pi_a/m$. Hence, after smearing in $q$,
$[\zeta_x(q),K]=-(\kappa/(\sqrt2\,m))\sum_a v(q)\cdot\Pi_a$. Subtract this from
\eqref{marks} and use $s a_q=s d_q+s \zeta_x(q)$ to obtain
\begin{equation}\label{imp}
 [d_q,K]=s d_q+C_q^0,\qquad
 C_q^0=\frac{\kappa}{\sqrt2\,m}\sum_a(v-G_a)\cdot\Pi_a
 -\frac{\kappa}{2\sqrt2\,m}\sum_a\bs_a\cdot R_a+s \zeta_x .
\end{equation}
The difference $v-G_a$ gains a power of $s$ at zero. For a unit
vector $u\in\HH_b$ write
\[
 z(t)=d_\cdot u_{\epsilon t},\qquad c(t)=C_\cdot^0 u_{\epsilon t},
 \qquad z^\epsilon(t)=a_{\epsilon,\cdot}u_{\epsilon t}.
\]
On each hard band the test operator
$a^*(h)-\overline{\la h,\zeta_x\ra}$ preserves $\CC$ for the packets
used to define the core. It is also defined on $K\CC$, whose vectors
have compact electron support and finite photon number. Testing as in
the proof of \eqref{duh} gives
\[
 d_\cdot u\in D(\mathsf L),\qquad
 \mathsf Ld_\cdot u=d_\cdot Ku-C_\cdot^0u .
\]
By \eqref{loc} both terms on the right are bounded in the band norm
uniformly for unit $u\in\HH_b$, since $Ku\in\HH_b$ and $\|Ku\|\le b$.
Thus $d_\cdot$ maps $\HH_b$ boundedly into $D(\mathsf L)$ with its
graph norm. Integrating the derivative along the orbit in the two
time directions gives
\begin{align}
 z(t)&=e^{-i\epsilon t\mathsf L}z(0)
 -i\epsilon\int_0^t e^{-i\epsilon v\mathsf L} c(t-v)\dd v,\label{back}\\
 z(t)-z^\epsilon(t)&=i\epsilon\int_0^\infty
                  e^{i\epsilon v\mathsf L}c(t+v)\dd v .\label{ahead}
\end{align}
Equation \eqref{back} follows from Duhamel's formula by changing
variables. For \eqref{ahead} integrate
\[
 \partial_v\big(e^{i\epsilon v\mathsf L}z(t+v)\big)
 =-i\epsilon e^{i\epsilon v\mathsf L}c(t+v)
\]
from $0$ to $T$. By \eqref{asym} applied to $u_{\epsilon t}$,
the annihilation term at $T$ converges weakly to $z^\epsilon(t)$.
It remains to show that the displacement vanishes weakly. Against
a band tensor $h\otimes \psi$ it is a sum of terms
\[
 \tfrac{i\kappa}{\sqrt2}\la h,e^{i\epsilon Ts}v_i\ra
 \la \psi,e^{i\epsilon TK}(D_x)_i u_{\epsilon(t+T)}\ra .
\]
The first factor tends to zero by the Riemann--Lebesgue lemma and
the second stays bounded by \eqref{loc}. Density and the uniform band
bound give weak convergence to zero. Thus the improper integral in
\eqref{ahead} is initially understood in the weak sense.

By \eqref{gain} and \eqref{loc}, for $k=0,1,2$ and $d\le1$,
\begin{equation}\label{band}
 \|\partial_s^k(\chi_d c(t))\|\le C_b g d^{2-k},\qquad
 \|\one_{|y|\ge v}\FM_d c(t)\|\le C_b g d^2(1+dv)^{-2}.
\end{equation}
The derivatives act only on the coefficients in the marked variable.
To estimate the Fourier tail, apply Plancherel's identity directly
and after two derivatives, then take the smaller bound. For each
fixed $d>1$ the bounds are $C_{b,d}g$ and $C_{b,d}g(1+v)^{-2}$.

The sign of the translation dictates which half-line to use in each
formula. Apply $\FM_d$ to \eqref{back} and restrict to $\epsilon y<0$.
The translated argument $y-\epsilon v$ then has modulus at least $v$.
For \eqref{ahead} restrict to $\epsilon y\ge0$ and use
$|y+\epsilon v|\ge v$. Since $e^{\pm i\epsilon vK}$ acts unitarily on
the values, \eqref{band} bounds the part of either integral over
$v>T'$ in norm by $C_{b,d}g/(1+T')$, uniformly in $t$. In particular,
the weak integral in \eqref{ahead} converges in norm after restriction
to its half-line.

For $d\le1$ we have $\int_0^\infty d^2(1+dv)^{-2}\dd v=d$. On the
other half-line the free term in \eqref{back} has norm
$I_d(t,u)=\|\one_{\epsilon y<-t}\FM_d d_\cdot u\|$.
We conclude that for $d\le1$,
\[
 \|\one_{\epsilon y<0}\FM_d z(t)\|\le I_d(t,u)+C_b g d,\qquad
 \|\one_{\epsilon y\ge0}\FM_d(z(t)-z^\epsilon(t))\|\le C_b g d.
\]
To recover $a_\cdot u_{\epsilon t}$, add $\zeta_x u_{\epsilon t}$.
Its band norm is bounded by $C_bgd$ by \eqref{loc}. Adding the
squared estimates on the two half-lines and using Plancherel gives
\begin{equation}\label{raw}
 \|\chi_d a_\cdot u_{\epsilon t}\|^2
 \le C_b\big(I_d(t,u)^2+\|\chi_d z^\epsilon(t)\|^2+g^2d^2\big).
\end{equation}
In particular, on $\epsilon y<0$ the norm of
$\FM_d a_\cdot u_{\epsilon t}$ is at most $I_d(t,u)+C_bgd$.

\subsection{Finite-dimensional approximation on a fixed band}
Fix $d$. Let $v_j\in\HH_b$ be unit vectors and $t_j\to\infty$.
Set $w_j=(v_j)_{\epsilon t_j}$ and assume
\[
 I_d(t_j,v_j)\longrightarrow0,\qquad
 \|\chi_d a_{\epsilon,\cdot}w_j\|\longrightarrow0 .
\]
For every $\eta>0$ we seek a single finite-dimensional subspace of
$\hh$ such that, with $Q_d$ the projection onto its orthogonal
complement,
\[
 \limsup_j\|(Q_d\otimes1)\chi_d a_\cdot w_j\|<\eta .
\]
The same subspace must work for all sufficiently large $j$.
It constrains only the marked photon variable.

Put $\mathsf P_\pm=\FM^*\one_{\{\pm\epsilon y>0\}}\FM$.
Since $\FM$ is isometric, these positive contractions sum to one,
although they need not be projections. Apply $\mathsf P_-\chi_d$
to \eqref{back} and $\mathsf P_+\chi_d$ to \eqref{ahead} with
$u=v_j$ and $t=t_j$. Adding the identities recovers $\chi_d z(t_j)$
once we move $\mathsf P_+\chi_d z^\epsilon(t_j)$ to the right.
The two hypotheses imply that the free and asymptotic terms tend to
zero. When $t_j\ge T'$, restricting both integrals to $v\le T'$
costs at most $2C_{b,d}g/(1+T')$ in norm.

We approximate the remaining integrands by finite sums of tensors.
Since the polarization frame is only measurable, we keep each
component $e_i(\theta,\ell)$ as a separate factor. Apart from
constants and $e^{\pm i\epsilon vs}\chi_d\xi(s\theta)$, the remaining
scalar coefficients in \eqref{imp} have the forms
\[
 \sqrt{s}(1-e^{-is\theta\cdot x_a}),\qquad
 s^{3/2}(D_x)_i,\qquad s^{3/2}\theta_k e^{-is\theta\cdot x_a}.
\]
After division by $X$, the scalar coefficients, including
$e^{\pm i\epsilon vs}\chi_d\xi(s\theta)$, are uniformly Lipschitz in
$(s,\theta)$ on $J_d\times S^2$ for $0\le v\le T'$.
Indeed $|e^{-ik\cdot x_a}-e^{-ik'\cdot x_a}|\le|k-k'||x_a|$ and
$|D_x|\le\sqrt n X$. Take a finite measurable partition of the band
and sphere into cells of diameter at most $\delta$. Evaluate each
scalar coefficient at a representative of its cell, retaining the
original polarization component. Before applying $\mathsf P_\pm$,
the error on an evolved input $w$ is at most
\[
 C_{d,T'}\delta(\|X\Pi w\|+\|Xw\|)\le C_{b,d,T'}\delta
\]
in the marked norm by \eqref{loc}. The spin matrices act on the
values. Before applying $e^{\pm i\epsilon vK}$, sum over electron
labels and project the values with $\Pas$. This projection
cannot increase the error since the exact sum is antisymmetric.
We never move a spin matrix past the evolution.

Thus the photon factors lie in the span of
$\mathsf P_\pm(\one_{\rm cell}e_i(\theta,\ell))$ with the
polarization labels retained. The same partition works for every
$v$, so integration leaves the photon factors in this span.
Restoring the displacement adds only the modes $\chi_d v_i$.
Let $Q_d$ be as above for this enlarged span. For $t_j\ge T'$ the
preceding bounds give
\[
\begin{aligned}
 \|(Q_d\otimes1)\chi_d a_\cdot w_j\|
 &\le I_d(t_j,v_j)+\|\chi_d a_{\epsilon,\cdot}w_j\|\\
 &\quad+2C_{b,d}g/(1+T')+2T'C_{b,d,T'}\delta .
\end{aligned}
\]
First choose $T'$ so the third term is less than $\eta/3$, then
choose $\delta$ so the last term is less than $\eta/3$. Keeping
both choices fixed, take the upper limit in $j$. This proves the
assertion without any compactness assumption on the space of values.

\subsection{Selecting the times}
We now assume $\RR\ne0$ and use
$e=\inf\sigma(K|_{\RR})<B$ from Section~\ref{sec:hard}.
Put $r=r_j=1/j$ with $j>4$. By the definition of $e$, choose a
unit vector $u_j\in\RR$ with spectral support in
$[e,e+r/64]$. By the approximation following \eqref{duh}, choose
a unit $v_j\in\HH_b\cap D(\Nb^{1/2})$ with $\|v_j-u_j\|\le r^2$.

We choose the time after fixing $v_j$, since the summable bound
can depend on the vector. Indeed,
\[
 \sum_d\|\chi_d d_\cdot v_j\|^2
 =\|d_\cdot v_j\|^2
 \le 2\|\Nb^{1/2}v_j\|^2+Cg^2\|Xv_j\|^2<\infty .
\]
Each summand dominates $I_d(t,v_j)^2$, which tends to zero as
$t\to\infty$ by square integrability of the Fourier transform.
Dominated convergence for this fixed $j$ gives a time $t_j\ge j$
such that $\sum_d I_d(t_j,v_j)^2\le r^2$. We need no uniformity in $j$. Set $w_j=(v_j)_{\epsilon t_j}$. The finite-time estimate
following \eqref{duh} gives $w_j\in D(\Nb^{1/2})$.

Since $\RR$ reduces $K$, $(u_j)_{\epsilon t_j}\in\RR$. Evolution
preserves the approximation error and the norm of $(K-e)v_j$.
The latter is at most $r/64+\|(K-e)(v_j-u_j)\|$, and
$\|(K-e)|_{\HH_b}\|\le b+e$. Apply \eqref{edge} with $\delta=r/64$
and $a=r/16$ to get
\begin{equation}\label{seq}
\begin{aligned}
 \dist(w_j,\RR)&\le r^2,\qquad
 \|(K-e)w_j\|\le r/64+(b+e)r^2,\\
 \int_{s>r/16}\|a_{\epsilon,q}w_j\|^2\dd q&\le C_b r^3 .
\end{aligned}
\end{equation}
For $r\le a<1/4$, the bands meeting $(r/4,a)$ satisfy $r/8<d<2a$
and hence lie above $r/16$. We can therefore use the last estimate
when summing \eqref{raw} over these bands. The three contributions
are controlled, in order, by the choice of $t_j$, the partition of
unity and \eqref{seq}, and $\sum_{d<2a}g^2d^2\le Cg^2a^2$.
For large radii use
$\int s\|a_qw_j\|^2\dd q=\|\hf^{1/2}w_j\|^2\le C_b$. This gives
\begin{equation}\label{tails}
 \int_{r/4<s\le a}\|a_qw_j\|^2\dd q\le C_b(r^2+r^3+g^2a^2),
 \qquad \int_{s>M}\|a_qw_j\|^2\dd q\le C_b/M .
\end{equation}

\paragraph{The soft photons left in the physical factor.}
In $p_r=\sum_d p_r\chi_d^2$, separate the terms with $d\le r/2$.
On these bands $p_r\chi_d=\chi_d$. Subtracting $L=T_r^*T_r$ yields
\[
 p_r-L=\sum_{d\le r/2}\chi_d\FM^*\one_{\epsilon y<0}\FM\chi_d
             +p_r\sum_{d>r/2}\chi_d^2,\qquad
 0\le p_r\sum_{d>r/2}\chi_d^2\le\one_{r/4<s\le r}.
\]
The sums converge strongly since the partial sums increase and are
bounded by $1$. The first sum, evaluated as a quadratic form on
$a_\cdot w_j$, gives the sum of squared norms on $\epsilon y<0$.
We use the estimate following \eqref{raw} on this half-line and
\eqref{tails} with $a=r$ on the remaining strip. Thus
\begin{equation}\label{nu}
 \nu_j=\la w_j,\dg(p_r-L)w_j\ra
 \le \sum_{d\le r/2}(I_d(t_j,v_j)+C_b g d)^2+C_b r^2\le C_b' r^2 .
\end{equation}
Here $0\le p_r-L\le1$ and $w_j\in D(\Nb^{1/2})$, so the expectation
in \eqref{nu} is well defined as a quadratic form.

\paragraph{The photons above the cutoff.}
Put $F_j(q)=\one_{s>r_j}a_qw_j$. To prove uniform boundedness of
$\|F_j\|$, fix $0<a<1/4$ independently of $j$.
For $r_j\le a$, \eqref{tails} and the energy bound give
\[
 \|F_j\|^2\le C_b(r_j^2+r_j^3+g^2a^2)
       +a^{-1}\|\hf^{1/2}w_j\|^2 .
\]
The last term is uniformly bounded by \eqref{loc} because $a$ is
fixed. For the finitely many earlier indices use $w_j\in D(\Nb^{1/2})$.

We next show that for every $\delta>0$ there is a finite-rank
projection $P_{\rm m}$ on $\hh$ satisfying
\begin{equation}\label{common}
 \limsup_{j\to\infty}\|((1-P_{\rm m})\otimes1)F_j\|<\delta .
\end{equation}
Choose $a$ small and $M$ large so that \eqref{tails} bounds the
upper limit of the error outside $[a,M]$ by less than $\delta/2$.
For all sufficiently large $j$, $r_j<a$. Only finitely many bands
meet $[a,M]$. On each of them $I_d(t_j,v_j)\le r_j$ and, eventually,
$\|\chi_d a_{\epsilon,\cdot}w_j\|\le C_b r_j^{3/2}$ by \eqref{seq}.
We can therefore apply the fixed-band approximation on each band,
choosing the sum of the error bounds below $\delta/2$.
On $[a,M]$ and for large $j$ we have
\[
 \one_{[a,M]}F_j
 =\sum_{d:\ J_d\cap[a,M]\ne\varnothing}
    \one_{[a,M]}\chi_d\,(\chi_d a_\cdot w_j).
\]
Let $P_{\rm m}$ project onto the span of the resulting photon
subspaces after multiplication by the respective factors
$\one_{[a,M]}\chi_d$. Each multiplier has norm at most one, so
the triangle inequality proves \eqref{common}. These choices require
no uniform upper bound on $t_j$ or on $\|\Nb^{1/2}v_j\|$.

\section{The second splitting and surjectivity}\label{sec:finish}
The first splitting gives no energy estimate on the auxiliary factor.
To compare the energy of $w_j$ with that of the physical factor,
we must retain the energy of the soft photons, whose number need
not be uniformly bounded. We therefore move all modes with $s\le r$
to a separate Fock space. In the decomposition into hard and soft modes, let
$\FF_r=\Fb(p_r\hh)$ and define the isometry
\[
 Z_r:\HH\longrightarrow\HH\otimes\FF_r,\qquad
 Z_r(\psi\otimes z)=(\psi\otimes\Om_r)\otimes z .
\]
Here $\psi$ includes the electrons and the hard modes, and $\Om_r$ is
the soft vacuum. We call the last factor the spectator space.
On it set $H_r=\dg(s|_{p_r\hh})$. The two terms of
$\mathcal B_r=K\otimes1+1\otimes H_r$ are nonnegative and strongly
commute, so the domain of their sum is the intersection of their
domains. For $w\in\HH_b$ we claim
\begin{equation}\label{move}
 \|(\mathcal B_r-e)Z_rw\|\le\|(K-e)w\|+C_b\sqrt r\,\|w\| .
\end{equation}
We first estimate the interaction lost when the soft modes are
removed. Replace $G,R$ in $V$ by their restrictions above $r$ and
denote the result by $V_{>r}$. The radial bounds in
Section~\ref{sec:graph} give, uniformly in $x$,
$c(p_r G_l)\le C\sqrt r$ and $c(p_r R_l)\le C r^{3/2}$.
In the term linear in the momentum $p$, the error is bounded by
$C_\kappa\sqrt r\,\|Y^{1/2}p \psi\|$ by transversality and \eqref{fg}.
For $A_l=\PhiS(G_l)$, split $A_l=A_{\le,l}+A_{>,l}$ at $r$. Then
\[
 A_l^2-A_{>,l}^2=A_{\le,l} A_l+A_{>,l}A_{\le,l}.
\]
Apply the first estimate in \eqref{fg} to the left field and the
second to the right field. Each product is bounded on $\psi$ by
$C\sqrt r\,\|Y\psi\|$. Combining these bounds with the spin term gives
\begin{equation}\label{soft}
 \|(V-V_{>r})\psi\|\le C_\kappa\sqrt r\,\|D_0 \psi\|\qquad(\psi\in\GG).
\end{equation}
By factorization, $(D_0\otimes1+1\otimes H_r)Z_r=Z_rD_0$ on $\GG$.
In particular, $\|(D_0\otimes1)Z_r \psi\|\le\|D_0\psi\|$ there.
Graph equivalence gives $Z_r\GG\subset D(\mathcal B_r)$.
The operators $U$ and $V_{>r}$ intertwine with $Z_r$ first on
finite sectors and then on $\GG$ by graph continuity. Thus only the
discarded part of the interaction contributes to the difference
\[
 (\mathcal B_r-e)Z_rw-Z_r(K-e)w
 =[(V-V_{>r})\otimes1]Z_rw-Z_r(V-V_{>r})w .
\]
Apply \eqref{soft} to both terms and use the graph bound on $\HH_b$
to obtain \eqref{move}.

\paragraph{Finite-dimensional approximation on the physical factor.}
A related compactness argument occurs in the proof of ground-state
existence for a semi-relativistic model by Hidaka, Hiroshima and
Sasaki \cite[Theorem~6.6, Proposition~6.7 and Section~7]{HHS}. They control
translations of the annihilation kernel in $L^2$ away from an
exceptional region, uniformly as the photon mass tends to zero.
Here we use the one-photon approximation \eqref{common} to construct
a finite-dimensional approximation for the entire physical system.

Write $\Psi_j=Z_rw_j$ for the split state with $r=r_j$. Since $Z_r$ leaves the electronic
variables unchanged, \eqref{loc} bounds $\|X\Psi_j\|$ and $\|p\Psi_j\|$
uniformly. The physical soft modes are in the vacuum, so Fock
factorization gives $(a_q\otimes1)\Psi_j=Z_r F_j(q)$ in the marked
$L^2$ space. The isometry $Z_r$ acts on the values alone and thus
preserves the error in \eqref{common}, whether or not $P_{\rm m}$
commutes with $p_r$. We claim that for every $\eta>0$ there is a
fixed finite-rank projection $D_*$ on $\HH$ such that
\begin{equation}\label{tight}
 \limsup_j\|((1-D_*)\otimes1)\Psi_j\|<\eta .
\end{equation}
We first approximate the electronic variables. Let $A_x,A_p$ be
the position and momentum cutoffs to balls of radius $A$. The
errors from $1-A_x$ and $1-A_p$ are each at most $C/A$ by the
bounds just proved. Since $1-A_xA_p=(1-A_x)+A_x(1-A_p)$, the total
error is at most $2C/A$. The product $A_xA_p$ is Hilbert--Schmidt.
In mixed position and momentum variables its kernel is
\[
 (2\pi)^{-3n/2}\one_{|x|\le A}e^{ix\cdot p}\one_{|p|\le A}
\]
times the identity on the finite-dimensional spin space. Both
cutoffs commute with permutations. On the antisymmetric electronic
factor, approximate $A_xA_p$ in operator norm by a finite-rank
operator $D'$ and denote its range projection by $D_{\rm el}$.
The error after projection is at most $2C/A+\|A_xA_p-D'\|$, since
$(1-D_{\rm el})D'=0$. Choose $A$ and then $D'$ to make this error
less than $\eta/3$.

For the physical field take $D_{\rm f}=\Gamma(P_{\rm m})\one_{\Nb\le L'}$
with $L'\ge0$ an integer. This projection has finite rank since its
range contains only symmetric powers up to $L'$ of a finite-dimensional
space. The number of photons outside $\Ran P_{\rm m}$ is at least
one on the complement of $\Gamma(P_{\rm m})$. Hence, as quadratic forms,
\[
 1-D_{\rm f}\le (1-\Gamma(P_{\rm m}))+\one_{\Nb>L'}
 \le\dg(1-P_{\rm m})+\Nb/(L'+1).
\]
The expectation of the right side on $\Psi_j$ is
\[
 \|((1-P_{\rm m})\otimes1)F_j\|^2+
       \|F_j\|^2/(L'+1).
\]
Choose $P_{\rm m}$ by \eqref{common} to make the upper limit of
the first term less than $\eta^2/9$. Then choose $L'$ by uniform
boundedness of $\|F_j\|$ to make the second term less than $\eta^2/9$.
For $D_*=D_{\rm el}\otimes D_{\rm f}$ the squared projection error is
bounded by the sum of the squared electronic and field errors. This
proves \eqref{tight}. The same physical projection works even though
the spectator space can vary with $j$.

\paragraph{Concentration on the bound states.}
The spectator energy can vary, so the physical spectral interval
will have a variable center. We need a bound uniform in that center.
Set $P=P_{\bd}$ and $Q=1-P$. For the fixed $D_*$ from \eqref{tight}
we have
\begin{equation}\label{mod}
 \omega_{D_*}(\rho)=\sup_{0\le c\le B}\|Q\one_{[c-\rho,c+\rho]}(K)D_*\|
       \longrightarrow0\qquad(\rho\downarrow0).
\end{equation}
To see the uniformity in $c$, consider any $\rho_i\downarrow0$ and
$c_i\in[0,B]$. Pass to a subsequence with $c_i\to c\in[0,B]$ and put
$\delta_i=|c_i-c|+\rho_i$. For an orthonormal basis
$\psi_1,\ldots,\psi_m$ of $\Ran D_*$,
\[
 \|Q\one_{[c_i-\rho_i,c_i+\rho_i]}(K)D_*\|^2
 \le \sum_{l=1}^m\|\one_{[c-\delta_i,c+\delta_i]}(K)Q\psi_l\|^2 .
\]
Every summand tends to zero since $Q$ removes the entire eigenspace
at $c$, even at $c=0$ or $c=B$. Thus no sequence of these norms can
stay bounded away from zero.

By \eqref{seq} and \eqref{move},
$\|(\mathcal B_r-e)\Psi_j\|=O_b(\sqrt r)$. Put
$E_{r,\rho}=\one_{[e-\rho,e+\rho]}(\mathcal B_r)$.
The spectral theorem gives
$\|(1-E_{r,\rho})\Psi_j\|\le\rho^{-1}\|(\mathcal B_r-e)\Psi_j\|$.
In the spectral representation of $H_r$, at spectator energy
$\zeta\ge0$ the projection $E_{r,\rho}$ acts on the physical factor by
$\one_{[e-\zeta-\rho,e-\zeta+\rho]}(K)$. The center $e-\zeta$ is at
most $e<B$. If it is negative, the interval meets the physical
spectrum only within $[0,\rho]$, so we may use the bound at center
zero. In either case \eqref{mod} gives
\[
 \|(Q\otimes1)E_{r,\rho}(D_*\otimes1)\|\le\omega_{D_*}(\rho).
\]
Decompose $\Psi_j$ using $1-E_{r,\rho}$ and $E_{r,\rho}$. In the latter
term insert $D_*+(1-D_*)$ to the right of the spectral projection.
Since $\|\Psi_j\|=1$, we obtain
\[
 \|(Q\otimes1)\Psi_j\|
 \le \rho^{-1}\|(\mathcal B_r-e)\Psi_j\|+\omega_{D_*}(\rho)
                  +\|((1-D_*)\otimes1)\Psi_j\|.
\]
The order matters because $D_*$ need not commute with $K$.
At any fixed accuracy in \eqref{tight}, the first two terms tend
to zero with $\rho=r_j^{1/4}$. We now transfer this estimate to
the first splitting.

\paragraph{Comparison of the two splittings.}
The two auxiliary spaces differ, but we can compare the splittings
on the physical soft vacuum. Let $P_{v,r}$ project onto this vacuum
and put $C_r=\Gamma(j_\infty|_{p_r\hh})$, a contraction from $\FF_r$ to
$\Fb(\kk_r)$. The hard modes are fixed by $j_0$ and annihilated
by $j_\infty$, and $j_0$ preserves the soft subspace. We claim
\begin{equation}\label{vac}
\begin{aligned}
 (P_{v,r}\otimes1)Jw_j&=(1\otimes C_r)\Psi_j,\\
 \|((1-P_{v,r})\otimes1)Jw_j\|^2
 &\le\|(p_rj_0\otimes1)a_\cdot w_j\|^2\le\nu_j .
\end{aligned}
\end{equation}
On a finite product the vacuum projection selects precisely the
term in which every soft photon goes to the auxiliary factor. Density
gives the first identity. For the second line, bound $1-P_{v,r}$ by
the physical soft number operator. Marking one photon gives the first
inequality, and $j_0p_rj_0=(p_r-L)^2\le p_r-L$ gives the second.
These form estimates extend by number truncation since
$w_j\in D(\Nb^{1/2})$ and $J$ preserves the total photon number.

Apply $Q\otimes1$ to the decomposition of $Jw_j$ by the physical
soft vacuum. By \eqref{vac},
\[
 (Q\otimes1)Jw_j=(Q\otimes C_r)\Psi_j+
 (Q\otimes1)((1-P_{v,r})\otimes1)Jw_j .
\]
In this order we need no commutation of $Q$ with $P_{v,r}$. Since
$C_r$ is contractive, the norm of the left side is at most
$\|(Q\otimes1)\Psi_j\|+\sqrt{\nu_j}$.

To bound the other component, let $P_{\RR}$ project onto $\RR$.
Apply \eqref{orth} to $P_{\RR}w_j$ and use \eqref{seq} for the
remainder. This gives
\[
 \|(P\otimes1)Jw_j\|
 \le C_b g\sqrt r\,\|P_{\RR}w_j\|+\|(1-P_{\RR})w_j\|
 \le C_b g\sqrt r+r^2 .
\]
The squares of these two component norms sum to $\|Jw_j\|^2=1$.
Using the bound on $\|(Q\otimes1)\Psi_j\|$ gives
\begin{equation}\label{contra}
\begin{aligned}
 1\le{}& (r^2+C_b g\sqrt r)^2\\
 &+\big(\sqrt{\nu_j}+\rho^{-1}\|(\mathcal B_r-e)\Psi_j\|
     +\omega_{D_*}(\rho)+\|((1-D_*)\otimes1)\Psi_j\|\big)^2 .
\end{aligned}
\end{equation}
Fix $0<\eta<1/2$ and choose $D_*$ by \eqref{tight}. Keep this
projection fixed, set $\rho=r_j^{1/4}$ and let $j\to\infty$.
The first square tends to zero. In the second,
$\sqrt{\nu_j}=O_b(r_j)$ by \eqref{nu}, the energy error divided by
$\rho$ is $O_b(r_j^{1/4})$, and $\omega_{D_*}(\rho)\to0$ by \eqref{mod}.
Only the projection error remains. By \eqref{tight} the upper limit
of the right side is at most $\eta^2$, a contradiction.

We have proved $\RR=0$, even if $e$ is an embedded eigenvalue of
$K$ on $\HH$. Hence $\HH_B\subset\Ran\WW_\epsilon$. Since
$P_B\WW_\epsilon=\WW_\epsilon\one_{[0,B]}(\Kch)$, the range of the
restricted isometry in \eqref{goal} is exactly $\HH_B$. The proof
applies to each sign $\epsilon$ separately. The same sign is used
in the evolution, the Fourier half-lines and both comparisons.

\section{Bound levels and the scattering operator}\label{sec:cons}
Arai, Hirokawa and Hiroshima \cite[proof of Lemma~2.4 and Theorem~2.8]{AHH}
use the vanishing of asymptotic annihilators on ground states to
characterize membership in the form domain of a weighted number
operator. For one electron with spin, Hiroshima
\cite[Theorem~4.12]{H05} obtains a photon number
estimate and, under additional assumptions at small coupling, a
bound on the ground-state multiplicity.

For massless Pauli--Fierz models with a linear interaction,
Georgescu, G\'erard and M{\o}ller \cite[Theorems~2.3 and~2.4]{GGM}
proved that all eigenvectors have finite expected boson number under
their regularity assumptions. When the particle Hamiltonian has compact
resolvent, they also proved local finiteness of the point spectrum,
counting multiplicities. For the minimal-coupling Hamiltonian we work below
ionization and estimate all unit eigenvectors in $[0,B]$ uniformly.

\paragraph{Finiteness of the total multiplicity.}
Let $\phi$ be a unit eigenvector in the window. On any hard band
the field energy bound makes the kernel $a_\cdot\phi$ square
integrable. Thus the map $h\mapsto a(h)\phi$ on that band is compact
even before we know that $\phi\in D(\Nb^{1/2})$.
Since $h_{\epsilon t}\rightharpoonup0$ by the Riemann--Lebesgue
lemma, $\|a(h_{\epsilon t})\phi\|\to0$. The evolution of $\phi$
contributes only a phase, so $a_\epsilon(h)\phi=0$ for every such
$h$. On each fixed band with $d\le1$, $I_d(t,\phi)\to0$ by square
integrability. The left side of \eqref{raw} is independent of $t$.
We may therefore let $t\to\infty$ on each band and then sum over
bands with $d<2a$ to obtain
\[
 \|\chi_d a_\cdot\phi\|\le C_B g d,\qquad
 \int_{s<a}\|a_q\phi\|^2\dd q\le C_B g^2 a^2,\qquad 0<a<1/2 .
\]
Together with the field energy bound above a fixed $a$, this gives a
uniform number form bound on the unit eigenvectors in the window.

Suppose there were an orthonormal sequence of such eigenvectors
$\phi_j$. Choose $t_j\ge j$ so that
$\sum_d I_d(t_j,\phi_j)^2\le j^{-2}$, as in
Section~\ref{sec:prop}. Since $a_{\epsilon,\cdot}\phi_j=0$, the
finite-dimensional approximation on each fixed band applies to
$(\phi_j)_{\epsilon t_j}$. These vectors differ from $\phi_j$ only
by phases. The low-frequency estimate just proved and the
high-frequency bound $C_B/M$ for the squared norm above $M$ allow
the same finite-band construction as in \eqref{common}, now with
$F_j=a_\cdot\phi_j$. Applying the proof of \eqref{tight} with
$\eta=1/2$ and a trivial spectator gives a fixed finite-rank
projection $D_*$ with
$\|D_*\phi_j\|^2\ge 3/4$ for all sufficiently large $j$. This
contradicts $\sum_j\|D_*\phi_j\|^2\le\operatorname{rank}D_*$.

The total multiplicity in $[0,B]$ is thus finite. As $\inf\sigma(K)=0$
and $B>0$, the window is nonzero and its spectrum has infimum zero.
By \eqref{goal} there must be at least one channel. The bottom of
the spectrum on each channel is its eigenvalue, attained at the
external vacuum. The least of these finitely many eigenvalues must
therefore be zero. This completes the proof of Theorem~\ref{main}.

\paragraph{An independent argument for the ground state.}
The second splitting also proves existence at energy zero without
using surjectivity. Take $r=r_j\downarrow0$ with $r<1/4$ and $r/64<B$.
The projection $\one_{[0,r/64]}(K)$ is nonzero since $\inf\sigma(K)=0$.
Choose a unit vector $u_j$ in its range. On $s>r/64$ the spectral
projection of $K+s$ onto $[0,r/64]$ vanishes. By \eqref{asym} the
asymptotic annihilation kernel then vanishes there, as in the proof
of \eqref{edge} with $e=0$. Choosing $v_j,t_j$ as before gives
\eqref{seq} without the distance estimate. The kernel estimates
give \eqref{tails} and \eqref{common}.

For the second splitting use \eqref{move} and \eqref{tight}.
With $P=\one_{\{0\}}(K)$ we need only the interval estimate at center
zero since $-\zeta\le0$. For fixed $D_*$,
$\|(1-P)\one_{[0,\rho]}(K)D_*\|\to0$. For each $\eta>0$ choose
$D_*$ by \eqref{tight} and set $\rho=r^{1/4}$. The preceding
spectral estimate gives
$\limsup_j\|((1-P)\otimes1)\Psi_j\|\le\eta$. Letting $\eta\downarrow0$
gives $\|((1-P)\otimes1)\Psi_j\|\to0$. Since $\|\Psi_j\|=1$, this
implies $P\ne0$.

\Needspace{8\baselineskip}
\subsection{Scattering operator and spectral type}\label{sec:scatter}
\begin{prop}[Scattering and spectral type]\label{prop:scatter}
Under Assumptions~\ref{ass:uv} and~\ref{ass:bind}, for $0<B<\tau$
the scattering operator $S_B=\WW_{+,B}^*\WW_{-,B}$ is unitary on
$\LL_B$ and commutes with $\Kch$ there. On $\one_{[0,\tau)}(K)\HH$
the orthogonal complement of the pure point subspace is absolutely
continuous.
\end{prop}
\noindent\emph{Proof.}
Unitarity and commutation follow from Theorem~\ref{main}(2)--(3). By \eqref{wave} and spectral
intertwining, the wave operators on larger windows extend those on
smaller ones. Taking $B\uparrow\tau$ gives both wave operators on
the full interval $[0,\tau)$.
In each nonvacuum external sector, fix all but one radial variable.
The measure in the remaining variable is absolutely continuous, and
the total energy is a translate of that variable. Fubini's theorem
thus gives absolute continuity on these sectors. The vacuum sectors
carry only eigenvalues, so \eqref{goal} excludes singular continuous
spectrum in the window. Taking the closure of the increasing union of the windows
gives the spectral assertion.\hfill$\square$

\paragraph{Energy of the asymptotic field.}
We use surjectivity in \eqref{goal} to represent every $u\in\HH_B$
by a channel vector. Proposition~\ref{prop:ann} did not use this step.
Let $H_{\rm ext}$ act as $1\otimes\hf$ on each channel.
For $u\in\HH_B$ and $v=\WW_{\epsilon,B}^*u$ we claim that
\[
 \int s\|a_{\epsilon,q}u\|^2\dd q
   =\|H_{\rm ext}^{1/2}v\|^2 .
\]
We use the external creation and annihilation operators on the full
channel space $\LL$. On the subspace cut at energy $B$, annihilation
$a_{\rm ext}(h)$ has norm at most $\sqrt B\|h/\sqrt{s}\|$ for a hard
packet $h$. It preserves that space since annihilation lowers energy.
For every finite product test $f=\phi\otimes w$ from \eqref{pair},
\[
 \la\WW_\epsilon f,a_\epsilon(h)u\ra
 =\la\WW_\epsilon a_{\rm ext}^*(h)f,\WW_\epsilon v\ra
 =\la f,a_{\rm ext}(h)v\ra .
\]
We use the unrestricted isometry here because creating a photon may
raise the energy above $B$. The tests span a dense subspace of $\LL$,
and $a_\epsilon(h)u\in\HH_B$. Consequently
\[
 a_\epsilon(h)u
 =\WW_{\epsilon,B}\,a_{\rm ext}(h)\,\WW_{\epsilon,B}^*u,\qquad u\in\HH_B .
\]
Sum the squared norms for $h=\sqrt{s}\,h_i$ over an orthonormal basis
$(h_i)$ of the one-photon space on a compact hard band, including
both polarizations. Parseval's identity gives equality of the two
energy forms on that band. Exhausting the positive radii proves the
form identity. When several bound levels are present, conservation of
total energy alone does not imply equality of the incoming and
outgoing photon energies.

\paragraph{Spinless case.}
For spinless fermions the Hilbert space is
$\bigl(\bigwedge^n L^2(\R^3)\bigr)\otimes\FF$.
We omit $V_{\rm sp}$ and define $E$ and $\Sigma$ in this sector.
The proof of Theorem~\ref{main} then applies without the spin factors.

\Needspace{10\baselineskip}
\subsection{Three formulations of asymptotic completeness}\label{sec:formulations}

Fix $0<B<\tau$ and $\epsilon\in\{+1,-1\}$. Let $\HH_{\rm pp,B}$
be the closed span of the eigenvectors of $K$ in $\HH_B$. Write
$\LL_B^0$ for the part of $\LL_B$ with the external field in the
vacuum and $\LL_B^{\rm rad}=\LL_B\ominus\LL_B^0$. By \eqref{wave},
$\WW_{\epsilon,B}$ maps $\LL_B^0$ onto $\HH_{\rm pp,B}$.

For packets $h$ supported in a hard band, set
\[
 A_{\epsilon,B}(h)=a_\epsilon(h)|_{\HH_B},\qquad
 \mathcal V_{\epsilon,B}=\bigcap_h\ker A_{\epsilon,B}(h).
\]
By \eqref{asym} and the band estimate in Section~\ref{sec:hard}, each
$A_{\epsilon,B}(h)$ is bounded on $\HH_B$. Its adjoint is taken
\emph{in $\HH_B$}. The \emph{asymptotic vacua} in $\mathcal V_{\epsilon,B}$
have no free photons in the indicated time direction.

\begin{lem}[Equivalent formulations]\label{lem:formulations}
Under the assumptions of Theorem~\ref{main}, the following conditions
are equivalent for each $0<B<\tau$ and each sign $\epsilon$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.3em]
\item $\WW_{\epsilon,B}\colon\LL_B\to\HH_B$ is unitary.
\item $\mathcal V_{\epsilon,B}=\HH_{\rm pp,B}$, and the vectors
\[
 A_{\epsilon,B}(h_1)^*\cdots A_{\epsilon,B}(h_p)^*\psi,
 \qquad \psi\in\mathcal V_{\epsilon,B},\quad p\ge0,
\]
with each $h_j$ supported in a hard band, have dense linear span in
$\HH_B$. The empty product is the identity.
\item $\HH_B\cap\HH_{\rm sc}(K)=\{0\}$ and
$\WW_{\epsilon,B}\LL_B^{\rm rad}=\HH_B\cap\HH_{\rm ac}(K)$.
\end{enumerate}
\end{lem}

\begin{proof}
We use only the isometry, spectral intertwining and the field
identities proved independently of surjectivity. For
$\phi\in\EE_\lambda$, $0\le\lambda\le B$, we have
\[
 A_{\epsilon,B}(h_1)^*\cdots A_{\epsilon,B}(h_p)^*\phi
 =P_B\WW_\epsilon\bigl(\phi\otimes
           a^*(h_1)\cdots a^*(h_p)\Om\bigr).
\]
Indeed, pair the left side with a vector of $\HH_B$ and move the
adjoints to the other side. Each annihilator preserves $\HH_B$, so
we can apply \eqref{pair} successively, starting with
$\WW_\epsilon(\phi\otimes\Om)=\phi$. This gives the right side
without imposing any energy bound on the unprojected product.

By density and intertwining, the closed span for $p\ge1$ is
$\WW_{\epsilon,B}\LL_B^{\rm rad}$. Adding $p=0$ gives $\Ran\WW_{\epsilon,B}$.
Each eigenvector $\phi$ in the window is an asymptotic vacuum since
$h\mapsto a(h)\phi$ is compact on each hard band and $h_{\epsilon t}\rightharpoonup0$.
Each asymptotic vacuum is orthogonal to the products with $p\ge1$, so
$\mathcal V_{\epsilon,B}=\HH_{\rm pp,B}\oplus(\mathcal V_{\epsilon,B}\cap\RR)$.
Thus (i) gives (ii). Under (ii), approximate each vacuum by finite
sums of eigenvectors. Each product is bounded, so its value on that
vacuum lies in the closed range of $\WW_{\epsilon,B}$. Density gives (i).

Finally, the channel energy is absolutely continuous on
$\LL_B^{\rm rad}$ by the radial integration argument above.
Intertwining puts its image in $\HH_{\rm ac}(K)$. Since the vacuum
image is exactly $\HH_{\rm pp,B}$, the spectral decomposition into
pure point, absolutely continuous and singular continuous parts
gives the equivalence of (i) and (iii).
\end{proof}

\paragraph{Scope of the formulations.}
Theorem~\ref{main} gives (i). By (ii), on taking closures we obtain
\[
 \overline{\bigcup_{0<B<\tau}\HH_B}=\one_{[0,\tau)}(K)\HH,\qquad
 \overline{\bigcup_{0<B<\tau}\mathcal V_{\epsilon,B}}
   =\one_{[0,\tau)}(K)\HH_{\rm pp}(K).
\]
The second identity is the counterpart of \cite[Conjecture~2.4(2)]{DG04}
for minimal coupling below ionization. The energy restriction parallels
\cite[Theorems~19 and~20]{FGSch}. The massive confined model in
\cite{DG} admits completeness at all energies.

\paragraph{Weak completeness.}
For isometries, $\WW_{+,B}^*\WW_{-,B}$ is unitary exactly when the
two ranges agree. This is strictly weaker in general than (i) for
both signs, since the common range can be a proper subspace.

\clearpage
\renewcommand{\partletter}{B}
\setcounter{section}{0}\setcounter{equation}{0}
\pdfbookmark[0]{B. Exclusion of excited eigenvalues}{levels}
\paperpart{B\quad Exclusion of excited eigenvalues}
\section{Active radii and the two-photon argument}\label{sec:spec}
We now prove Theorem~\ref{excited}. In
Sections~\ref{sec:spec}--\ref{sec:irr} we impose Assumptions~\ref{ass:uv},
\ref{ass:bind} and \ref{ass:ir}. The local output identity uses
$\kappa\ne0$ and a prescribed sum of two active radii.
Accumulation at zero will enter only in the applications of this
identity.
The proof is independent of the surjectivity argument in Part~A. We use the estimates of Section~\ref{sec:graph}
and the commutator identities \eqref{marks} on the core.
In Section~\ref{sec:germ} we extend these identities to the vectors
needed here.

Recall that $E$ is the bottom of the spectrum in the fermionic sector.
Subtracting the same $E$ from the Hamiltonian on the full labelled
space gives an operator $\wt K$. Although $K\ge0$ on $\HH$,
$\wt K$ may have negative spectrum. Write
$R_z=(K-z)^{-1}$ and use the spectral projections $P(\Delta)$
defined just after \eqref{energyshift}. The possible sums of two active radii
form the open set $\Aset=S_\xi+S_\xi$ (Definition~\ref{def:active}).
In this part $q$ denotes a momentum transfer. The transverse spin
densities and scalar densities are
\begin{equation}\label{dens}
 \Sden(q,e)=\sum_a e^{-iq\cdot x_a}\bs_a\cdot e,\quad e\cdot q=0,
 \qquad M(q)=\sum_a e^{-iq\cdot x_a}.
\end{equation}
We take $q,e$ real unless otherwise specified and extend the dot
product bilinearly to complex vectors.

\paragraph{Proof strategy.}
Suppose $K\phi=\lambda\phi$ with $0<\lambda\le B<\tau$ and $\|\phi\|=1$.
We call the densities $X_q=\Sden(q,e)$ \emph{generators}, with
$X_q=M(q)$ for spinless fermions. Let $\gen$ be the linear span of
the generators and the identity. Taking adjoints replaces $q$ by $-q$,
so $\gen$ is closed under adjoints. We do not assume closure under
products.

Our first aim is to prove
\[
             P([0,\lambda))X_q\phi=0
\]
for every generator $X_q$. This is the \emph{seed} for
the induction below. The two-photon argument in
Sections~\ref{sec:eval}--\ref{sec:dir} gives a local identity
that implies vanishing near each output energy $a_0$ for which
$\lambda-a_0\in\Aset$. This proves the seed if $(0,B]\subset\Aset$.
If $\xi(0)\ne0$, then $\Aset$ contains an interval $(0,c)$
but may still have gaps at higher energies.
Section~\ref{sec:sparse} uses the identity with one resolvent
to cover all gaps, including those accumulating at zero when
$\xi(0)=0$ and $0\in\overline{S_\xi}$.

We call the elements of $\gen$ \emph{letters}. A \emph{word} is
the vector obtained by applying to $\phi$ a product of letters
separated by resolvents at negative energies. Starting from the seed,
we prove in Section~\ref{sec:cuts} by analytic continuation in a
resolvent parameter that every word has spectral support in
$[\lambda,\infty)$. Yet the words span a dense subspace of the
sector in which all photon momenta lie in $\{\xi\ne0\}$
(Section~\ref{sec:irr}). The bottom of the spectrum in this sector
is zero, contradicting $\lambda>0$. Section~\ref{sec:ex} gives an
example with an excited eigenvalue when the active radii have a
positive lower bound.

\Needspace{10\baselineskip}
\subsection{The identity to be proved}
Fix an input energy $z_0$ and an output energy $a_0$ such that
$0\le a_0<z_0\le\lambda$ and $S_*=z_0-a_0\in\Aset$.
Here $N$ counts the letters $B_j$ present before we apply $X_q$.
We distinguish two cases.
\begin{enumerate}[label=(\roman*)]
\item For the seed take $N=0$, $z=z_0=\lambda$, $v_0=\phi$.
\item For a word take $N\ge1$, $B_j\in\gen$, $v_N=\phi$,
$\eta_N=\lambda$, $\eta_j<0$ for $1\le j<N$, and
\begin{equation}\label{words}
 v_j=R_{\eta_j}B_{j+1}v_{j+1}\quad(1\le j<N),\qquad
 w=B_1v_1,\qquad v_0=R_z w .
\end{equation}
Assume $0<z_0<\lambda$ and $P(O)w=0$ for an open interval $O$ about
$z_0$. Only the spectral measure of $w$ needs a gap at the input
energy $z_0$. We allow $z_0\in\sigma(K)$, and $a_0$ may belong to
the spectral support of $w$. Near $z_0$ we define $R_z w$ using
the inverse of $K-z$ on $(1-P(O))\HH$. This inverse is holomorphic
across $z_0$.
\end{enumerate}
In both cases set $\eta_0=z$, $g_j=B_{j+1}v_{j+1}$ for $j<N$, and
$g_N=0$. Then $(K-\eta_j)v_j=g_j$ for $0\le j\le N$.
For the seed this is just the eigenvalue equation.
Removing two photons of total energy $S$ shifts each resolvent
parameter by $-S$. We denote the resulting products by
\begin{equation}\label{Aj}
 A_0(S)=1,\qquad
 A_j(S)=B_1R_{\eta_1-S}\cdots B_jR_{\eta_j-S}\quad(1\le j\le N).
\end{equation}
Initially choose $l>0$ small enough that
$J=[a_0-l,a_0+l]\cap[0,\infty)$ satisfies $\sup J<z_0$.
Write $P=P(J)$ and let $D=K|_{P\HH}$ throughout the argument.
This restriction is bounded and self-adjoint on $P\HH$.

The identity below involves the output energy $a$ through $S=z-a$.
To treat the entire output interval at once, we use the operation
$\Lev_D$ to substitute $D$ for $a$, with each power of $D$ acting
on the left.

\pdfbookmark[3]{Proposition B.1.1. Local output identity}{proposition}
\begin{prop}[Local output identity]\label{prop:local}
Fix $(a_0,z_0)$ and, in case~(ii), the letters $B_j$, the
parameters $\eta_1,\ldots,\eta_N$ and the input gap $O$.
One can choose a single interval $J$ as above for all generators
$X_q$ and, in case~(ii), all $z\in\C\setminus\R$.
In case~(i) we have $P X_q\phi=0$. In case~(ii) we have
\begin{equation}\label{reflect}
 P X_q R_z w+
 \Lev_D\left[a\mapsto P\sum_{j=1}^N A_j(z-a)X_q v_j\right]=0 .
\end{equation}
Here $\Lev_D$ is the sum of the projected left evaluations on a
sufficiently fine finite partition of $J$ (Section~\ref{sec:eval}).
The partition may depend on $z$. The same $J$ works in both
half-planes.
\end{prop}
We choose the exponential rate first, then the strip and the two
disks in $z$ for a word (Section~\ref{sec:germ}). A compact family
of directions determines how small the disks and $J$ must be
(Section~\ref{sec:dir}).

For example, when $N=1$, formula \eqref{reflect} reads
\[
 P X_q R_z B_1\phi+
 \Lev_D[a\mapsto P B_1 R_{\lambda-z+a}X_q\phi]=0 .
\]
For real $a$ and nonreal $z$, the parameters $z$ and $\lambda-z+a$ lie
in opposite half-planes. To compare the two identities as we approach
the real axis, we need the same $J$ on both sides. We may take
$B_1=1$ here or insert the identity at any position in a longer word.

\section{Local division and weighted endpoints}\label{sec:eval}
\subsection{An exact substitution rule}
The projected two-photon equation will have a factor $D-a$ on
the left. We need a substitution rule that eliminates this factor
even when the solution is only square integrable in the real variable.
For $\sourcevec(a)=h_0+a h_1$ with $h_0,h_1\in P\HH$, left evaluation gives
$h_0+D h_1$. The order matters because $D$ need not commute with
the operators that form the coefficients. More generally, let $\sourcevec$
be holomorphic with values in $P\HH$ on $|a-a_0|<r_0$, where $r_0>l$.
Define
\begin{equation}\label{evaluation}
 \Lev_D \sourcevec=\sum_{j\ge0}(D-a_0)^j \sourcevec_j
  =\frac1{2\pi i}\oint_{|a-a_0|=r}(a-D)^{-1}\sourcevec(a)\dd a,
 \qquad \sourcevec(a)=\sum_{j\ge0}(a-a_0)^j \sourcevec_j ,
\end{equation}
where $l<r<r_0$ and the circle is positively oriented.
Since $\|D-a_0\|\le l$, the Neumann series for $(a-D)^{-1}$ converges
uniformly on the circle. Termwise integration gives the series
in \eqref{evaluation}, and the contour formula gives
\[
 \|\Lev_D \sourcevec\|\le\frac{r}{r-l}\sup_{|a-a_0|=r}\|\sourcevec(a)\|.
\]
Under a uniform bound on the circle, pointwise weak convergence
there to a holomorphic limit implies weak convergence of the
evaluations. Indeed, pairing the contour integral with $\psi\in P\HH$
gives the test vector $(\bar a-D)^{-1}\psi$, of norm at most
$\|\psi\|/(r-l)$. Scalar dominated convergence now applies.

\paragraph{Division by $a-D$.}
Taking the difference of the series for $\sourcevec(a)$ and $\Lev_D \sourcevec$
and factoring each difference of powers gives
\begin{equation}\label{ideal}
 \sourcevec(a)-\Lev_D \sourcevec=(a-D)G(a),\qquad
 G(a)=\sum_{j\ge1}\sum_{k=0}^{j-1}
       (a-a_0)^{j-1-k}(D-a_0)^k \sourcevec_j .
\end{equation}
For $\max(l,|a-a_0|)\le r_1<r_0$, the norm of the inner sum is at
most $j r_1^{j-1}\|\sourcevec_j\|$. Cauchy's estimate on a larger circle
thus gives uniform convergence on the smaller disk and local
uniform convergence in any additional holomorphic parameters.
Conversely, $(a-D)G(a)$ has zero evaluation because the resolvent
in the contour integral cancels the first factor, leaving the
integral of $G$.

Evaluation therefore commutes with restriction to smaller spectral
intervals. Indeed, let $P'$ be a spectral subprojection of $P$.
Applying $P'$ to \eqref{ideal} gives
\[
 P'\sourcevec(a)=P'\Lev_D \sourcevec+(a-D)P'G(a).
\]
On the smaller space the second term has zero evaluation even
with a new center and a smaller disk. The first term is constant
and hence equals the evaluation of the restricted function.

This observation allows us to evaluate a function $\sourcevec$ holomorphic
only in a neighborhood of $J$. Partition $J$ into finitely many
disjoint intervals $I_j$ whose closures lie in disks of holomorphy
centered on the real axis. Put $P_j=P(I_j)$ and $D_j=D|_{P_j\HH}$.
Define
\[
                 \Lev_D \sourcevec=\sum_j\Lev_{D_j}(P_j \sourcevec).
\]
On each disk we use \eqref{evaluation} with a circle enclosing
$\overline{I_j}$, since $\sigma(D_j)\subset\overline{I_j}$. Given two
choices of disks and intervals, take a common refinement with
smaller disks contained in the corresponding intersections.
Restriction to each refined interval gives the same evaluation
for both choices, so the sums agree.

\paragraph{A real $L^2$ solution forces zero evaluation.}
Suppose $\sourcevec(a)=(D-a)f(a)$ for almost every real $a$ on the diameter
of the disk, with $f$ locally square integrable. By \eqref{ideal},
the constant $u=\Lev_D \sourcevec$ satisfies $u=(D-a)(f+G)(a)$ there.
For small $h>0$ cover $\sigma(D)$ by disjoint half-open intervals
$I_j$ of length $h$, all lying in a fixed compact subinterval $I$
of that diameter. Put $P_j=\one_{I_j}(D)$. If $a\in I_j$, the
spectral theorem gives $\|(D-a)P_j\|\le h$. Hence
\[
 h\|P_j u\|^2\le h^2\int_{I_j}\|P_j(f+G)(a)\|^2\dd a .
\]
Summing and dividing by $h$ gives
$\|u\|^2\le h\int_I\|(f+G)(a)\|^2\dd a$. Since the integral is finite
and independent of the partition, letting $h\downarrow0$ proves
$\Lev_D \sourcevec=0$. The diameter extends to negative $a$ when $a_0=0$,
so the argument also covers a spectral atom at zero.

\paragraph{Substitution of a parameter.}
In Section~\ref{sec:dir} the photon directions will depend on the
output energy. To justify such substitutions, suppose $\sourcevec(a,p)$ is
jointly holomorphic and $\Lev_D[\sourcevec(\cdot,p)]=0$ for every fixed $p$
in an open parameter set. Then
\begin{equation}\label{param}
 \Lev_D[a\mapsto \sourcevec(a,p(a))]=0
\end{equation}
for any holomorphic $p(a)$ that stays in this set on a smaller
disk containing $\sigma(D)$. Indeed, \eqref{ideal} gives
$\sourcevec(a,p)=(a-D)G(a,p)$ with a jointly holomorphic quotient.
Substitution leaves $a-D$ on the left, so the evaluation is still
zero. The same argument allows multiplication by a holomorphic
scalar. For an operator acting on the left, the argument requires
commutation with $D$. If the original identity holds in a real
parameter chart, we first extend it by holomorphic uniqueness to
the complex chart.

\subsection{Holomorphic continuation of a real solution}
The same division argument gives a holomorphic solution even where
$A+s$ has no bounded inverse for real $s$. Let $A$ be self-adjoint
on a separable Hilbert space $\HH$. Suppose $F(s,\nu)\in D(A)$ and
\[
 (A+s)F(s,\nu)=\sourcevec(s,\nu)
\]
for almost every real $(s,\nu)$ near $(s_0,\nu_0)$. Assume
$F\in L^2_{\rm loc}$ in the Hilbert norm and $\sourcevec$ holomorphic on
a polydisk about $(s_0,\nu_0)$ whose real slice lies in this
neighborhood. The continuation will take values in $D(A)$ with
its graph norm.

Put $d=s-s_0$ and $L=-A-s_0$, so $A+s=d-L$.
Let $R$ be the radius of the $d$-disk and set
$Q=\one_{[-R/2,R/2]}(L)$. We first treat the part of the spectrum
near zero. On $Q\HH$ the restriction of $L$ is bounded. For almost
every real $\nu$, Fubini's theorem gives an $L^2_{\rm loc}$ solution
of the projected equation in the real variable $d$. Apply the
preceding argument to $Q\sourcevec(s_0+d,\nu)$, with center zero,
$D=L|_{Q\HH}$ and $f=-QF$. The bound $\|D\|\le R/2$ suffices.
The evaluation vanishes for almost every real $\nu$ and hence,
by holomorphy, throughout the parameter polydisk. Thus on this
subspace \eqref{ideal} supplies the holomorphic quotient by $d-L$,
namely $G$.

On $(1-Q)\HH$ the inverse of $d-L$ exists for $|d|<R/2$ and maps
into $D(A)$. Since $Q\HH\subset D(A)$, adding the two solutions
gives a holomorphic vector $\widehat F$ in $D(A)$. The identity
$A\widehat F=\sourcevec-s\widehat F$ proves holomorphy in the graph norm.
For real $d$ the operator $d-L$ is injective unless $d$ is an
eigenvalue of $L$. Separability makes this exceptional set at most
countable, so $\widehat F$ agrees with $F$ almost everywhere.

We record a bound needed for uniformity in the photon directions.
Suppose $\|\sourcevec\|\le M$ on $|d|=3R/4$ for the parameters considered.
On $|d|\le R/4$ the series for $G$ is bounded by
\[
 M\sum_{j\ge1}j(R/2)^{j-1}(3R/4)^{-j}\le C M/R .
\]
On the complementary spectral subspace the inverse has norm at most
$4/R$. The equation gives the corresponding graph norm bound.
In particular, the radius of continuation is independent of the
local $L^2$ norm of $F$ on the real axis.

\subsection{Exponential weights at the two ends of a product}
Complex photon momenta introduce exponentially growing multipliers
at the two ends of a product. We record the decay estimates needed
to control them. Let $\GG_\beta=\{u:e^{\beta X}u\in\GG\}$ with norm
$\|u\|_{\GG_\beta}=\|e^{\beta X}u\|_{\GG}$, and define $\QQ_\beta$
similarly. Fix $0\le c<\tau$. Suppose $(K-\zeta)\psi=f$ in the fermionic
sector, with $\psi\in D(K)$ and $\re\zeta\le c$. The exterior lower
bound determines a $\beta_0>0$ such that, for
$0<\beta\le\beta_0$ and $e^{\beta X}f\in\HH$,
\begin{align}
 \|e^{\beta X}\psi\|_{\QQ}+\|e^{\beta X}\Pi \psi\|
 &\le C_c(\|\psi\|+\|e^{\beta X}f\|),\label{wform}\\
 \|\psi\|_{\GG_\beta}
 &\le C_c(1+|\zeta|)(\|\psi\|+\|e^{\beta X}f\|).
 \label{wgraph}
\end{align}
To see this, take $w_L=e^{\beta\min(X,L)}$ and test the equation
against $w_L^2\psi$ in the form sense. The product rule for $\Pi$ gives
\[
 \la w_L\psi,(K-\re\zeta)w_L\psi\ra
 =\re\la w_L\psi,w_L f\ra+\frac1{2m}\|(\nabla w_L)\psi\|^2 .
\]
Here and below the left side denotes the quadratic form. The field
and potential terms commute with $w_L$. Since $|\nabla w_L|\le\beta w_L$,
the exterior lower bound $K\ge c+\gamma-C\one_{X\le R}$ gives
\[
 (\gamma-\beta^2/(2m))\|w_L \psi\|^2
 \le C e^{2\beta R}\|\psi\|^2+\|w_L \psi\|\|w_L f\|.
\]
Choose $\beta_0^2/(2m)\le\gamma/2$. Absorbing the mixed term bounds
$\|w_L\psi\|$ by $C_c(\|\psi\|+\|e^{\beta X}f\|)$ uniformly in $L$.
The same form identity and form equivalence then bound
$\|w_L\psi\|_{\QQ}$. The identity
$w_L\Pi \psi=\Pi(w_L\psi)+i(\nabla w_L)\psi$ gives the velocity bound.
Taking a weak limit in $\QQ$ and using monotone convergence for
the velocity norm proves \eqref{wform}.

For \eqref{wgraph} let $\chi$ be a smooth compactly supported
permutation-invariant cutoff equal to one near the origin. Put
$w_R=e^{\beta X}\chi(x/R)$. For fixed $R$ this multiplier preserves
$\GG$, and the product rule gives
\[
 K w_R\psi=w_R(\zeta \psi+f)-i\nabla w_R\cdot\Pi \psi/m-(\Delta w_R)\psi/(2m).
\]
The derivatives of $w_R$ through order two are bounded by
$C e^{\beta X}$ for $R\ge1$. Thus \eqref{wform} allows us to apply
dominated convergence to every term on the right. Closedness of
$K$ and equivalence of graph norms give \eqref{wgraph}.

In particular, $P_b:\HH\to\GG_\beta$ is bounded for $b<\tau$ and
sufficiently small $\beta$. Indeed, take $\zeta=0$, $\psi=P_bu$ and
$f=KP_bu$ in \eqref{wgraph}. The exponential localization estimate
of Section~\ref{sec:graph} applies to $f$ since $P_bf=f$.

We will also use the bounds for holomorphic families. Suppose $\psi$
is holomorphic in $\GG$ and locally bounded in $\GG_\beta$.
For $0<\beta'<\beta$, truncate $e^{\beta' X}\psi$ by $\chi(x/R)$.
The discarded part is the product of $e^{\beta X}\psi$ with
$(1-\chi(x/R))e^{-(\beta-\beta')X}$. This multiplier and its
derivatives through order two tend to zero uniformly. Thus the
truncations converge locally uniformly in $\GG$, proving holomorphy
in $\GG_{\beta'}$. The same proof works in operator norm when
the estimates are uniform on the unit ball of the input space.

For $\Pi_{a,i}$ we need one further bound on the full labelled space.
\begin{equation}\label{preg}
 \Pi_{a,i}:\GG\longrightarrow\QQ\quad\text{is bounded}.
\end{equation}
Indeed $\|p_i p_j \psi\|$ and $\|Y^{1/2}p_j \psi\|$ are bounded by
$C\|D_0\psi\|$ for all component indices $i,j$. For the field term,
\eqref{fg} gives $\|Y^{1/2}\PhiS(G_l)\psi\|\le C\|Y\psi\|$. A spatial
derivative either acts on $\psi$, giving a term controlled by
$\|Y^{1/2}p \psi\|$, or acts on $G_l$, giving a coefficient bounded
by $s|v|$. The first estimate in \eqref{fg} applies to this
coefficient. These bounds prove \eqref{preg} first on the core and
then on $\GG$ by approximation. The product rule also gives
$\|e^{\beta X}\Pi_l \psi\|_{\QQ}\le C\|\psi\|_{\GG_\beta}$.
This calculation uses no spatial derivative of the magnetic field.

On the same labelled space, multiplication by $e^{-ip'\cdot x_a}$
defines a holomorphic family of operators from $\GG_\beta$ to $\GG$
and from $\QQ_\beta$ to $\QQ$ for $|\im p'|<\beta$.
On compact subsets of this region the remaining exponential decay
controls every power of $x_a$ arising from differentiation in $p'$.
Thus a complex change in photon momentum preserves graph regularity
for a spin multiplier and form regularity for a velocity.

\section{Analytic continuation of the two-photon identity}\label{sec:germ}
We begin with real photon energies $t,s$. Left evaluation eliminates
the two-photon kernel of $v_0$ at the output energy $a=z-t-s$
without inverting the projected operator. We then continue in $t$,
setting $s=z-a-t$ at each point $a$ of the evaluation contour.
In Section~\ref{sec:cross} we take the limit under the contour integral.

\subsection{The one- and two-photon equations}
Choose $t_*,s_*\in S_\xi$ with $t_*+s_*=S_*$. By continuity of
$\xi$, around each radius we can choose an open interval and an
open patch of directions such that $|\rho_r|$ is bounded away from
zero on their product, where $\rho_r=\sqrt{r/2}\,\xi(r\theta_r)$.
In particular $G_a(q_r)/\sqrt2=\rho_r u_r e^{-ir\theta_r\cdot x_a}$
with $u_r=e(\theta_r,\ell_r)$. This is the coefficient entering
\eqref{marks} after one annihilation.
We use independent photon labels $q_t,q_s$ on the two products,
even when $t_*=s_*$.
Write $(\theta_t,u_t)=(\theta,u)$ and $(\theta_s,u_s)=(\theta',u')$,
where $u_r$ is one of the two real transverse frame vectors at
$\theta_r$. Set $S=t+s$, $k_m=2m$ and
\begin{equation}\label{vert}
\begin{aligned}
 P_{a,u}&=u\cdot\Pi_a/m,\qquad C_a(d,u)=-i\bs_a\cdot(d\times u)/k_m,\\
 V_r&=\sum_a e^{-ir\theta_r\cdot x_a}
                 (P_{a,u_r}+r C_a(\theta_r,u_r)),\\
 V_{ts}&=-m^{-1}(u\cdot u')M(t\theta+s\theta').
\end{aligned}
\end{equation}
In the spinless case set $C_a=0$. For real parameters on the
chosen products normalize the annihilation kernels by
\[
 F_r(v)=\frac{a_{q_r}v}{\kappa\rho_r},\qquad
 F_{ts}(v)=\frac{a_{q_t}a_{q_s}v}{\kappa^2\rho_t\rho_s}.
\]
This normalization removes the factors $\xi(r\theta_r)$ associated
with the marked photons. The profile in $\Pi_a$ stays fixed as the
marked momenta vary. Thus we need no analytic continuation of $\xi$.
Suppose
$(K-\zeta)v=g'_0$, $v\in\GG$ and $g'_0\in D(\hf)$. We claim
that for almost every choice of the real photon variables the
normalized kernels take values in $D(K)$ and satisfy
\begin{align}
 (K+r-\zeta)F_r(v)&=F_r(g_0')+V_r v,\label{one}\\
 (K+S-\zeta)F_{ts}(v)&=F_{ts}(g_0')+V_tF_s(v)+V_sF_t(v)+V_{ts}v .
 \label{two}
\end{align}
\paragraph{The sign of the contact term.}
Before normalization write $m_r v=a_{q_r}v$ and
$m_{ts}v=a_{q_t}a_{q_s}v$. On smeared core tests \eqref{marks} gives
\[
 [m_r,K]=r m_r+\mathsf C_r,\qquad
 \mathsf C_r=-\kappa\rho_r V_r,\qquad
 [m_t,\mathsf C_s]=\mathsf D_{ts}=-\kappa^2\rho_t\rho_s V_{ts}.
\]
Applying the commutator rule to $m_t m_s$ and placing the sources
to the left of the remaining marks gives
\[
 [m_t m_s,K]=S m_t m_s+\mathsf C_t m_s+\mathsf C_s m_t+\mathsf D_{ts}.
\]
Only $m_t\mathsf C_s$ needs reordering. It produces one contraction,
equal to $+\kappa^2\rho_t\rho_s(u\cdot u')/m$ times
$M(t\theta+s\theta')$. Indeed, in each summand of $D_{q'q}$ in
\eqref{marks}, $G_a(q')$ and $G_a(q)$ have the same electron label.
No pair of distinct electrons contributes, and the spin multiplier
commutes with the remaining mark. Moving the contraction to the
right of the equation for $m_{ts}v$ gives the minus sign in $V_{ts}$.

\paragraph{Domains of the marked vectors.}
Choose a common compact band $I$ containing both radial intervals,
with lower endpoint $d>0$. Include the angular and polarization
variables in integrals over $I$. The following bounds hold before
normalization.
\[
\begin{aligned}
 \int_I\big(\|p m_r v\|^2+\|Y^{1/2}m_r v\|^2\big)\dd q_r
 &\le d^{-1}\big(\|Y^{1/2}p v\|^2+\|Yv\|^2\big),\\
 \int_{I^2}\|m_{ts}v\|^2\dd q_t\dd q_s
 &\le d^{-2}\|\hf v\|^2 .
\end{aligned}
\]
For the first estimate, weight each marked photon by its energy
$s_i$. In the field term the remaining photons contribute through
$\sum_i s_i(1+\sum_{j\ne i}s_j)\le (1+\sum_i s_i)^2$.
For the second estimate, count ordered pairs $i\ne j$ in $I$.
Their number is at most
$d^{-2}\sum_{i\ne j}s_i s_j\le d^{-2}(\sum_i s_i)^2$.
This estimate also applies to $g'_0\in D(\hf)$.

By the mixed graph estimate the first inequality gives
$m_r v\in L^2(I;\QQ)$. This form regularity already defines
$\mathsf C_t m_s v$ and $\mathsf C_s m_t v$ in $L^2(I^2;\HH)$.
We can therefore prove the commutator identities weakly before
establishing that a single mark takes values in $D(K)$.

On $L^2(I;\HH)$ and $L^2(I^2;\HH)$ let $L_1=K+r$ and $L_2=K+t+s$,
respectively. Since the added energies are bounded, the domains are
$L^2(I;\GG)$ and $L^2(I^2;\GG)$. Tensors of smooth radial packets,
angular factors and vectors in $\CC$ span operator cores. For such
tests $Z$ we have
\[
\begin{aligned}
 \la (L_1-\bar\zeta)Z,m_r v\ra
    &=\la Z,m_r g'_0-\mathsf C_r v\ra,\\
 \la (L_2-\bar\zeta)Z,m_{ts}v\ra
    &=\la Z,m_{ts}g'_0-\mathsf C_t m_s v-\mathsf C_s m_t v-\mathsf D_{ts}v\ra .
\end{aligned}
\]
To obtain these identities, apply the corresponding smeared
creation operators to core vectors and use the resulting vectors
to test $(K-\zeta)v=g'_0$. When commuting $K$ through the creation
operators, place the remaining creator to the left of each single
commutator. Taking adjoints then gives the order displayed above.
Moving a velocity off the test vector produces no derivative term
after contraction because $u_r\cdot\theta_r=0$.

The band estimates bound the right sides by a constant times
$\|Z\|$ in the corresponding $L^2$ space. By the definition of the
adjoint and self-adjointness of $L_1,L_2$, we obtain
$m_r v\in D(L_1)$ and $m_{ts}v\in D(L_2)$. Hence the equations
hold almost everywhere. On the chosen patches division by the
normalizing factors gives \eqref{one} and \eqref{two}.

In \eqref{words} each letter $B_j$ acts only on the electrons.
It therefore commutes with $\hf$ and with the marks. In particular
$g_j\in D(\hf)$, since $v_{j+1}\in\GG$ for $j<N$ and $g_N=0$.
No application of $K$ to $B_jv_j$ is needed.

\subsection{A local identity at the prescribed output}
For $v_0$ we need a holomorphic continuation only of the right side
of \eqref{two}. On the left, local square integrability of $F_{ts}(v_0)$
in the real variables suffices for the division argument.

\paragraph{Real representatives and exceptional sets.}
Fix the word or the seed, the center and the two products of
radial intervals and angular patches. The eigenvector $\phi$ is
exponentially localized in graph norm, and each letter preserves
the exponentially weighted Hilbert space. Applying \eqref{wgraph}
successively to $(K-\eta_j)v_j=g_j$ thus places all $v_j$ in a common
$\GG_\beta$. For a word, $v_0(z)$ is holomorphic in $\GG$ near
$z_0$ because the resolvent restricted to $(1-P(O))\HH$ is bounded
into $\GG$ on smaller disks. Decreasing $\beta$ gives weighted
holomorphy by Section~\ref{sec:eval}.

By the band estimates the unnormalized kernels $m_r v_0(z)$ and
$m_{ts}v_0(z)$ depend continuously on real $z$ in the respective
$L^2$ spaces.
The same holds in the graph norms of $L_1$ and $L_2$ by the two
weak identities, since $g_0=w$ is fixed in the word case and
$\mathsf C_t\colon\QQ\to\HH$ is uniformly bounded on the band.
On a compact real interval about $z_0$ we can therefore choose
jointly measurable $\GG$-valued representatives, square integrable
in $z$ and the photon variables. We divide by the normalizing
factors only on the chosen patches, where they are bounded away
from zero. By Fubini's theorem, for almost every angular pair,
\eqref{one} and \eqref{two} hold for almost every choice of the
radii and the real variable $z$. For the seed we omit $z$ throughout.
Intersecting the full-measure angular sets for the finitely many
equations and all four polarization pairs gives a single set of
full measure. Fix an angular pair in this set.

\paragraph{Continuation of the normalized kernels.}
Start with $v_N=\phi$. Its single-mark equation is
\[
       (K-\lambda+r)F_r(\phi)=V_r\phi .
\]
By the exponential bounds and \eqref{vert}, the source is holomorphic
near the chosen radius. Division as in Section~\ref{sec:eval} with
$A=K-\lambda$ gives a solution holomorphic in the graph norm.
On a smaller disk the source retains a positive exponential weight.
By \eqref{wform}--\eqref{wgraph}, so do the solution and its velocities.
Hence $V_tF_s(\phi)$, $V_sF_t(\phi)$ and $V_{ts}\phi$ are holomorphic
near the pair of radii. For $N\ge1$ we also need $F_{ts}(\phi)$.
The operator in \eqref{two} depends on the radii only through their
sum, so we use coordinates $(S,t)=(t+s,t)$ and divide in $S$ with
$t$ as a parameter.

For $1\le j<N$ proceed in decreasing order of $j$. The terms
$F_r(g_j)=B_{j+1}F_r(v_{j+1})$ and
$F_{ts}(g_j)=B_{j+1}F_{ts}(v_{j+1})$ are already known.
Since $\eta_j-r$ and $\eta_j-S$ are strictly negative at the center,
the ordinary resolvents suffice. First solve \eqref{one}, apply
the weight estimates to its solution, and then solve \eqref{two}.
In particular for $N\ge1$ we have holomorphic $F_r(g_0)$ and
$F_{ts}(g_0)$.

It remains in the word case to treat the single marks of $v_0(z)$.
Use the coordinates $(r-z,z)$ in \eqref{one}, so the operator on
the left is $K+(r-z)$. The source is jointly holomorphic, and the
change of real variables preserves local square integrability.
Division in $r-z$ and the weight estimates therefore give the
required holomorphic functions $F_t(v_0),F_s(v_0)$, including their
velocities. Each constructed function agrees almost everywhere with
its real kernel by the uniqueness assertion in Section~\ref{sec:eval}.

\paragraph{A common neighborhood.}
We can keep all spectral parameters in the preceding equations in
$\re\zeta\le c$ for some fixed $c<\tau$, since their real parts at
the center are at most $\lambda<\tau$. We now check that the same
neighborhood works for every angular pair in the chosen set of
full measure.

Suppose the inputs and the solutions already constructed are
holomorphic and bounded by $M\ge1$ in $\GG_\alpha$ on a polydisk
of radius $R$, where $0<\alpha\le\beta_0$ and
$R\le\min(1,t_*/2,s_*/2,\alpha/16)$. We can start with such bounds
for the $v_j$. Since $|\im t|+|\im s|\le 2R$, the velocity bound
following \eqref{preg} and the formulas in \eqref{vert} give
$\|e^{\alpha X/2}\sourcevec\|\le CM$ for the next source $\sourcevec$, uniformly
in the real directions and unit polarizations. This also covers
the sum of the momenta in the contact term.

In the maximum norm, the changes of variables $(S,t)$ and $(r-z,z)$
and their inverses have norm at most two. The division estimate on a
polydisk of radius $R/4$ in the new coordinates gives
$\|F\|\le CM/R$ on the polydisk of radius
$R/16$, independently of the real $L^2$ norm. The original polydisk
of radius $R/64$ maps inside it since $2R/64<R/16$. The ordinary
resolvents are uniformly bounded there. By \eqref{wgraph} and
weighted holomorphy we may
therefore replace
\[
 (R,\alpha,M)\quad\text{by}\quad
 (R/64,\alpha/4,C'(1+R^{-1})M).
\]
We solve \eqref{one} for both marks together at each $j$ and
\eqref{two} only for $j\ge1$. After $2N+1$ steps the radius and
exponent are $R_{\rm in}/64^{2N+1}$ and $\alpha_{\rm in}/4^{2N+1}$
for initial values $R_{\rm in},\alpha_{\rm in}$. Both are positive
and uniform in the directions. The source bound applies also to
\eqref{two} for $v_0$. Constants may depend on the word and center.

\paragraph{Evaluation at the output energy.}
Project \eqref{two} for $v_0$ onto $P\HH$ and replace the real
coordinate $s$ by $a=z-t-s$. The absolute Jacobian is one, and
$K+S-z$ on $P\HH$ becomes $D-a$. Let $R_f$ be the final common
radius above. If $|a-a_0|,|t-t_*|,|z-z_0|<R_f/4$, then
$|s-s_*|<3R_f/4$, so the right side is holomorphic there.
Take $l<R_f/4$. For almost all real parameters the right side
equals $(D-a)P F_{ts}(v_0)$ with $P F_{ts}(v_0)$ locally square
integrable. Thus \eqref{evaluation} and the real division argument
following \eqref{ideal} give
\begin{equation}\label{germ}
 \Lev_D\left[a\mapsto P\{F_{ts}(g_0)+V_t F_s(v_0)+
                      V_s F_t(v_0)+V_{ts}v_0\}_{s=z-a-t}\right]=0 .
\end{equation}
Indeed, apply the argument in $a$ for almost every choice of the
remaining real variables. Holomorphic uniqueness in $t$ and,
for a word, in $z$ gives \eqref{germ} on a smaller polydisk, for
the same angular set and all four polarization pairs. When $a_0=0$,
the real variable $a$ still ranges on both sides of zero. Only
the spectral interval $J$ is cut at zero. The gap assumption on
$w$ has been used solely at the input energy $z_0$.

\subsection{Nonreal parameters and the expanded word}
\paragraph{Choice of the two half-planes.}
We move the two photon energies into opposite half-planes while
keeping their sum $S=z-a$ fixed. We choose the parameters so that
all shifted resolvents below have nonreal arguments. Choose an exponential
rate $\beta>0$ for the inputs $v_j$ small enough for localization
on $[0,\lambda]$ and for \eqref{wgraph} with $\lambda<c<\tau$.
The same rate will work for the output vectors in \eqref{endbounds}.
Take $0<\delta<\beta/32$ small enough for the preceding local polydisk.
For a word let $\varepsilon_z$ denote a positive parameter with
$0<\varepsilon_z<\delta/8$ and consider both disks
$|z-(z_0\pm i\varepsilon_z)|<\varepsilon_z/4$. For the seed set $z=\lambda$.
Choose $0<l<r'_0<\varepsilon_z/4$ for a word, or $0<l<r'_0<\delta/8$
for the seed. We evaluate on the circle $|a-a_0|=r'_0$ and work
on an open neighborhood of its closed disk. The same $J$ works
for both signs. If we later shrink $J$ we do so for both signs,
using the restriction property of \eqref{ideal}.

Starting near $t_*+i\delta$ we continue in the strip
\begin{equation}\label{strip}
    \delta/2<\im t<3\delta/2,\qquad S=z-a,\qquad s=S-t.
\end{equation}
For a word, $3\varepsilon_z/4<|\im z|<5\varepsilon_z/4$ and
$|\im a|<\varepsilon_z/4$. Hence
$\varepsilon_z/2<|\im S|<3\varepsilon_z/2$, and $\eta_j-S$ is nonreal for
$j\ge1$. For both the word and the seed, $|\im S|<\delta/4$.
Thus $|\im s|>\delta/4$, and for $j\ge1$ the real $\eta_j$ satisfy
$|\im(\eta_j-t)|,|\im(\eta_j-s)|>\delta/4$.
For $j=0$ the same bounds follow from $\eta_0-t=z-t$ and
$\eta_0-s=a+t$.

\paragraph{Resolvent expansion.}
On the overlap of the strip and the local polydisk we can now
invert the one-mark equations for all $j$ and the two-mark equations
for $j\ge1$. Left evaluation has already eliminated the two-mark
kernel for $j=0$ in \eqref{germ}, so we need no inverse of $K-a$.
For brevity put $\mathcal T_j=V_t F_s(v_j)+V_s F_t(v_j)+V_{ts}v_j$.
For $j\ge1$, \eqref{two} gives
\[
 F_{ts}(g_{j-1})=B_j R_{\eta_j-S}\big(F_{ts}(g_j)+\mathcal T_j\big).
\]
Substitute successively from $j=1$ to $N$. Since $g_N=0$, the
function to be evaluated in \eqref{germ} becomes
\begin{equation}\label{expand}
 \sourcevec_T(a)=P\sum_{j=0}^N A_j(S)
       \{V_t F_s(v_j)+V_s F_t(v_j)+V_{ts}v_j\},
\end{equation}
where $T$ will denote $\re t$ on the limiting path. Similarly,
\eqref{one} gives
$F_r(v_j)=R_{\eta_j-r}(F_r(g_j)+V_r v_j)$.
Iterating this relation gives the finite sum
\begin{equation}\label{chain}
 F_r(v_j)=\sum_{h=j}^N
 R_{\eta_j-r} B_{j+1} R_{\eta_{j+1}-r}\cdots
             B_h R_{\eta_h-r} V_r v_h .
\end{equation}
For $h=j$ the summand is $R_{\eta_j-r}V_r v_j$. For instance
when $N=1$ both $\mathcal T_0$ and $B_1R_{\lambda-S}\mathcal T_1$ occur, and in
$\mathcal T_0$ one has
\[
 F_r(v_0)=R_{z-r}V_r v_0+R_{z-r}B_1R_{\lambda-r}V_r\phi .
\]
This accounts for both positions of the letter, even if $B_1=1$.

\paragraph{The two ends of the product.}
To extend \eqref{expand} beyond the local polydisk, we must control
the exponentially growing phases at both vertices. We move one
vertex to the test vector before expanding the single-mark kernel.
Test the output against $\psi\in\HH$ and put $l_j=A_j(S)^*P \psi$.
For a left vertex of frequency $r'$ the vector representing its
adjoint action on $l_j$ is
\begin{equation}\label{row}
 \sum_a e^{i\overline{r'}\theta_{r'}\cdot x_a}
   (P_{a,u_{r'}}+\overline{r'} C_a(\theta_{r'},u_{r'})^*)l_j
\end{equation}
for real directions and polarizations. First take $t$ in the overlap
of \eqref{strip} with the local polydisk, with $z,a$ as above.
We move the left vertex across the pairing while $f=F_r(v_j)$ is
still the full local solution. For electron $\nu$ put
$E_\nu=e^{-ir'\theta_{r'}\cdot x_\nu}$. The local estimates give
$E_\nu P_{\nu,u_{r'}}f\in\widetilde\HH$. Since $|\im r'|<\beta$,
\eqref{endbounds} below and the weighted bounds of
Section~\ref{sec:eval} give $E_\nu^*l_j\in\QQ$ and
$E_\nu^*P_{\nu,u_{r'}}l_j\in\widetilde\HH$ on the labelled space.
By symmetry of the velocity on $\QQ$,
\[
 \la l_j,E_\nu P_{\nu,u_{r'}} f\ra
 =\la P_{\nu,u_{r'}} E_\nu^*l_j,f\ra
 =\la E_\nu^*P_{\nu,u_{r'}}l_j,f\ra .
\]
The phase derivative vanishes since $u_{r'}\cdot\theta_{r'}=0$.
The spin term is a multiplication operator. This proves \eqref{row}
on the overlap.

Now expand $f$ by \eqref{chain}. In each term we pair
\eqref{row} on the left with the product ending in $V_r v_h$ on
the right. Only bounded letters and resolvents act between these
vectors in \eqref{chain}. The pairing thus extends to the rest of
the strip without requiring any intermediate resolvent to map
into the domain of an exponentially growing multiplier.

For the two ends we claim
\begin{equation}\label{endbounds}
 \sup_{a,j}\|A_j(z-a)^*P\|_{\HH\to\GG_\beta}
       +\max_{0\le h\le N}\|v_h\|_{\GG_\beta}<\infty .
\end{equation}
Here $a$ ranges over the closed disk. For $l_0=P \psi$ the bound
follows from localization on $J$. For $l_j$, $j\ge1$, successively
apply $B_i^*$ followed by $R_{\eta_i-\overline S}$ for
$i=1,\ldots,j$. Each letter preserves the weighted Hilbert space.
The real parts of the resolvent parameters are bounded above by a
fixed $c<\tau$, since $\eta_i\le\lambda<\tau$ and $S$ is close to
$S_*>0$. Thus \eqref{wgraph} applies at each step. Its admissible
exponent depends on the exterior margin, whereas the norm of the
resolvent may depend on $\varepsilon_z$. Together with the earlier
bounds for $v_h$, this proves \eqref{endbounds} with an exponent
chosen before $\delta,\varepsilon_z$. With a slightly smaller exponent
the adjoints depend antiholomorphically on the parameters in operator
norm. All these bounds hold on an open neighborhood of the
evaluation circle.

With real directions, $|\im t|+|\im s|<4\delta$ throughout the
strip. Hence the exponential factors in \eqref{row},
\eqref{chain} and the contact term are controlled by
\eqref{endbounds}. For each $\psi$ the pairing is holomorphic, since
the inner product is antilinear in its first argument. The bounds
on the endpoints and the distance of the intermediate resolvent
parameters from the real axis bound this pairing locally by
$C\|\psi\|$, with at most polynomial growth in $\re t$. Weak
holomorphy and local boundedness give a holomorphic vector.
It agrees with the original one on the overlap. On compact subsets
of the strip the bounds are uniform on the evaluation circle.
Thus \eqref{evaluation} continues the identity throughout the strip.

\paragraph{From almost every pair of directions to every pair.}
Fix $z$ as above and $t$ in the strip. To vary the directions in
\eqref{expand}--\eqref{chain}, with the left vertex given by
\eqref{row}, we first remove the dependence on the measurable
polarization frame. At a real unit direction $d$ take the projected
Cartesian vectors $(1-dd^{\mathsf T})e_i$ as polarizations, and
similarly at $d'$. Each is a linear combination of the two frame
vectors at that direction. By bilinearity the evaluated identity
holds for these choices for almost every pair on the original
patches.

For the continuation use complex charts on $d\cdot d=1$ and
$d'\cdot d'=1$ near each real pair $(d_0,d'_0)$, restricted by
\[
 |d-d_0|+|d'-d'_0|<
 \frac{\beta}{16(1+|t|+\sup_{|a-a_0|\le r_0'}|z-a-t|)} .
\]
Indeed $|\im(td)|\le|\im t|+|t|\,|d-d_0|$, and there is the same
bound for $sd'$. The sum is at most $4\delta+\beta/16<\beta/2$
on the evaluation disk. This controls the endpoint phases and the
combined phase of the contact term. For a complex transverse pair
$(d,u)$ the corresponding summand in \eqref{row} is
\[
 e^{i\overline{r'd}\cdot x_\nu}
 \big(P_{\nu,\bar u}-\overline{r'}C_\nu(\bar d,\bar u)\big)l_j,
 \qquad C_\nu(d,u)^*=-C_\nu(\bar d,\bar u).
\]
This vector is antiholomorphic in the chart coordinates, so the
pairings are holomorphic with bounds uniform on the evaluation
circle. Thus the evaluated vector is real analytic on $S^2\times S^2$.
It vanishes throughout the original patches by continuity and then
on the connected manifold $S^2\times S^2$ by uniqueness.
The projected Cartesian vectors span each transverse space.
We used the chosen polarization frame and divided by the cutoff
factors only on the original real patches. We conclude that
\begin{equation}\label{zero}
                   \Lev_D \sourcevec_T=0
\end{equation}
for all real directions and transverse polarizations. In particular
we may choose them separately for each $T$ in the next section.
No lower bound uniform in $T$ for the sizes of the complex angular
charts is needed.

\section{The scaled limit under the spectral integral}\label{sec:cross}
In \eqref{expand} put $t=T+i\delta$ and $s=S-t$, keeping $S=z-a$
fixed at each point of the integration circle. In the Pauli model the leading
magnetic terms cancel the contact term along \eqref{path} up to
an error of order $T^{-2}$. We therefore take the weak limit of
$T \sourcevec_T(a)$. Only terms with one resolvent between the vertices and
the same electron at both vertices contribute to this limit.
For spinless fermions we take the limit of $\sourcevec_T(a)$ itself.
In both cases \eqref{zero} requires a bound uniform on the circle.

\subsection{A resolvent estimate after real modulation}
In this subsection $a$ denotes an electron label. Since a phase
depending on $x_a$ need not preserve antisymmetry, we work on the
full labelled space and denote its form and graph spaces by $\QQ$
and $\GG$, respectively.
Here $k_m=2m$ and $b=\pm1$ denotes the sign of the large shift.
For real unit vectors $d_T\to d$,
$|c_T|\le C$, $|\im c_T|\ge c_*>0$ and $T\ge1$, set
\[
 \Theta_{a,T}=e^{-ibT d_T\cdot x_a},\quad
 R=(\wt K+bT+c_T)^{-1},\quad
 L=\Theta_{a,T}^* R \Theta_{a,T},\quad A=b(1-d_T\cdot\Pi_a/m).
\]
The unitary $\Theta_{a,T}$ preserves $\GG$ and commutes with the field
multipliers. Since $\Theta_{a,T}^*\Pi_a \Theta_{a,T}=\Pi_a-bT d_T$, the change
in the kinetic energy of electron $a$ is $T^2/k_m-bT d_T\cdot\Pi_a/m$.
It follows that $L^{-1}=T^2/k_m+T A+\wt K+c_T$ on $\GG$.
Multiplying from the left by $L$ gives, for $h\in\GG$,
\begin{equation}\label{boost}
 T^2 Lh=k_m h-k_m T L A h-k_m L(\wt K+c_T)h .
\end{equation}
The two parts of the vertex in \eqref{vert} require different powers
of the scaling parameter. The orbital operator $P_{a,u}$ maps $\GG$
into $\QQ$ by \eqref{preg}. The spin matrix $C_a$ preserves $\GG$,
but carries an extra factor $r=O(T)$. We prove
\begin{align}
 &L\to0\ \text{strongly on }\wt\HH,\quad
 \sup_T\|T L\|_{\QQ\to\wt\HH}<\infty,\quad T L \psi_T\to0
       &&(\psi_T\to \psi\text{ in }\QQ),\label{TL}\\
 &\sup_T\|T^2 L\|_{\GG\to\wt\HH}<\infty,\qquad T^2 Lh_T\to k_m h
       &&(h_T\to h\text{ in }\GG).
 \label{T2}
\end{align}
The same estimates hold for the adjoint resolvents. With two
magnetic factors we need the next coefficient after the cancellation
described above. Both vectors then lie in the graph domain, and
we shall prove
\begin{equation}\label{T3}
\begin{aligned}
 |T\la l,(T^2 L-k_m)h\ra|&\le C\|l\|_{\GG}\|h\|_{\GG},\\
 T\la l_T,(T^2 L-k_m)h_T\ra&\longrightarrow
 -k_m^2\la l,b(1-d\cdot\Pi_a/m)h\ra
 \qquad(l_T\to l,\ h_T\to h\text{ in }\GG).
\end{aligned}
\end{equation}
\paragraph{Convergence on the form domain.}
The spectral theorem gives $\|L\|\le c_*^{-1}$.
For fixed $h\in\GG$, \eqref{boost} yields $\|Lh\|=O(T^{-1})$.
By density and the uniform bound on $L$, the convergence to zero
is strong on $\wt\HH$. Dividing \eqref{boost} by $T$ now gives
$T L h\to0$ on $\GG$, since $A h\to b(1-d\cdot\Pi_a/m)h$
in $\wt\HH$.

To extend the limit to $\QQ$ we obtain a uniform bound in the
form norm by duality. Choose $c$ with $\wt K+c\ge1$.
Form equivalence and the spectral theorem give
\[
 \|R^*\|_{\wt\HH\to\QQ}\le C
 \sup_{\lambda'\in\sigma(\wt K)}
 \frac{(\lambda'+c)^{1/2}}{|\lambda'+bT+\overline{c_T}|}
 \le C'(1+\sqrt{T}) .
\]
For the last inequality use
$\lambda'+c\le|\lambda'+bT+\overline{c_T}|+T+|c_T|+|c|$
and the lower bound $c_*$ on the denominator.
The product rule gives
$\|\Theta_{a,T}^*v\|_{\QQ}\le C(\|v\|_{\QQ}+T\|v\|)$.
Thus $L^*$ maps $\wt\HH$ to $\QQ$ with norm at most $CT$.
By duality relative to $\wt\HH$,
$\|L\|_{\QQ^*\to\wt\HH}\le CT$. Since $\wt K+c_T:\QQ\to\QQ^*$
and $A:\QQ\to\wt\HH$ are uniformly bounded, \eqref{boost} gives,
initially for $h\in\GG$,
\[
 \|TLh\|\le (k_m/T)\|h\|+k_m\|L\|\|Ah\|
       +(k_m/T)\|L\|_{\QQ^*\to\wt\HH}\|(\wt K+c_T)h\|_{\QQ^*}
       \le C\|h\|_{\QQ}.
\]
By density of $\GG$ in $\QQ$, both the bound and the limit extend
to $\QQ$. For $\psi_T\to \psi$ in $\QQ$, the limit follows from
$\|TL\psi_T\|\le C\|\psi_T-\psi\|_{\QQ}+\|TL\psi\|$.

\paragraph{Estimates on the graph domain.}
By \eqref{preg}, $A$ maps $\GG$ to $\QQ$ uniformly in $T$.
If $h_T\to h$ in $\GG$, then $A h_T\to b(1-d\cdot\Pi_a/m)h$
in $\QQ$. Thus $TL A h_T\to0$ by \eqref{TL}. Moreover,
$L\wt K h_T$ and $c_T L h_T$ tend to zero by strong convergence
and boundedness of $c_T$. Substitution in \eqref{boost} gives both
assertions of \eqref{T2}. Replacing $c_T$ by $\overline{c_T}$ proves
the adjoint estimates. To gain one more power in the pairing, we
move $L$ to the first slot in \eqref{boost}. For $l,h\in\GG$,
\[
 T\la l,(T^2 L-k_m)h\ra
 =-k_m\la T^2 L^*l,A h\ra-k_m\la T L^*l,(\wt K+c_T)h\ra .
\]
If $l_T\to l$ and $h_T\to h$ in $\GG$, then
$T^2L^*l_T\to k_m l$ and $TL^*l_T\to0$. Thus the first term has
a limit since $A h_T$ converges, and the second vanishes since
$(\wt K+c_T)h_T$ is bounded. This proves the limit in \eqref{T3}.
The bounds in \eqref{TL} and \eqref{T2} give the first inequality
uniformly under the stated conditions on $c_T$ and $d_T$.

\paragraph{Why the last estimate uses two graph norms.}
For this example consider the free scalar kinetic operator on
$L^2(\R^3)$, with graph and form domains $\GG$ and $\QQ$, and take
$b=-1$, $c_T=i$ and a fixed direction $d$. In momentum variables $L$ is
multiplication by $(|p+Td|^2/(2m)-T+i)^{-1}$. On the ball of
radius $T^{-1/2}$ about $-Td+\sqrt{2mT}\,e$, with $e$ a fixed
unit vector, the modulus of this multiplier is bounded away from
zero for large $T$. Indeed, $|p+Td|^2=2mT+O(1)$ there.
A unit vector supported in this ball has graph norm of order $T^2$
and form norm of order $T$. It follows that
$\|T(T^2 L-k_m)\|_{\GG\to L^2}$ grows at least linearly in $T$,
and $\|T L\|_{\QQ\to L^2}$ need not tend to zero. We thus use
\eqref{T3} in a pairing and \eqref{TL} on vectors converging in $\QQ$.

\subsection{Terms that vanish after scaling}
From now on $a$ again denotes the spectral variable. To keep the
momentum transfer bounded as the frequencies grow, we let the
directions approach one another. Fix a positively oriented real
orthonormal frame $(u,w',\theta)$ and a real vector $q_0\perp\theta$.
Set
\begin{equation}\label{path}
 t=T+i\delta,\quad s=S-t,\quad
 \theta'=\frac{\theta-q_0/T}{|\theta-q_0/T|},\quad
 u'=w'-(w'\cdot\theta')\theta',\quad q_T=t\theta+s\theta'.
\end{equation}
Since $q_T=S\theta'+t(\theta-\theta')$ and
$T(\theta-\theta')\to q_0$, we have $q_T\to q=S\theta+q_0$.
We call \eqref{path} the case of crossed polarizations. For equal
polarizations replace $w'$ by $u$ in the formula for $u'$.
Until Section~\ref{sec:dir} we fix $z$ as in the paragraph preceding \eqref{strip}
and take $a$ on the evaluation circle. The parameter $z$ is real
only in the seed case.

For the right and left frequencies $r=bT+\alpha$ and $r'=-bT+\alpha'$,
the resolvent with index $i$ in \eqref{chain} is $(\wt K+bT+c_T)^{-1}$ with $c_T=\alpha-\eta_i$.
\[
\begin{array}{ccrcc}
 r&r'&b&\alpha&\alpha'\\ \hline
 t&s&+1&i\delta&S-i\delta\\
 s&t&-1&S-i\delta&i\delta
\end{array}
\]
For $r=s$ and $i=0$, $c_T=-a-i\delta$. By \eqref{strip},
$|\im c_T|\ge\delta/2$ on the circle in either half-plane.
Constants may depend on the word, margins and $q_0$.

\paragraph{The vectors at the two ends of a product.}
Pair \eqref{expand} with $\psi\in\HH$ and set $l_j=A_j(S)^*P \psi$.
We expand both vertices into sums over electron labels on $\wt\HH$.
Each complete vertex preserves antisymmetry, each letter is a
permutation-invariant multiplier on $\wt\HH$, and the resolvents of
$\wt K$ restrict to those of $K$ on $\HH$. We may therefore expand
the product without inserting an antisymmetrizer between the
individual terms.

For $h=j$ in \eqref{chain} a single resolvent separates the two
vertices. Factoring out the real modulations at the two ends gives,
for either order of the frequencies,
\[
 \sum_{\mu,\nu}
 \left\langle
 \Theta_{\mu,T}^{L}\big(l_{\mu,T}^{P}
        +\overline{r'} l_{\mu,T}^{C}\big),\
 R\,\Theta_{\nu,T}^{R}\big(h_{\nu,T}^{P}+r h_{\nu,T}^{C}\big)
 \right\rangle .
\]
The modulations are $\Theta_{\mu,T}^L=e^{-ibT\theta_{r'}\cdot x_\mu}$
and $\Theta_{\nu,T}^R=e^{-ibT\theta_r\cdot x_\nu}$.
With $R=(\wt K+r-\eta_j)^{-1}$, the remaining factors are
\[
\begin{aligned}
 (l_{\mu,T}^{P},l_{\mu,T}^{C})
 &=e^{i\overline{\alpha'}\theta_{r'}\cdot x_\mu}
    (P_{\mu,u_{r'}} l_j,C_\mu(\theta_{r'},u_{r'})^* l_j),\\
 (h_{\nu,T}^{P},h_{\nu,T}^{C})
 &=e^{-i\alpha\theta_r\cdot x_\nu}
    (P_{\nu,u_r}v_j,C_\nu(\theta_r,u_r)v_j).
\end{aligned}
\]
The real modulations have the same sign because the left vertex
appears as an adjoint in \eqref{row}. Antilinearity in the first
slot turns $\overline{r'}$ into $r'$ in the pairing.
For $h>j$, replace $R$ by the product of resolvents and multipliers
in \eqref{chain} and $v_j$ on the right by $v_h$. The spin matrices
retain their original order.

The residual momenta are $p'=\alpha\theta_r$ on the right and
$p'=-\overline{\alpha'}\theta_{r'}$ on the left. By \eqref{path}
they and the polarizations converge uniformly on the circle, with
$|\im p'|\le5\delta/4<\beta/2$. Thus
$e^{-ip'\cdot x_\nu-\beta X}$
and its first derivatives in $p'$ are uniformly bounded in
$W^{2,\infty}$ for each electron label $\nu$. By \eqref{preg} and \eqref{endbounds}
the orbital entries converge in $\QQ$ and the magnetic entries in
$\GG$, with norms bounded by $C\|\psi\|$ on the left and $C$ on the right.

\paragraph{At least two resolvents.}
For $h>j$ we can estimate the two ends separately. At the right
end, \eqref{TL} for the orbital entry and \eqref{T2} for the magnetic
entry bound the norm after application of the rightmost resolvent by
\[
 C\big(T^{-1}\|h_{\nu,T}^P\|_{\QQ}
       +|r|T^{-2}\|h_{\nu,T}^C\|_{\GG}\big)\le C'/T .
\]
Applying the adjoint of the leftmost resolvent to the left end gives
the bound $C\|\psi\|/T$. All intervening letters and resolvents are bounded
uniformly in $T$. Hence after multiplication by $T$ the pairing
is $O(T^{-1})\|\psi\|$.

\paragraph{One resolvent and two distinct electron labels.}
Suppose $h=j$ and $\mu\ne\nu$. Set $\Theta_\mu=\Theta_{\mu,T}^L$ and
$\Theta_\nu=\Theta_{\nu,T}^R$. Consider first the two magnetic entries
$l_T=l_{\mu,T}^C$, $h_T=h_{\nu,T}^C$. Since $Tr'r=O(T^3)$,
we must show that the pairing without these factors is $o(T^{-3})$.
We use oscillation in the two different electron coordinates.
Applying \eqref{boost} on the right with
$A_\nu=b(1-\theta_r\cdot\Pi_\nu/m)$ gives
\begin{equation}\label{distinct}
\begin{aligned}
 T^3\la \Theta_\mu l_T,R \Theta_\nu h_T\ra
  ={}&k_m T\la \Theta_\mu l_T,\Theta_\nu h_T\ra\\
     &-k_m\la T^2 R^*\Theta_\mu l_T,\Theta_\nu A_\nu h_T\ra\\
     &-k_m\la T R^*\Theta_\mu l_T,\Theta_\nu(\wt K+c_T)h_T\ra .
\end{aligned}
\end{equation}
To estimate the first term, set
$f_T(x)=\la l_T(x),h_T(x)\ra$, with the inner product taken in the
spin and field variables, and write $d_R=\theta_r$. Since $l_T,h_T$
belong to $H^1$ in the electron variables, $f_T\in W^{1,1}$.
The phase $\Theta_\mu$ is independent of $x_\nu$, whereas
$d_R\cdot\nabla_\nu \Theta_\nu=-ibT \Theta_\nu$. Integration by parts
in $x_\nu$ gives
\[
 T|\la \Theta_\mu l_T,\Theta_\nu h_T\ra|
 \le \|d_R\cdot\nabla_\nu f_T\|_1
 \le \|\nabla_\nu l_T\|\|h_T\|+\|l_T\|\|\nabla_\nu h_T\| .
\]
For fixed $a,\psi$, convergence in $\GG$ implies convergence in $H^1$,
so $d_R\cdot\nabla_\nu f_T$ converges in $L^1$. After integration
by parts the Fourier frequency has length
$\sqrt{2}\,T$ because $\mu\ne\nu$. Replacing the derivative by
its $L^1$ limit changes the integral by $o(1)$. The resulting
integral tends to zero by the Riemann--Lebesgue lemma.

In the second term of \eqref{distinct}, \eqref{T2} gives
$T^2 R^* \Theta_\mu l_T=\Theta_\mu(k_m l_T+o(1))$, and $A_\nu h_T$ converges
in norm. The same Fourier argument applies directly, without
integration by parts. The third term tends to zero by \eqref{TL}
on the left and boundedness of $(\wt K+c_T)h_T$ on the right.
Since $r'r/T^2$ is bounded, this proves the required limit for two
magnetic entries.

For one magnetic entry the scaled coefficient is $O(T^2)$.
For example, by \eqref{T2} and the same oscillation argument,
\[
 T^2\la \Theta_\mu l_{\mu,T}^P,R \Theta_\nu h_{\nu,T}^C\ra
 = k_m\la \Theta_\mu l_{\mu,T}^P,\Theta_\nu h_{\nu,T}^C\ra+o(1)=o(1).
\]
If the magnetic entry is on the left, use the adjoint estimate.
For two orbital entries apply \eqref{TL} on the right. In each
case the bound $C\|\psi\|$ for the scaled pairing is uniform in $T$
and on the circle, while convergence holds for each fixed $a,\psi$.

\subsection{One electron at both ends}
It remains to consider $h=j$ and $\mu=\nu$. We suppress the common
electron label and take $d_T=\theta_r$, $c_T=\alpha-\eta_j$ in
\eqref{boost}. Put $C_R=C(\theta_r,u_r)$, $C_L=C(\theta_{r'},u_{r'})$,
$P_R=P_{u_r}$ and $P_L=P_{u_{r'}}$.

\paragraph{A common real modulation.}
Both modulations now act on the same coordinate. We can use
$\Theta_{\nu,T}^R$ at both ends by absorbing
$(\Theta_{\nu,T}^R)^*\Theta_{\mu,T}^L=e^{ibT(\theta_r-\theta_{r'})\cdot x}$
into the left vector. Removing the common modulation leaves
$e^{-i\alpha\theta_r\cdot x}(P_R+r C_R)v_j$ on the right.
On the left the residual phase
$e^{i(\overline{q_T}-\overline\alpha\theta_r)\cdot x}$
multiplies $P_L l_j$ or $C_L^*l_j$. This follows by inserting
$q_T=bT(\theta_r-\theta_{r'})+\alpha\theta_r+\alpha'\theta_{r'}$
in \eqref{row}. Transversality eliminates the derivative of the
original left phase. In either order $bT(\theta_r-\theta_{r'})=
T(\theta-\theta')=q_0+O(T^{-1})$ is real, so the endpoint estimates
and convergence still hold.

\paragraph{The coefficient for one order.}
For each order we subtract $-k_m e^{-iq_T\cdot x} C_L C_R$ before
multiplying by $T$. We retain the actual directions in this term
so that we can combine it with the contact term before passing to
the limit. In the limiting coefficient \eqref{ord}, $C_L,C_R,P_L,P_R$
and $u_{r'}$ denote their limits along \eqref{path}.

\begin{itemize}
\item Let $l_C,h_C$ be the two magnetic entries, including the
residual phases but omitting the frequency factors.
Since $r'r=-T^2+bT(\alpha'-\alpha)+\alpha'\alpha$, we have
\[
\begin{aligned}
 T\{r'r\la l_C,Lh_C\ra + k_m\la l_C,h_C\ra\}
    ={}&-T\la l_C,(T^2L-k_m)h_C\ra\\
       &+ b(\alpha'-\alpha)\la l_C,T^2Lh_C\ra
          +\alpha'\alpha\la l_C,TLh_C\ra .
\end{aligned}
\]
The first two terms converge by \eqref{T3} and \eqref{T2},
respectively, and the last vanishes by \eqref{TL}.
To compute the first limit, apply the product rule on the right,
\[
 \Pi\big(e^{-i\alpha\theta_r\cdot x} C_R v_j\big)
   =e^{-i\alpha\theta_r\cdot x}C_R(\Pi-\alpha\theta_r)v_j .
\]
Thus $1-\theta_r\cdot\Pi/m$ acquires the additional term $+\alpha/m$.
The spin matrices commute with $\Pi$ on the labelled space.
In the limit the first two terms together give, apart from the
common phase $e^{-iq\cdot x}$,
\[
 k_m b\big[k_m(1-\theta\cdot\Pi/m+\alpha/m)+\alpha'-\alpha\big]C_L C_R
 = k_m b\big[S+k_m(1-\theta\cdot\Pi/m)\big]C_L C_R ,
\]
where we used $k_m=2m$ and $\alpha+\alpha'=S$.

\item For a magnetic factor on the right and an orbital factor on
the left, use $r/T\to b$ and \eqref{T2} on the right.
In the limit the residual phases combine to $e^{-iq\cdot x}$
in the pairing with $P_L l_j$. By \eqref{endbounds}, both
$l_j$ and $e^{-iq\cdot x}C_R v_j$ belong to $\QQ$. Symmetry of
$P_L$ on $\QQ$ then allows us to move it to the right, where
\[
 P_L(e^{-iq\cdot x}C_R v_j)
   =e^{-iq\cdot x}(P_L-u_{r'}\cdot q/m)C_R v_j .
\]
This gives $k_m b(P_L-u_{r'}\cdot q/m)C_R$ after removal of the phase.
For a magnetic factor on the left use $r'/T\to-b$ and
\eqref{T2} for $L^*$. The resulting term is $-k_m b C_L P_R$.
\item With two orbital factors the limit is zero by \eqref{TL}.
\end{itemize}
After subtraction and scaling, each pairing is bounded in absolute
value by $C\|\psi\|$ in view of \eqref{TL}--\eqref{T3} and the endpoint
bounds. Collecting the terms for one order gives
\begin{equation}\label{ord}
 k_m b\big\{[S+k_m(1-\theta\cdot\Pi/m)] C_L C_R
      +(P_L-u_{r'}\cdot q/m) C_R-C_L P_R\big\}
\end{equation}
with the phase $e^{-iq\cdot x}$ multiplying from the left and every
velocity acting to its right.

\paragraph{Sum over the two orders.}
We first combine the two terms subtracted above with the contact
term in \eqref{vert}, using the actual directions. The Pauli identity
\[
 (\bs\cdot f)(\bs\cdot g)=(f\cdot g)\one+i\bs\cdot(f\times g)
\]
gives $-k_m(C_L C_R+C_R C_L)=2(\theta\times u)\cdot
(\theta'\times u')/k_m$. Since $k_m=2m$, the sum at this electron is
\begin{equation}\label{cancel}
 \frac{e^{-iq_T\cdot x}}m
 \big[(\theta\times u)\cdot(\theta'\times u')-u\cdot u'\big].
\end{equation}
By the vector product identity, the bracket equals
\[
 (\theta\cdot\theta'-1)u\cdot u'-(\theta\cdot u')(\theta'\cdot u).
\]
The first term is $O(T^{-2})$ since
$1-\theta\cdot\theta'=|\theta-\theta'|^2/2$.
By transversality each factor in the second term is $O(T^{-1})$.
The endpoint weights control the phase in the pairing. Thus
\eqref{cancel} vanishes even after multiplication by $T$.

We can now add the two coefficients in \eqref{ord} at the limiting
directions. For equal polarizations only $b$ changes sign, so the
sum vanishes. For crossed polarizations set $C_t=-i\bs\cdot w'/k_m$
and $C_s=i\bs\cdot u/k_m$. With frequency $t$ on the right we have
$(b,C_L,C_R)=(1,C_s,C_t)$, and in the opposite order we have
$(-1,C_t,C_s)$. The sum is
\[
 k_m\big[-(S+k_m-2\theta\cdot\Pi)[C_t,C_s]
      + C_t(2P_{w'}-w'\cdot q/m)-C_s(2P_u-u\cdot q/m)\big].
\]
The Pauli identity gives $[C_t,C_s]=-2i\bs\cdot\theta/k_m^2$.
Using $k_m=2m$ and $q\cdot\theta=S$, we obtain
\[
 \frac{i}{m}\left[
 (\bs\cdot\theta)(k_m+S-2\theta\cdot\Pi)
 +\sum_{f\in\{u,w'\}}(\bs\cdot f)(f\cdot q-2f\cdot\Pi)\right].
\]
Since $u,w',\theta$ form an orthonormal basis, we can recombine
the three components. Restoring the phase and summing over
electron labels gives
\begin{equation}\label{L}
 \mathcal L(q,\theta)=\frac{i}{m}
       \sum_c e^{-iq\cdot x_c}
       [\,\bs_c\cdot(2m\theta+q)-2\bs_c\cdot\Pi_c\,] .
\end{equation}
Here $\Pi_c$ acts on the vector to the right of the bracket.

\subsection{Passage to the limit in the contour integral}
We keep the real frame and $q_0$ in \eqref{path} fixed on the
entire circle and substitute complex directions depending on $a$
only after taking the limit. For a fixed nonreal direction $d$,
$|\im((T+i\delta)d)|$ grows linearly in $T$, so the endpoint
weights would cease to control the phase.

In \eqref{expand} we group the two leading magnetic terms for each
electron with its contact term. For crossed polarizations the
preceding estimates, \eqref{cancel} and \eqref{endbounds} give
\begin{equation}\label{uniform}
 \sup_{T\ge T_0,\ |a-a_0|=r_0'}\|T \sourcevec_T(a)\|\le C,\qquad
 T \sourcevec_T(a)\rightharpoonup
 P\sum_{j=0}^N A_j(S)\mathcal L(S\theta+q_0,\theta)v_j .
\end{equation}
For the uniform bound we sum the finitely many estimates $C\|\psi\|$
and take the supremum over $\|\psi\|\le1$. For the weak limit we keep
$a$ and $\psi$ fixed. The limiting vector $\sourcevec_\infty(a)$ is holomorphic
near the closed disk by \eqref{endbounds} and holomorphy of the
resolvents at nonreal parameters.

For $\psi\in P\HH$, equations~\eqref{zero} and \eqref{evaluation} give
\[
 0=\la \psi,\Lev_D(T \sourcevec_T)\ra
   =\frac{1}{2\pi i}\oint_{|a-a_0|=r'_0}
          \la (\bar a-D)^{-1}\psi,T \sourcevec_T(a)\ra\dd a .
\]
At each point of the circle the test vector is independent of $T$,
so the integrand converges pointwise. The uniform bound
$C\|\psi\|/(r'_0-l)$ permits scalar dominated convergence, giving
$\la \psi,\Lev_D \sourcevec_\infty\ra=0$ for every $\psi\in P\HH$. Thus
\begin{equation}\label{S8}
 \boxed{\displaystyle
 \Lev_D\left[a\mapsto P\sum_{j=0}^N A_j(z-a)
          \mathcal L((z-a)\theta+q_0,\theta)v_j\right]=0 .}
\end{equation}
Since $z$ and the output circle were fixed, we needed no uniform
bound as $\im z\to0$ or $r'_0-l\to0$.

\paragraph{Spinless case.}
Here the one-photon vertices contain only orbital terms. By
\eqref{TL} the rightmost resolvent applied to the right endpoint
has norm $O(T^{-1})$. The left endpoint remains bounded, so all
products with a resolvent between the vertices vanish in the limit
without the factor $T$. With equal polarizations $u\cdot u'\to1$,
and the contact term tends to $-M(q)/m$ on the weighted inputs.
The same contour argument followed by division by $-1/m$ gives
\eqref{S8} with $\mathcal L$ replaced by $M$.

\Needspace{8\baselineskip}
\section{Fixing the transfer before approaching the real axis}\label{sec:dir}
To eliminate the velocity in \eqref{L}, we subtract two identities
with the same transfer $q$ and different directions. Since $S=z-a$
varies along the contour, keeping the transfer fixed requires
directions that depend on $a$. We must justify this substitution
in \eqref{S8}, which so far holds for fixed real directions.

\paragraph{Continuation of the directions.}
We first vary $(\theta,q_0)$ independently of $a$, subject to
$\theta^2=1$ and $\theta\cdot q_0=0$. Near each real pair solve
these equations successively for one component of $\theta$ and the
corresponding component of $q_0$, choosing an index with
$\theta_i\ne0$. The remaining components give local holomorphic
coordinates.

In \eqref{S8} the direction-dependent phases now act only on
$v_j$ or $\Pi_c v_j$, and the resolvents are independent of the
directions. By \eqref{endbounds} the vector inside the evaluation
is jointly holomorphic in $a$ and the chart coordinates on
sufficiently small complex neighborhoods. The contour integral
is therefore holomorphic in the chart coordinates. It vanishes
for real coordinates by \eqref{S8}, hence throughout a complex
neighborhood by the identity theorem applied in each coordinate.

Choose a real vector $q$ of length $Q$ in a bounded open annulus
whose inner radius exceeds $S_*$ by a fixed positive amount.
Take any unit vector $e\perp q$. For $S=z-a$ put
\begin{equation}\label{dir}
 d^\pm(a)=\frac S{Q^2}q\ \pm \sqrt{1-S^2/Q^2}\,e,\qquad
 b^\pm(a)=q-S d^\pm(a).
\end{equation}
Choose the branch of the square root that is positive at $S_*$.
By orthogonality, $(d^\pm)^2=S^2/Q^2+1-S^2/Q^2=1$ and
$q\cdot d^\pm=S$. Hence $d^\pm\cdot b^\pm=0$ and
$S d^\pm+b^\pm=q$. Restrict $Q$ to a closed interval of positive
length strictly between the two radii. Then $1-S^2/Q^2$ stays
uniformly away from zero for $S$ near $S_*$. The real pairs
$(d_*,b_*)=(d^\pm,b^\pm)|_{S=S_*}$ form a compact family.
In a chart near such a pair we have
\[
 |\im(S\theta+q_0)|
 \le |S-S_*|\,|\theta|+S_*|\theta-d_*|+|q_0-b_*| .
\]
A finite cover of the compact family lets us keep the right side
below the exponential rate in \eqref{endbounds} for all these pairs.
Only the rate enters the choice of neighborhoods. The resolvent
norms may grow as $z$ approaches the real axis.

Let $\gamma>0$ be small enough that for $|S-S_*|<\gamma$
each pair $(d^\pm(a),b^\pm(a))$ stays in its chart with the
required exponential bound. For a word choose
$0<\varepsilon_z<\min(\delta/8,2\gamma/3)$ for both signs of $\im z$,
then $0<l<r'_0<\varepsilon_z/4$. On either $z$-disk and the closed
$a$-disk we have
$|S-S_*|\le |z-z_0|+|a-a_0|<3\varepsilon_z/2<\gamma$.
For the seed take $0<l<r'_0<\min(\delta/8,\gamma)$.
By \eqref{ideal} the identity persists on smaller output intervals.

\paragraph{Substitution and subtraction.}
Let $\sourcevec(a,\theta,q_0)$ denote the vector inside the evaluation in
\eqref{S8}. Since its evaluation vanishes for every fixed pair
in the chart, \eqref{ideal} gives the jointly holomorphic factorization
\[
 \sourcevec(a,\theta,q_0)=(a-D)G(a,\theta,q_0).
\]
Substituting $(d^\pm(a),b^\pm(a))$ leaves the factor $a-D$ on
the left, so both functions still have zero evaluation by
\eqref{param}. The two transfers coincide. Thus subtraction cancels
the terms containing $\Pi_c$ and $\bs_c\cdot q$ in \eqref{L},
leaving
\[
 \mathcal L(q,d^+(a))-\mathcal L(q,d^-(a))
       =4i\sqrt{1-S^2/Q^2}\,\Sden(q,e).
\]
The scalar $4i\sqrt{1-S^2/Q^2}$ is holomorphic and nonzero on the
disk. Its reciprocal commutes with $a-D$, so division preserves
zero evaluation by \eqref{ideal}. In the spinless case either
substitution already gives the density $M(q)$. We have proved
\begin{equation}\label{freeze}
 \Lev_D\left[a\mapsto P\sum_{j=0}^N A_j(z-a) X_q v_j\right]=0 .
\end{equation}
\paragraph{Extension to all transfers and both half-planes.}
Fix a real unit vector $d$, put $q=\rho d$ and take $e\perp d$
of unit length. By \eqref{endbounds} the functions $X_{\rho d}v_j$
are holomorphic for $|\im\rho|<\beta$. The same circle works
throughout this strip because $\rho$ does not occur in the
resolvents. Thus the identity theorem extends \eqref{freeze} from
the interval of radii to every real $\rho$. In the spin case
linearity in $e$ removes the unit length restriction. At $q=0$
we may prescribe any $e$ by taking $d\perp e$.

For $N=0$ the vector in \eqref{freeze} is constant in $a$, so its
evaluation is $P X_q\phi$. For $N\ge1$ the $j=0$ term is again
constant in $a$, with value $P X_q R_z w$. Indeed, on the input
$w$ the restricted inverse agrees with the ordinary resolvent for
nonreal $z$. This proves \eqref{reflect} on an open set in each
half-plane with the same projection $P$.

To continue in the energy variable, fix $\zeta\notin\R$ and put
$h=|\im\zeta|$. Use the partition of Section~\ref{sec:eval} with
disk radii less than $h/2$. For $|z-\zeta|<h/4$ and $a$ in these
disks we have $|\im(\eta_i-z+a)|>h/4$ for every $i\ge1$.
Thus a single partition works throughout this neighborhood, and
the sum of the evaluations is holomorphic in $z$. By \eqref{ideal}
these sums agree on overlaps and coincide with the original
evaluation wherever a single disk suffices. The identity theorem
in each half-plane proves Proposition~\ref{prop:local} with $J$
unchanged.

\paragraph{The identity as a letter.}
We verify \eqref{reflect} also for $X_q=1$. For $1\le j\le N$,
use $g_j=(K-\eta_j)v_j$ and
$R_{\eta_j-S}(K-\eta_j+S)v_j=v_j$ to obtain
\[
 S A_j(S)v_j=A_{j-1}(S)B_jv_j-A_j(S)g_j .
\]
Since $B_jv_j=g_{j-1}$, the sum telescopes to $g_0=w$ because
$g_N=0$. The reflected term is therefore
the evaluation of $P w/(z-a)$, which equals
$(z-D)^{-1}P w=-P R_z w$.

The case of $1$ \emph{inside} a word is already covered by
\eqref{one}--\eqref{chain} and \eqref{endbounds}. For example,
when $N=1$ and $B_1=1$, the direct term in \eqref{reflect} is
$(\lambda-z)^{-1}P X_q\phi$. In the reflected term, $P$ commutes
with $R_{\lambda-z+a}$. On $P\HH$ we have
\[
 (D-\lambda+z-a)^{-1}-(z-\lambda)^{-1}
   =(a-D)(D-\lambda+z-a)^{-1}(z-\lambda)^{-1}.
\]
The right side has zero evaluation by \eqref{ideal} on each
sufficiently small disk. Thus the reflected term is
$(z-\lambda)^{-1}P X_q\phi$. The terms cancel for every $P X_q\phi$,
so this identity alone does not imply a gap.

\section{Propagation through sparse active radii}\label{sec:sparse}
In this section we prove the seed
\begin{equation}\label{seed}
             P([0,\lambda))X_q\phi=0
             \quad\text{for every generator }X_q .
\end{equation}
When $(0,B]\subset\Aset$, Proposition~\ref{prop:local} gives
\eqref{seed} directly. Indeed, for each $a_0\in[0,\lambda)$ take
$z_0=\lambda$ and $S_*=\lambda-a_0$. For fixed $X_q$ the interiors
of the resulting intervals $J$ relative to $[0,\infty)$ cover
$[0,\lambda)$.
Choose a countable subcover. Since the positive measure
$\|P(\cdot)X_q\phi\|^2$ vanishes on each interval, it vanishes
on their union.

We now prove \eqref{seed} under the weaker assumption
$0\in\overline{S_\xi}$, when the active radii accumulate at
zero but may leave gaps. Proposition~\ref{prop:local} with $N=0$
gives vanishing at output energies in $(\lambda-\Aset)\cap[0,\lambda)$.
The next lemma lets us subtract a further element of $\Aset$ from
each positive energy already reached. Besides $N=0$, we use only
the case $N=1$ of the proposition.

\pdfbookmark[2]{Lemma B.6.1. Moving the output below an input gap}{lemshift}
\begin{lem}[Moving the output below an input gap]\label{lem:shift}
Let $O\subset(0,\lambda)$ be open and suppose $P(O)Y_q\phi=0$
for every generator $Y_q$. Then for all generators $X_q$,
\begin{equation}\label{shift}
 P\big((O-\Aset)\cap[0,\lambda)\big)X_q\phi=0,
 \qquad O-\Aset=\{z_0-S_*: z_0\in O,\ S_*\in\Aset\}.
\end{equation}
\end{lem}
\begin{proof}
Put $I=(O-\Aset)\cap[0,\lambda)$ and fix two generators $X',Y'$.
For each $a_0\in I$ choose $z_0\in O$ and $S_*\in\Aset$ with
$z_0-a_0=S_*$. By hypothesis and the openness of $O$, the
spectral measure of $w=Y'\phi$ vanishes on an interval about
$z_0$. This supplies the required input gap even if $a_0\notin O$.
Apply Proposition~\ref{prop:local} with $N=1$ and use
\eqref{ideal} to restrict to a common interval $J$ about $a_0$.
In both half-planes we obtain
\begin{equation}\label{length1}
 P(J) X' R_z Y'\phi
   =-\Lev_D[a\mapsto P(J)Y' R_{\lambda-z+a}X'\phi] .
\end{equation}

To recover a single generator we choose $X',Y'$ with large momentum transfers
whose sum stays fixed. Then $X'Y'\phi$ will converge weakly to
a nonzero scalar multiple of $X_q\phi$. We split the intermediate
energy at $M_*=2\lambda$. After projection by $P(I)$ the
high-energy part vanishes for every pair of generators, and
the low-energy part tends to zero in norm for the chosen pairs.

\paragraph{The high-energy projection.}
Fix real $x>M_*$. Since $a_0+l=\sup J<\lambda$,
we can choose $l<r<x-\lambda-a_0$. For $|a-a_0|\le r$ and $z$
near $x$ we have $\re(\lambda-z+a)<0$. Thus the resolvent on
the right of \eqref{length1} is holomorphic in $(z,a)$ with
values in the bounded operators on $\HH$. We need no spectral
restriction such as \eqref{seed} on $X'\phi$ here.
By \eqref{evaluation} the left side has a common analytic extension
through $x$ from both half-planes. This absence of
a jump implies
\begin{equation}\label{high}
        P(I)X' P((M_*,\infty))Y'\phi=0 .
\end{equation}
Indeed, for $\psi\in\HH$ define a complex measure by
\[
 \nu(\Delta)=\la (X')^*P(J)\psi,P(\Delta)Y'\phi\ra .
\]
Orthogonality of spectral projections on disjoint sets and
Cauchy--Schwarz give
$\|\nu\|_{\rm TV}\le\|(X')^*P(J)\psi\|\|Y'\phi\|$.
Pair the left side of \eqref{length1} with $\psi$ to obtain
$f(z)=\int (r-z)^{-1}\dd\nu(r)$. Then
\[
 \frac{f(x+i\varepsilon)-f(x-i\varepsilon)}{2\pi i}
   =\int\frac{\varepsilon}{\pi((x-r)^2+\varepsilon^2)}\dd\nu(r).
\]
The common extension implies that the left side tends to zero
uniformly on compact subsets of $(M_*,\infty)$. Integrate against
$\chi\in C_c^\infty((M_*,\infty))$. On the right, convolution
with the Poisson kernel converges uniformly to $\chi$,
so the limit is $\int\chi\dd\nu$. Hence $\nu$ vanishes on
$(M_*,\infty)$. Varying $\psi$ proves \eqref{high} with $J$ in
place of $I$. For each fixed pair $X',Y'$, the relative interiors
of these intervals cover $I$. A countable subcover gives \eqref{high}.
Both $I$ and $M_*$ are independent of the pair.

\paragraph{The low-energy projection.}
Fix $q$. For Pauli spins choose a real unit vector $c\perp q$
and a real orthonormal pair $u,v$ with $u\times v=c$.
For $L>0$ put $p_L=q+Lc$ and set
\[
 u_L=u-\frac{u\cdot p_L}{|p_L|^2}p_L,\qquad
 X_L=\Sden(p_L,u_L),\qquad Y_L=\Sden(-Lc,v).
\]
Both polarizations are transverse, $\|u_L\|\le1$ and $u_L\to u$.
In the spinless case use $X_L=M(q+Lc)$ and $Y_L=M(-Lc)$ with
any unit $c$. In both cases the generators are uniformly bounded.
For the low-energy part it suffices to show that
\begin{equation}\label{low}
 \|P_{M_*}Y_L\phi\|\le C/L .
\end{equation}
Let $\|\psi\|=1$ and $\psi_*=P_{M_*}\psi$. The form comparison in
Section~\ref{sec:graph} gives $\|\psi_*\|_{H_x^1}\le C_{M_*}$ even
when $M_*\ge\tau$. For a constant spin matrix $D_a$ of norm at
most one, the fiber inner product of $\psi_*$ and $D_a\phi$ belongs
to $W^{1,1}$ in the spatial variables. Integration by parts in
the direction $c$ of the variable $x_a$ gives
\[
 L\,|\la \psi_*, e^{iLc\cdot x_a}D_a\phi\ra|
 \le \|\nabla_a \psi_*\|\|\phi\|+\|\psi_*\|\|\nabla_a\phi\| .
\]
This calculation takes place in the labelled space. Summing over
electron labels and taking the supremum over $\psi$ proves \eqref{low}
without a spatial localization estimate at $M_*$.

\paragraph{The limit of the product.}
Insert $1=P_{M_*}+P((M_*,\infty))$ between the two generators.
Equations~\eqref{high} and \eqref{low} yield
\[
 P(I)X_LY_L\phi=P(I)X_LP_{M_*}Y_L\phi\longrightarrow0
 \quad\text{in norm}.
\]
For the unprojected products we claim that
\begin{equation}\label{fusion}
 X_LY_L\phi\rightharpoonup
 \begin{cases}
 i\Sden(q,c)\phi &\text{for Pauli spins},\\
 M(q)\phi &\text{for spinless particles}.
 \end{cases}
\end{equation}
For equal labels the phases multiply to $e^{-iq\cdot x_a}$.
In the spin case the order of the factors gives
\[
 (\bs_a\cdot u_L)(\bs_a\cdot v)
 =(u_L\cdot v)1+i\bs_a\cdot(u_L\times v)
 \longrightarrow i\bs_a\cdot c .
\]
For distinct labels $a,b$, the phase contains
$e^{iLc\cdot(x_b-x_a)}$. Pairing with a fixed test vector gives
an $L^1$ density for each matrix component by Cauchy--Schwarz.
Since the coefficients remain bounded as $L$ varies, each term
tends to zero by the Riemann--Lebesgue lemma.
This proves \eqref{fusion} in both models. The fixed projection
$P(I)$ preserves weak convergence, and the projected products
converge to zero in norm. Thus \eqref{shift} follows by varying
the transfer and, for Pauli spins, the transverse direction.
At $q=0$ every unit $c$ is allowed by the extension to zero in
Section~\ref{sec:dir}. We used no spectral support assumption
on a product of two letters.
\end{proof}

\paragraph{Iteration down to zero.}
Let $j\Aset$ denote the set of sums of $j$ elements of $\Aset$ and put
\[
 I_j=(\lambda-j\Aset)\cap[0,\lambda),\qquad j\ge1 .
\]
For each generator, the case $N=0$ of Proposition~\ref{prop:local}
and a countable subcover give $P(I_1)X_q\phi=0$.
Suppose this vanishing holds on $I_j$ for every generator.
Then $O=I_j\cap(0,\lambda)$ is open since $\Aset$ is open.
For $a_0=\lambda-\sum_{i=1}^{j+1}S_i\ge0$ with $S_i\in\Aset$,
the point $z_0=a_0+S_{j+1}$ belongs to $O$.
Lemma~\ref{lem:shift} therefore gives vanishing on $I_{j+1}$,
including $a_0=0$ whenever it occurs, since $z_0$ is positive.

To show that $\bigcup_{j\ge1} I_j=[0,\lambda)$, we express
each positive difference as a sum of allowed shifts. Given $x>0$, take $u\in\Aset$ with $0<u<x$ and choose
$\delta>0$ so that $[u,u+\delta)\subset\Aset$.
Since $0\in\overline{\Aset}$, there is $h\in\Aset$ with $h<\delta$.
For $k'=\lfloor(x-u)/h\rfloor$,
\[
 x=(x-k'h)+k'h,\qquad x-k'h\in[u,u+h)\subset\Aset .
\]
Thus $x$ is an exact sum of $k'+1$ elements of $\Aset$.
Taking $x=\lambda-a_0$ for each $a_0\in[0,\lambda)$ proves
the covering assertion. The countable union gives \eqref{seed}.
The induction in Section~\ref{sec:cuts} starts from it and
requires no lower bound on the widths of the active intervals.

\section{Spectral support of words of arbitrary length}\label{sec:cuts}
We show that a gap in the spectral measures of words of length
one persists for words of arbitrary length. The spectrum of $K$
may meet this gap. We start from the seed \eqref{seed} proved in
Section~\ref{sec:sparse}.

\paragraph{The induction step.}
The seed \eqref{seed}, linearity and $K\phi=\lambda\phi$ give
spectral support in $[\lambda,\infty)$ for every word of length
one. Suppose the same holds for all words of length $N\ge1$.
Fix such a word $w$ with its resolvent parameters and fix a
generator $X_q$. To add this generator on the left we must show that
\[
 P([0,\lambda)) X_q R_\eta w=0\qquad\text{for every }\eta<0 .
\]
For each $0\le a_0<\lambda$, choose $S_*\in\Aset$ with
$0<S_*<\lambda-a_0$, using only $0\in\overline{\Aset}$.
Then $z_0=a_0+S_*\in(0,\lambda)$, so the induction hypothesis
gives the required gap in the spectral measure of $w$ near this
input energy. Proposition~\ref{prop:local} gives an interval $J$
about the output energy, common to both half-planes.
Put $b'=\sup J<\lambda$.

\paragraph{Two holomorphic representations.}
With $P=P(J)$ and $D=K|_{P\HH}$, define
\[
 F(z)=P X_q R_z w,\qquad
 G(z)=-\Lev_D\left[a\mapsto P\sum_{j=1}^N A_j(z-a)X_qv_j\right].
\]
By \eqref{reflect} these functions agree for $\im z\ne0$.
The induction hypothesis gives a holomorphic extension of $F$
to $\C\setminus[\lambda,\infty)$. We use the seed again to extend
$G$ holomorphically to $\C\setminus(-\infty,b']$. Since
$b'<\lambda$, the excluded intervals are disjoint.

Fix real $a\in J$ and consider the resolvents in \eqref{Aj}.
For $1\le i<N$, a singularity would require
$\eta_i-z+a\in[0,\infty)$, hence $z\in(-\infty,b']$ since
$\eta_i<0$. For $i=N$ the resolvent occurs only in the last
product, where $R_{\lambda-z+a}$ acts directly on $X_q\phi$.
By \eqref{seed} we can therefore restrict this inverse to the
spectral subspace for energies at least $\lambda$. A singularity
again requires real $z\le a\le b'$. For $1\le i<N$ we used the
resolvent on all of $\HH$, so we need no information about
spectral support after multiplication by a letter.

As $z$ ranges over a compact subset of the proposed domain of $G$,
the distances of the resolvent parameters from the respective
spectral sets have a common positive lower bound for $a\in J$.
A smaller positive bound holds in a complex neighborhood of $J$.
We can thus use a single finite partition of $J$ with evaluation
circles in that neighborhood. Holomorphy follows from
\eqref{evaluation} and compatibility under restriction in \eqref{ideal}.

\paragraph{A uniform bound in the spectral parameter.}
The domains cover $\C$. On the real interval $(b',\lambda)$ the
representations agree by continuity from nonreal points, so they
define one entire vector-valued function. We bound it separately
on either side of the midline between the excluded intervals.
Put $d=(\lambda-b')/2$. For $\re z\le b'+d$,
\[
 \|F(z)\|\le d^{-1}\|X_q\|\|w\|.
\]
For $\re z\ge b'+d$, subdivide $J$ into pieces of half-width
less than $d/4$. On each evaluation circle of radius $d/2$ centered
in $J$ we have $\re(z-a)\ge d/2$. Hence each inverse in $G$ has norm
at most $2/d$ on its indicated subspace. With $l$ the half-width of
the piece and $r=d/2$, the factor $(1-l/r)^{-1}$ in the bound
following \eqref{evaluation} is at most $2$. The sum is finite, so the resulting bound
is independent of $z$.

By Liouville's theorem every scalar pairing is constant, and
the constant is zero since $F(-t)\to0$ as $t\to\infty$.
Thus $P(J)X_qR_\eta w=0$ for every $\eta<0$ on the same interval
$J$. For fixed $w,X_q$ one countable subcover therefore
suffices for all $\eta<0$. If the new letter is
the identity, $R_\eta w$ has spectral support
in $[\lambda,\infty)$ by spectral calculus. Linearity completes the induction for
every new letter in $\gen$.

\section{Local commutation and the active sector}\label{sec:irr}
By Sections~\ref{sec:sparse} and~\ref{sec:cuts}, all words have
spectral support in $[\lambda,\infty)$. To reach a contradiction
we prove that they span a dense subspace of the sector with no
inactive photons, where the spectrum extends down to zero.
To prove irreducibility here, we show that the projection onto
the closed span commutes separately with the local velocities
and the free field energy. We then recover the ordinary momenta
and the field operators, forcing the projection to be the identity.

\subsection{The active modes and the algebra generated by the letters}
Split $\hh=\hh_{\rm act}\oplus\hh_{\rm ina}$ according to the sets
$\{\xi\ne0\}$ and $\{\xi=0\}$, keeping both polarizations.
Write $\FF_{\rm act}=\Fb(\hh_{\rm act})$ and
$\FF_{\rm ina}=\Fb(\hh_{\rm ina})$. Denote by $\HH_{\rm act}$ the
sector with the inactive photons in the vacuum. We identify
$\HH=\HH_{\rm act}\otimes\FF_{\rm ina}$ by Fock factorization.
Every interaction coefficient lies in $\hh_{\rm act}$. By the
field bounds, the projection onto the inactive vacuum preserves
the bare operator domain and commutes with the interaction there.
It therefore reduces $K$. Denote the self-adjoint restriction by
$K_{\rm act}$. The Hamiltonian decomposes as
\begin{equation}\label{active}
 K=K_{\rm act}\otimes1+1\otimes\dg(s|_{\hh_{\rm ina}}).
\end{equation}
To verify \eqref{active} on a common core, use graph comparison
with the bare operator both on the full space and on the
restriction to $\HH_{\rm act}$. Truncate the photon numbers in
both factors and restrict each radius to a compact band in
$(0,\infty)$. On each resulting sector the field energy is
bounded, so finite sums of creation products with band-supported
packets approximate the field variables in the graph norm.
Tensoring with antisymmetrized particle tests gives a core on
which the identity follows directly. This argument requires
no regularity of the boundary of the active set.

To locate the eigenvector, consider any sector with at least one
inactive photon. In a spectral representation of $K_{\rm act}$, fix
all variables except one inactive radius $s$. The total energy
then has the form $r+s$. The preimage of a Lebesgue null set under
$s\mapsto r+s$ has measure zero even after restriction to inactive
modes. Fubini's theorem gives absolute continuity on every such
sector, so $\phi$ belongs to $\HH_{\rm act}$. Since the inactive
field energy is nonnegative and vanishes on its vacuum,
\eqref{active} gives $\inf\sigma(K_{\rm act})=\inf\sigma(K)=0$.
We work on $\HH_{\rm act}$ for the remainder of this section.
Here $\hf$ denotes the active free field energy and $\QQ$ the
form domain restricted to $\HH_{\rm act}$.

\paragraph{The space generated by the words.}
Let $\mathcal C$ be the closed span of the words $w$ in
\eqref{words}, including the word $\phi$ given by the identity.
Both the letters and the resolvents preserve the active sector.
By Section~\ref{sec:cuts},
\[
 0\ne\mathcal C\subset P([\lambda,\infty))\HH_{\rm act}.
\]
For every $t>0$ and $B\in\gen$, the vector $B R_{-t}w$ is again
a word. Taking $B=1$ gives invariance under $R_{-t}$. Moreover, $t R_{-t}\to1$
strongly by spectral calculus, since $0\le t/(r+t)\le1$ for
$r\ge0$. Thus $Bw=\lim_{t\to\infty}tB R_{-t}w\in\mathcal C$.
Boundedness extends both invariances to all of $\mathcal C$.
Since $R_{-t}$ is self-adjoint and $\gen$ is closed under adjoints,
the orthogonal projection $Q$ onto $\mathcal C$ commutes with
$R_{-t}$ and all the letters. Thus $Q$ reduces $K_{\rm act}$ and
commutes with the von Neumann algebra generated by the letters.

\paragraph{Spin and position multipliers.}
For Pauli spins we first remove the transversality restriction.
Matrices for distinct electron labels commute, and for equal labels
the Pauli commutator gives
\[
 [\Sden(q,v),\Sden(q',w)]=2i\Sden(q+q',v\times w).
\]
Here the sum in \eqref{dens} defines the right side even for
a spin direction with a longitudinal component. Given any
momentum $p$ and unit vector $c$, take an orthonormal pair $v,w$ with
$v\times w=c$, and put $q=(p\cdot w)w$, $q'=p-q$.
Then $v\cdot q=w\cdot q'=0$, so both inputs are allowed and
$\Sden(p,c)$ belongs to the algebra for all $p,c$.
By Fourier inversion the algebra also contains
\[
 S_f(c)=\sum_a f(x_a)\bs_a\cdot c\qquad (f\in C_c^\infty(\R^3)).
\]
Indeed, the densities are strongly continuous and uniformly
bounded in $p$. Since the Fourier transform of $f$ is integrable,
the strong integral belongs to the algebra. By dominated
convergence, uniformly bounded pointwise convergence of $f$
gives strong convergence of $S_f(c)$. Smooth cutoffs tending to
$1$ and the functional monotone class theorem thus give
membership in the algebra for every bounded Borel $f$.

To obtain the scalar multipliers $N_f=\sum_a f(x_a)1$, we
localize the spin matrices to cubes and square them. First take
a bounded continuous $f$. For each mesh size partition $\R^3$
into half-open cubes $C$ and form
\[
 \sum_C f_C S_{\one_C}(c)^2 ,
\]
where $f_C$ is the value of $f$ at the center of $C$ and $|c|=1$.
At a configuration with $n_C$ electrons in $C$, the spin matrix
$S_{\one_C}(c)$ has norm at most $n_C$. Since
$\sum_C n_C^2\le n^2$, the series converges strongly and its norm
is at most $n^2\|f\|_\infty$. Outside the null set of collisions,
each occupied cube eventually contains one electron as the mesh
tends to zero. The equality $(\bs_a\cdot c)^2=1$ and dominated
convergence now give the strong limit $N_f$. In the spinless case
Fourier inversion of $M(q)$ gives $N_f$ directly for smooth compactly
supported $f$. In both cases the monotone class argument gives $N_f$
for every bounded Borel $f$.

These multipliers distinguish unordered configurations of distinct
points. For disjoint open balls $\mathcal O_1,\ldots,\mathcal O_n$, the product
$\prod_{a=1}^n N_{\one_{\mathcal O_a}}$ is the indicator of the union of
all permutations of $\mathcal O_1\times\cdots\times \mathcal O_n$. Indeed, the product is
nonzero exactly when each ball contains one of the $n$ points,
and then it equals one. Taking rational centers and radii with
disjoint closures gives a countable basis of such permutation
unions for the unordered distinct configurations. Thus the
corresponding indicators generate the symmetric Borel sets off
the collision set. In particular $Q$ commutes with all bounded
symmetric scalar position multipliers.

\subsection{The local velocity identity}
\paragraph{Restriction to an ordered set of configurations.}
To work with individual electron labels, cover the distinct
labelled configurations by the countable family of products
$\mathcal O=\mathcal O_1\times\cdots\times \mathcal O_n$ of balls just described.
The permuted copies of $\mathcal O$ are disjoint. On their union the
squared norm of an antisymmetric function is $n!$ times the
squared norm of its restriction to $\mathcal O$. Thus restriction followed
by multiplication by $\sqrt{n!}$ gives a unitary map onto
\[
 L^2(\mathcal O;\mathcal V),\qquad
 \mathcal V=(\C^2)^{\otimes n}\otimes\FF_{\rm act},
\]
with the spin factor omitted in the spinless case. To construct
the inverse, divide by $\sqrt{n!}$ and extend using the permutation
sign and the corresponding permutation of the spin factors.
Every bounded scalar multiplier on $\mathcal O$ extends by symmetry to the
union and by zero elsewhere. Thus the subspace supported on the
union reduces $Q$, and the induced projection on $L^2(\mathcal O;\mathcal V)$
commutes with every bounded scalar multiplier.

\paragraph{The measurable family of projections.}
To represent the projection pointwise, choose an orthonormal basis $(e_j)$ of
$\mathcal V$. For a finite linear combination $v$ of the $e_j$
with rational complex coefficients, put $g_v=Q(\one_{\mathcal O} v)$ on
this chart, which has finite measure. For measurable $A\subset \mathcal O$,
\[
 Q(\one_A v)=\one_A g_v,\qquad
 \int_A\|g_v(x)\|^2\dd x\le |A|\,\|v\|^2 .
\]
Thus $\|g_v(x)\|\le\|v\|$ almost everywhere. There are only countably
many such $v$ and linear relations over $\mathbb Q+i\mathbb Q$.
Outside a common null set, $v\mapsto g_v(x)$ extends to a contraction
$Q(x)$ on $\mathcal V$. The functions $Q(\cdot)v$ are measurable
by approximation. The identity on indicators and density of simple
functions give $(Q\psi)(x)=Q(x)\psi(x)$ in $L^2(\mathcal O;\mathcal V)$.
Testing $Q=Q^*=Q^2$ against $\one_A e_i$ and $\one_A e_j$ for
every measurable $A\subset \mathcal O$ gives the corresponding identities
for the matrix entries almost everywhere. A single exceptional
null set suffices for all $i,j$.

For Pauli spins, $S_{\one_{\mathcal O_a}}(c)$ restricted to $\mathcal O$ acts by
$\bs_a\cdot c$. Taking the three coordinate directions for each
$a$ gives matrices generating the full matrix algebra on
$(\C^2)^{\otimes n}$. Since $Q(x)$ commutes with all of them almost
everywhere, we obtain
\begin{equation}\label{fiber}
                      Q(x)=1_{\rm spin}\otimes Q_{\rm f}(x)
\end{equation}
with the spin factor omitted in the scalar model. On an overlap of
ordered charts the two representations of $Q$ agree almost everywhere.
Indeed, we can test both on antisymmetric extensions of basis vectors
times the indicator of the overlap. Reordering conjugates the spin
part by a permutation and leaves $Q_{\rm f}(x)$ unchanged. There
are only countably many charts and permutations.

\paragraph{Commutation with a local velocity.}
To extract the velocity from the Hamiltonian we conjugate by
a position-dependent phase. By spectral calculus $Q$ preserves
$\QQ=D((1+K_{\rm act})^{1/2})$. Let $f$ be a real, smooth, bounded
symmetric function with bounded first and second derivatives.
Multiplication by $e^{itf}$ preserves $\QQ$ and commutes with $Q$.
As an identity of forms on $\QQ$ we have
\[
 e^{-itf}K_{\rm act}e^{itf}
 =K_{\rm act}+\frac{t}{m}T_f+\frac{t^2}{2m}|\nabla f|^2,
 \qquad T_f=\sum_a\nabla_a f\cdot\Pi_a-\frac{i}{2}\Delta f .
\]
Conjugation adds $t\nabla_a f$ to $\Pi_a$. The product rule on
tests gives the expansion, which extends by form continuity since
$T_f\colon\QQ\to\HH_{\rm act}$ is bounded. Since the phase commutes
with the projection, the cross terms between $Q$ and $1-Q$ vanish
for all $t$ in the conjugated form. The linear coefficients give
\[
 \la(1-Q)u,T_f Q\psi\ra=\la Qu,T_f(1-Q)\psi\ra=0
 \qquad (u,\psi\in\QQ).
\]
By density in the first variable, $T_f Q\psi=QT_f \psi$ for $\psi\in\QQ$.

To isolate one component, fix a smaller product of balls $\mathcal O'$
with closure in $\mathcal O$. Choose a real $\chi\in C_c^\infty(\mathcal O)$ equal to one near
$\overline{\mathcal O'}$. Extend $f_0(x)=\chi(x)x_{a,i}$ by zero and put
$f(x)=\sum_{\pi\in\mathrm{Sym}(n)}f_0(\pi^{-1}x)$.
This smooth symmetric function has compact support and equals
$x_{a,i}$ near $\overline{\mathcal O'}$ since the permuted copies of $\mathcal O$
are disjoint. On the smaller product
$T_f$ agrees with $\Pi_{a,i}$, so the commutation relation gives
\begin{equation}\label{locvel}
       \Pi_{a,i} Q\psi(x)=(1_{\rm spin}\otimes Q_{\rm f}(x))
                                  \Pi_{a,i}\psi(x) .
\end{equation}
This equality holds in the local $L^2$ space. We use the fiber
projection on the right because $\Pi_{a,i}\psi$ need not be
antisymmetric and hence may lie outside the domain of $Q$.
For form vectors $u,\psi$, \eqref{locvel} and its counterpart for
$1-Q$ place $\Pi_{a,i}Qu$ and $\Pi_{a,i}(1-Q)\psi$ in orthogonal
subspaces of the fiber almost everywhere on the smaller product.
For fixed $u,\psi$ we may take a single exceptional null set for
all components and a countable cover by smaller products. Thus
each kinetic cross term vanishes.
The potential and the scalar shift have zero cross terms by the
same fiber orthogonality. We discard the null set of collisions
only in the integrals, so no cutoff of arbitrary form vectors
near collisions is needed.

\subsection{Taking the spin trace before rotating the field}
The cross terms in the full form of $K_{\rm act}$ vanish since
$Q$ reduces $K_{\rm act}$. Subtraction leaves zero cross terms
for $\hf+V_{\rm sp}$. To isolate the free field energy we trace
over spin. Fix a chart $\mathcal O$ and take
$u,v\in C_c^\infty(\mathcal O)\odot D(\hf^{1/2})$.
For each vector $e_j$ of an orthonormal spin basis, extend
$e_j\otimes u$ and $e_j\otimes v$ by antisymmetry. Apply $Q$ to
the first extension and $1-Q$ to the second. These projected
vectors lie in $\QQ$ and stay supported in the union of the
permuted copies. By covariance the integrals of the full magnetic
term over all copies agree. On $\mathcal O$ the summand
$\sigma_{a,i}\PhiS(R_{a,i})$ contributes, up to normalization,
\[
 \la e_j,\sigma_{a,i}e_j\ra\int_{\mathcal O}
 \la Q_{\rm f}(x)u(x),\PhiS(R_{a,i}(x))(1-Q_{\rm f}(x))v(x)\ra\dd x .
\]
The integral is finite by the field estimate and independent of
$j$ by \eqref{fiber}. Summing over $j$ eliminates the magnetic
term because $\Tr_{\rm spin}\sigma_{a,i}=0$ and multiplies the
free field cross term by $2^n$. Dividing by this factor gives
\[
 \la\hf^{1/2}Q_{\rm f}u,\hf^{1/2}(1-Q_{\rm f})v\ra=0
 \quad\text{in }L^2(\mathcal O;\FF_{\rm act}).
\]
Here $Q_{\rm f}$ is the multiplication operator on the chart.
In the scalar model the same relation holds directly since
$V_{\rm sp}=0$. Taking $v=u$ and decomposing $u$ yields
\[
 \|\hf^{1/2}Q_{\rm f}u\|^2+\|\hf^{1/2}(1-Q_{\rm f})u\|^2
   =\|\hf^{1/2}u\|^2 .
\]

\paragraph{Extension in the field form norm.}
The preceding tests are dense in $L^2(\mathcal O;D((1+\hf)^{1/2}))$ for
the field form norm alone. Applying the last identity to
differences in any approximating sequence shows that both
projected sequences are Cauchy in that norm. Their $L^2$ limits
are the projections of the original limit. Closedness of
$\hf^{1/2}$ gives domain invariance, and the cross terms still
vanish by continuity. To deduce commutation with the resolvent,
let $w=(1+\hf)^{-1}g$ on the chart. Its variational equation is
\[
 \la v,w\ra+\la\hf^{1/2}v,\hf^{1/2}w\ra=\la v,g\ra .
\]
Testing with $Q_{\rm f}v$ shows that $Q_{\rm f}w$ solves the same
equation with datum $Q_{\rm f}g$. Thus $Q_{\rm f}$ commutes with
$(1+\hf)^{-1}$ and hence with $e^{it\hf}$.

To pass to the full fermionic space, enumerate the product charts
as $\mathcal O^{(j)}$ and put
\[
 V_j=\bigcup_{\pi\in\mathrm{Sym}(n)}\pi \mathcal O^{(j)},\qquad
 W_j=V_j\setminus\bigcup_{i<j}V_i .
\]
The sets $W_j$ are disjoint and cover the distinct configurations.
Each $W_j$ is permutation invariant. Multiplication by its indicator
therefore preserves antisymmetry and commutes with $Q$ and with
$e^{it\hf}$. The chart identity holds on $V_j$ by the unitary
restriction described above, hence also on $W_j$. Summing these
identities gives $Qe^{it\hf}=e^{it\hf}Q$ since the collision set is
null. This step uses no spatial derivatives of the indicators.

\subsection{From local momentum to a constant field projection}
We use free field rotations to remove the field from the local
velocity identity. The rotations $e^{it\hf}$ preserve $\QQ$ and
commute with spatial derivatives. Apply \eqref{locvel} to
$e^{-it\hf}\psi$ and act on the result by $e^{it\hf}$. By the
commutation just proved on each chart, both projections remain
unchanged and $\Pi_{a,i}$ becomes $p_{a,i}-\kappa\PhiS(e^{its}G_{a,i})$.
We show that the field term tends weakly to zero as $t\to\infty$.

For fixed $x$, pairing $e^{its}G_{a,i}(x)$ with a one-photon
test gives the Fourier transform in $s$ of a function in $L^1$
by Cauchy--Schwarz. Hence $e^{its}G_{a,i}(x)$ tends weakly to
zero by the Riemann--Lebesgue lemma. Between finite photon
vectors a field matrix element depends continuously and
real-linearly on its coefficient, so it too tends to zero.
Dominated convergence gives the same conclusion for simple
spatial tensors with finite photon values in the field form
domain. The estimate
\[
 \|\PhiS(e^{its}G_{a,i})u\|\le C\|(1+\hf)^{1/2}u\|
\]
is uniform in $t$. Approximation thus gives weak convergence
to zero for every input in the field form domain and every test
in the Hilbert space. In the rotated identity the inputs $Q\psi,\psi$
are fixed elements of $\QQ$. On the right we can move the bounded
fiber projection to the test vector. Taking weak limits in the
local $L^2$ space gives
\[
 p_{a,i}Q\psi=(1_{\rm spin}\otimes Q_{\rm f}(\cdot))p_{a,i}\psi
 \qquad (\psi\in\QQ).
\]
Working in this space avoids choosing pointwise exceptional
sets common to all $t$.

\paragraph{Independence of the configuration.}
Let $h\in D(\hf^{1/2})$. Multiply a fixed unit spin vector
tensored with $h$ by a smooth cutoff supported in a chart and
equal to one on a smaller product, then extend by antisymmetry.
On the smaller product the right side of the momentum identity
vanishes for every $a,i$. Pairing with the same spin vector
and any $h'\in\FF_{\rm act}$ gives
\[
 \partial_{x_{a,i}}\la h',Q_{\rm f}(x)h\ra=0
 \quad\text{in distributions}.
\]
The smaller products cover the chart. Since the chart is connected,
each such scalar function is constant almost everywhere there.
Choose countable dense families of $h,h'$ and use boundedness to
obtain a single constant projection on the chart.

The space of distinct labelled configurations in three dimensions
is path connected. Indeed, choose an intermediate configuration
disjoint from both endpoints and move one point at a time, first
to the intermediate configuration and then to the final one.
Each path can avoid the finitely many stationary points.
Nonempty chart intersections have positive measure, so the
constants agree on overlaps, also after reordering. Following
a path through overlapping charts gives $Q=1\otimes Q_0$ with
$Q_0$ a fixed projection commuting with $\hf$.

\paragraph{The action on creation products.}
Write $G_{i,x}$ for component $i$ of the field coefficient of an
electron at $x\in\R^3$. Subtract the local momentum relation from
\eqref{locvel} and divide by $-\kappa\ne0$. Using the same cutoff
tests gives
\[
 \PhiS(G_{i,x})Q_0 h=Q_0\PhiS(G_{i,x})h
 \qquad(h\in D(\hf^{1/2})).
\]
For each fixed $h$ this holds first almost everywhere in each
position ball by Fubini. Both sides are continuous in $x$ by
the first field estimate and dominated convergence for the
coefficients. Each position occurs in a chart of distinct
configurations, so the identity holds for every $x$.

Since $s>0$ almost everywhere, $\ker\hf=\C\Om$. Thus $Q_0\Om=c\Om$ with $c\in\{0,1\}$.
Every finite creation product of coefficients $G_{i,x}$ on the
vacuum belongs to $D(\hf^{1/2})$ because $\sqrt{s}G_{i,x}\in\hh$.
Suppose $Q_0$ acts by $c$ on all such products of degree at most
$j$. For a product $u$ of degree $j$ and a coefficient $G=G_{i,x}$,
the identity $a^*(G)=\sqrt2\,\PhiS(G)-a(G)$ gives
\[
 Q_0 a^*(G)u=\sqrt2\,\PhiS(G)Q_0u-Q_0a(G)u=c\,a^*(G)u .
\]
The last equality uses the fact that $a(G)u$ is a linear combination
of products of degree $j-1$, or zero if $j=0$.
This proves the assertion for every degree. Since $Q_0$ is complex
linear and creation products are complex multilinear in their
coefficients, the assertion extends to coefficients in the complex
span of the $G_{i,x}$.

It remains to prove that this span is dense in $\hh_{\rm act}$.
Let $h\in\hh_{\rm act}$ be orthogonal to every coefficient and
extend $h$ by zero in the inactive region. By orthogonality,
the Fourier transforms of all three components of
\[
 k\longmapsto
 \frac{\xi(k)}{|k|^{3/2}}
 \sum_{\ell=1}^2\overline{h(|k|,\widehat k,\ell)}\,
                 e(\widehat k,\ell),\qquad \widehat k=k/|k|,
\]
vanish. This vector belongs to $L^1(\R^3)$ by
$\mathrm d^3k=s^2\dd s\dd\theta$ and Cauchy--Schwarz in the radial
representation. Fourier uniqueness and independence of the two
polarizations give $h=0$ almost everywhere on the active set.
Hence the creation products are total in active Fock space.

The nonzero projection $Q$ must therefore be the identity on
$\HH_{\rm act}$. The spectral lower bound $\lambda>0$ on its range
now contradicts $\inf\sigma(K_{\rm act})=0$. This proves
Theorem~\ref{excited} without using wave operators or making any
assumption on the existence or multiplicity of a ground state.

\section{An excited level with an infrared cutoff}\label{sec:ex}
We construct a profile vanishing on a ball about the origin
for which Theorem~\ref{main} applies and $K$ has a positive
eigenvalue below $\tau$ at nonzero coupling
(Remark~\ref{rem:annulus}).

\pdfbookmark[2]{Proposition B.9.1. A cutoff with a persistent excited level}{annulus}
\begin{prop}[A cutoff with a persistent excited level]\label{prop:annulus}
Consider one spin-$1/2$ electron and one nucleus of charge $Z>0$ at the origin.
Let $\xi$ be real, smooth, nonzero and supported in an annulus
$d\le|k|\le d'$ with $d>3mZ^2/8$. Then, for all sufficiently small
$|\kappa|>0$, binding holds and $H$ has an eigenvalue $\mu_\kappa$
with $E<\mu_\kappa<0\le\Sigma$.
\end{prop}
The lower cutoff $d$ exceeds the gap $3mZ^2/8$ between the first two
Coulomb levels. We first verify that these two levels are isolated.

\paragraph{Two isolated atomic levels.}
Take one nucleus of charge $Z>0$ at the origin and one Pauli
electron. Put $\alpha=mZ$ and $r=|x|$. The bare Coulomb Hamiltonian
$\hp=-\Delta/(2m)-Z/r$ has eigenvalues
\[
 \mu_1=-mZ^2/2,\qquad \mu_2=-mZ^2/8 .
\]
Indeed, substituting $e^{-\alpha r}$ and
$(1-\alpha r/2)e^{-\alpha r/2}$ in the radial equation gives these
values. Both functions are in $H^2$ since the second derivatives
are at most of order $r^{-1}$ near zero and the boundary flux at
zero vanishes. Using $\operatorname{div}(x/r)=2/r$ gives
\[
 \la u,(\hp-\mu_1)u\ra=\frac{1}{2m}\|\nabla u+\alpha(x/r)u\|^2 ,
\]
so $\mu_1$ is the spectral minimum. To prove that the negative
levels are isolated and have finite multiplicity, we show that
$r^{-1}(1-\Delta)^{-1}$ is compact. On annuli this follows from
Rellich's theorem. The norm after restriction of the output to $r>R$ is at
most $R^{-1}$. On $r<\delta$ the bound is
$C\|\one_{\{r<\delta\}}r^{-1}\|_2=O(\sqrt\delta)$ by
$H^2(\R^3)\hookrightarrow L^\infty$. Thus the Coulomb potential is
relatively compact with respect to $-\Delta$, and Weyl's theorem
\cite[Chapter~IV, Theorem~5.35]{Kato} gives
$\sigma_{\rm ess}(\hp)=[0,\infty)$.

\Needspace{29\baselineskip}
\paragraph{Perturbation in the active sector.}
Fix any profile $\xi$ as in Proposition~\ref{prop:annulus}.
Keep the active space defined by this profile even at $\kappa=0$, and write
$H_{{\rm act},\kappa}$ for the unshifted Hamiltonian on that space.
At zero coupling, every sector with at least one active photon
has energy at least $\mu_1+d>\mu_2$. Since the vacuum sector has
$\mu_2$ as an isolated eigenvalue of finite multiplicity, the same
holds for $\mu_2$ on the entire active space.

We use the stability of the spectral projection around $\mu_2$
under perturbation \cite[Chapter~IV, Theorem~3.16]{Kato}.
Choose a circle about $\mu_2$ separating it from the rest of the
active spectrum, with real diameter strictly inside $(\mu_1,0)$.
The graph comparison and Lipschitz bound in Section~\ref{sec:graph}
give, on this circle,
\[
 \sup_{\zeta}
 \|(H_{{\rm act},\kappa}-H_{{\rm act},0})
                 (H_{{\rm act},0}-\zeta)^{-1}\|=O(|\kappa|).
\]
For sufficiently small $|\kappa|$ the Neumann series gives norm
convergence of the resolvents as $\kappa\to0$, uniformly on the
circle. Integrating gives norm convergence of the Riesz projections.
Once the distance between the perturbed and unperturbed projections
is less than one, each is injective on the range of the other.
Their common rank is therefore finite and positive.
Let $\mu_\kappa$ be an eigenvalue inside the circle.
Tensoring its eigenvector with the inactive vacuum gives an
eigenvector of the full Hamiltonian by \eqref{active}.

\paragraph{Position relative to the two thresholds.}
The linear interaction has zero expectation in the product of
a bare ground state and the photon vacuum. Since the real
diameter lies strictly above the bare ground level, we obtain
$E\le \mu_1+C\kappa^2<\mu_\kappa$ for sufficiently small $|\kappa|$.
For a form vector supported in $|x|\ge R$, the Pauli identity
of Section~\ref{sec:model} gives $H\ge-Z/R$ in the form sense.
Indeed, the identity extends from the core by form continuity,
and both the Pauli square and the field energy are nonnegative.
The exterior variational definition now gives $\Sigma\ge0$. This
proves Proposition~\ref{prop:annulus}:
\[
 E<\mu_\kappa<0\le\Sigma,\qquad 0<\mu_\kappa-E<\tau .
\]
Thus for every sufficiently small nonzero coupling the conclusion
of Theorem~\ref{excited} fails for this profile. The inactive soft
photons contribute continuous spectrum, while the excited vector
lies in the inactive vacuum sector. The accumulation condition
therefore cannot be dropped for the full class of profiles in
Theorem~\ref{main}.

\clearpage

\renewcommand{\running}{References}
\phantomsection
\pdfbookmark[0]{References}{references}
\end{document}